\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,array,xcolor}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=14pt,headsep=10pt,footskip=20pt]{geometry}
\definecolor{link}{HTML}{174E70}
\definecolor{refcol}{HTML}{006260}
\usepackage[colorlinks=true,linkcolor=link,citecolor=refcol,urlcolor=link,bookmarksnumbered=true,
pdftitle={Bit Complexity of Hermite and Smith Normal Forms over Q[x]},
pdfauthor={Jianwei Li}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{algorithm}{Algorithm}
\newtheorem{procedure}{Procedure}[section]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\Q[x]}
\newcommand{\soft}{\widetilde O}
\newcommand{\MM}{\mathcal M}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\CLV}{C_{\mathrm{LV}}}
\newcommand{\BH}{B_{\mathrm H}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\bit}{\operatorname{bits}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\pp}{\operatorname{pp}}
\newcommand{\mon}{\operatorname{mon}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ip}[1]{[x^{#1}]}
\newcommand{\algref}[1]{Algorithm~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newenvironment{steps}{\begin{enumerate}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}\setlength{\parsep}{1pt}}{\end{enumerate}}
\newcommand{\step}[1]{\item \textit{#1.}\ }
\allowdisplaybreaks[2]
\title[{Hermite and Smith normal forms over $\Q[x]$}]{Bit Complexity of Hermite and Smith\\ Normal Forms over $\Q[x]$}
\newcommand{\contactaddress}{lijianweithu@gmail.com}
\DeclareRobustCommand{\authorcontact}{\texttt{\contactaddress}}
\author[Jianwei Li]{Jianwei Li\\\authorcontact}
\date{December 30, 2026}
\begin{document}
\begin{abstract}
This work establishes the worst-case optimal bit complexity of computing
the Hermite normal form over $\Q[x]$, up to polylogarithmic factors.
Let $A\in\Z[x]^{n\times n}$ be nonsingular of degree at most $d\ge1$.
Write $D=\deg\det A$ and $L=2+\log d+\log\norm A$, where $\norm A$
is the largest absolute coefficient. We write coefficients explicitly
in binary.

Our deterministic and Las Vegas algorithms compute the column
Hermite form $H$ in $\soft(n^3dL(n+D))$ bit operations on every
execution. In the worst case, computing $H$ costs $\soft(n^4d^2L)$.
Returning the unimodular multiplier $U$ in $AU=H$ raises the optimal
worst-case bound to $\soft(n^5d^2L)$. The diagonal degrees of $H$
give a sharper bound for the pair. Even with input coefficients in
$\{-1,0,1\}$, one family requires $\Omega(n^4d^2)$ bits for $H$ and
$\Omega(n^5d^2)$ bits for $U$.

For the Smith diagonal, integer specialization and Wronskian projections
give a deterministic bound of $\soft(n^{201/52+\varepsilon}d^2L)$ for
any fixed $\varepsilon>0$. A Las Vegas algorithm uses
$\soft(n^4dL+n^2d\sqrt{dL})$ bit operations in expectation, or
$\soft(n^{13/4+\varepsilon}L)$ for bounded $d$. We also compute a
factored Hermite form in expected $\soft(n^3dL(n+D))$ bit operations.
Even the best choice of reduced generators requires this many bits
in the worst case, up to polylogarithmic factors.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
How much more does it cost to compute a change of basis along with
a normal form? For the column Hermite form over $\Q[x]$, the answer
is a factor of $n$ in the worst case, up to polylogarithmic factors.
In both cases the time needed to write the output explains the bound.

Consider a matrix whose column module has quotient $\R/(x^m)$.
Its Smith form has a single nonunit entry, $x^m$. Yet many Hermite
columns can contain multiples of the truncated series
\[
 (1-\lambda x)^{-1}\bmod x^m
     =1+\lambda x+\cdots+\lambda^{m-1}x^{m-1}.
\]
Proposition~\ref{prop:largeH} constructs such matrices with small
coefficients and large $\lambda$. The same powers of $\lambda$ that
fill one row of the Hermite form recur in many rows of the multiplier
(\thmref{thm:multiplier}).

Let $A\in\Z[x]^{n\times n}$ be nonsingular. We consider three
representations over $\R$, each given by binary coefficient lists.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item The \emph{column Hermite form} $H=AU$, with $U\in\GL_n(\R)$,
is lower triangular with monic diagonal. For $j<i$ we require
$\deg H_{ij}<\delta_i=\deg H_{ii}$. We study both $H$ and the pair $(H,U)$.
\item The \emph{Smith form} $S=\diag(s_1,\ldots,s_n)$ is obtained by
unimodular operations on both sides of $A$. Its diagonal entries are monic
and $s_1\mid\cdots\mid s_n$.
\item The \emph{factored Hermite form} $(S,Y,\delta)$ describes the column
module by reduced generators $Y$ and records the diagonal degrees
$\delta=(\delta_1,\ldots,\delta_n)$ of $H$ (\secref{sec:factored}).
\end{itemize}
For a rational input $A_0$, clear denominators to obtain $A=cA_0$
with $c\ne0$. This preserves both normal forms and gives $A_0(cU)=H$.
Our bounds use the coefficient size of $A$ and exclude the cost of
clearing denominators and rescaling the multiplier.

\subsection{Main bounds}
Assume $\deg A\le d$ with $d\ge1$. All logarithms are binary.
The notation $\soft$ suppresses factors polylogarithmic in $n,d,L$.
Set
\[
 f=\det A,\quad D=\deg f,\quad N=nd,\quad
 L=2+\log d+\log\norm A,\quad W_*=L+\sqrt{dL}.
\]
Let $2<\omega\le3$ be a feasible matrix multiplication exponent
over the fields in \secref{sec:arith}. For the numerical bounds, take
$\rho=9/4+\varepsilon$. It suffices to consider $0<\varepsilon<1/32$.
The Hermite and Las Vegas Smith bounds use the quantities
\begin{align}
 \BH&=n^3dL(n+D),\label{eq:bh}\\
 \CLV&=n^{\rho+1}dL+n^2dW_*+
 \min_{1\le s\le n}\left\{s^2n^2dL+
 \mathbf{1}_{s<n}(n^2d/s)^\rho W_*\right\}.\label{eq:clv}
\end{align}
In each orientation, we compute bordered minors for the last $s$ rows
and test the first $n-s$ factors by a rank computation. Increasing $s$
raises the cost of the minors and lowers the cost of the rank test.
At $s=n$ the test disappears.

For the Hermite multiplier define
\begin{equation}\label{eq:q}
 q=(n-1)d-D+\max_i\delta_i .
\end{equation}
Then $\deg U\le q$. For the pair $(H,U)$ we use
\[
 B_{H,U}=\min\{\BH,\,n^{\omega+1}d(q+1)L\}+n^3(q+1)^2L.
\]
The first term covers $H$. The second covers one solve for all columns of $U$.

\begin{theorem}[Main results]\label{thm:main}
For every nonsingular $A$ as above, the five algorithms in
Table~\ref{tab:results} return exact answers without prior knowledge
of $\delta$. The bounds allow a singular leading coefficient matrix
and repeated roots of $f$. For Algorithms~\ref{alg:h-lv}--\ref{alg:s-det}
and the extension returning $(H,U)$, they hold on every execution.
For Algorithms~\ref{alg:s-lv} and~\ref{alg:fact}, they hold in
expectation for each fixed input.
\end{theorem}

\begin{table}[ht]
\caption{Bit costs over $\Q[x]$, up to polylogarithmic factors.
The row for $(H,U)$ includes the modular computation of
\secref{sec:mod-h} interleaved with \algref{alg:h-det}.}\label{tab:results}
\centering\small
\begin{tabular}{@{}cllll@{}}
\toprule
\textbf{Alg.} & \textbf{Output} & \textbf{Method} & \textbf{Bit cost} & \textbf{Proof}\\
\midrule
\ref{alg:h-lv}& Explicit Hermite form & Las Vegas & $\BH$ & Thm.~\ref{thm:uniform}\\
\ref{alg:h-det}& Explicit Hermite form & Deterministic & $\BH$ & Thm.~\ref{thm:uniform}\\
\ref{alg:h-det} & $H$ and multiplier $U$ & Deterministic & $B_{H,U}$ & Thm.~\ref{thm:multiplier}\\
\ref{alg:s-det}& Smith diagonal & Deterministic & $n^{201/52+\varepsilon}d^2L$ & Thm.~\ref{thm:s-det}\\
\ref{alg:s-lv}& Smith diagonal & Las Vegas & $\CLV$ & Thm.~\ref{thm:s-lv}\\
\ref{alg:fact}& Factored Hermite form & Las Vegas & $\BH$ & Thm.~\ref{thm:fact}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{\emph{How the Hermite degrees affect the cost.}}
The quotient $\R^n/A\R^n$ has dimension $D$ over $\Q$.
When $D=O(n)$, computing $H$ costs $\soft(n^4dL)$ instead of
the worst-case $\soft(n^4d^2L)$. Even for large $D$, a small $q$ can
reduce the cost. Alternate equal amounts of bit work between the quotient
and modular algorithms. The first to finish supplies
$H$ and its profile, attaining the minimum in $B_{H,U}$ without
prior knowledge of $q$.

For example, if every $\delta_i=d$, then $q=0$. Computing the pair
costs $\soft(n^{\omega+1}dL)$, of which the solve for $U$ takes only
$\soft(n^3L)$. At the other extreme, Proposition~\ref{prop:largeH}
gives a family with $q=(n-1)d$ that attains both worst-case bounds
up to polylogarithmic factors. A different family gives the matching
lower bound for the factored representation
(\thmref{thm:masslower}).

\paragraph{\emph{Two regimes for the Smith diagonal.}}
Taking $s=n$ gives the expected bound $\soft(n^4dL+n^2d\sqrt{dL})$
even with cubic matrix arithmetic. For bounded $d$, taking
$s=\ceil{n^{(\rho-1)/2}}$ gives $\soft(n^{13/4+\varepsilon}L)$.
The Smith diagonal alone occupies at most $\soft(n^2dW_*)$ bits
by Corollary~\ref{cor:diag-height}, so the Hermite lower bounds do
not extend to this output.

\subsection{How the algorithms work}
\paragraph{\emph{Explicit Hermite form.}}
The pairing at infinity
\[
 (v,u)\longmapsto [x^{-1}]\,v\tr A^{-1}u
\]
gives a structured system of dimension $O(n+D)$ and displacement
width $O(n)$. Its ordered column rank profile determines the Hermite
degrees. To control bit growth, Sections~\ref{sec:dense}
and~\ref{sec:structured} bound all minors and their common denominator.
Algorithm~\ref{alg:h-lv} first predicts the degrees modulo a prime.
If the prediction fails verification, \algref{alg:h-det} finds the
degrees deterministically. Appendix~\ref{app:pencil} gives an
alternative construction based on an integer pencil.

\paragraph{\emph{Deterministic Smith form.}}
One integer specialization recovers an initial segment of the invariant factors.
For the remaining factors, we use Wronskian projections of complementary
minors. Cancellation can raise an observed multiplicity, but the
projections are exact wherever the local Smith exponents increase
strictly. Convex interpolation fills the gaps. Section~\ref{sec:detcost}
balances the costs of specialization and projection. Short segments
of the inverse series suffice to compute the projections, so we can
avoid forming the full polynomial adjugate.

\paragraph{\emph{Las Vegas Smith form.}}
The invariant factors have total degree $D$, yet their successive
products can have total degree of order $nD$. For $A=xI_n$, for
example, the two sums are $n$ and $n(n+1)/2$. Section~\ref{sec:lasvegas}
therefore lifts only the individual factors to high precision.
A rank test certifies the early factors. For the remaining rows we
align the phases of reciprocal products. A single sum of squares then
certifies all required orders on the unit circle. We test zero and
the other roots separately. The additive height bound in
\lemref{lem:mass} controls the cost of the combined certificate.

\paragraph{\emph{Factored Hermite form.}}
The bordered minors of \secref{sec:tree} also yield $(S,Y,\delta)$.
Two independent triangular computations give the unreduced Smith
generators and the Hermite degrees. A polynomial remainder tree reduces
the generators at increasing precision. Section~\ref{sec:masslower}
shows why even an optimal choice of generators can require as many
bits in the worst case as the explicit form.

\subsection{Prior work and comparisons}
Table~\ref{tab:prior} distinguishes field operations from bit operations
and $H$ from the pair $(H,U)$. Over a field, Labahn, Neiger and
Zhou~\cite{LNZ17} compute the Hermite form and determinant
deterministically. Storjohann~\cite{Sto03} gives a Las Vegas algorithm
for the Smith form. We apply both results modulo small primes.
The bit cost depends on how many primes we need and how we certify
the reconstructed answer.

\begin{table}[ht]
\caption{Earlier bounds for nonsingular square matrices, up to
logarithmic factors. The first two rows count field operations.
The last three count bit operations.}\label{tab:prior}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Ring & Output & Bound & Source\\
\midrule
$K[x]$ & $H$ & $n^\omega d$ & \cite[Thm.~1.2]{LNZ17}\\
$K[x]$ & $S$, Las Vegas & $n^\omega d$ & \cite[Prop.~41]{Sto03}\\
$\Q[x]$ & $H,U$ & $n^6d^2L$ & \cite[Thm.~11]{Sto94}\\
$\Q[x]$ & $H,U$ & $n^{10}d^3L$ & \cite[Cor.~6.3]{BLV06}\\
$\Q[x]$ & $S$, Las Vegas & $n^3d^2+n^5dL$ & \cite{SL97}, reported bound\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{\emph{Hermite form with and without a multiplier.}}
Villard~\cite[pp.~284--285]{Vil95} discusses coefficient heights for
polynomial normal forms. Storjohann~\cite[Theorem~6 and Corollary~3]{Sto94}
bounded the sizes of $H$ and $U$ by $\soft(n^4d^2L)$ and $\soft(n^5d^2L)$,
respectively, after transposing his row convention. He also computed
the pair deterministically in $\soft(n^6d^2L)$ bit operations
\cite[Theorem~11]{Sto94}. Beckermann, Labahn and Villard~\cite{BLV06}
cover more general inputs, including rectangular matrices.

For $(H,U)$, \thmref{thm:multiplier} saves a factor of $n$ over
Storjohann's 1994 running time, up to logarithms. Its lower bound
confirms his prediction for the total size of $U$ to the same precision
\cite[discussion following Theorems~6 and~11]{Sto94}. The precise
logarithmic growth of a single coefficient remains open.
Section~\ref{sec:multiplier} gives a second proof of the worst-case
upper bound using the profile certificate and polynomial matrix
inversion~\cite{ZLS15}.

For $H$ alone, the modular algorithm of \thmref{thm:h} combines the
field bound of \cite{LNZ17} with the height and profile analysis of
\secref{sec:hermite}. This gives $\soft(n^{\omega+2}d^2L)$,
with exponent $17/4+\varepsilon$ in $n$ at $\omega=9/4+\varepsilon$.
The quotient pairing reduces the exponent to $4$ and saves more when
$D$ is small. Proposition~\ref{prop:largeH} shows that explicit
coefficient lists require exponent $4$ in the worst case.

\paragraph{\emph{Structured linear algebra.}}
The pairing at infinity is an instance of polynomial model duality
\cite[\S2]{FH01}. Villard~\cite[\S\S2.2--2.3]{Vil96} used ordered
independent columns of block Hankel matrices of expansion coefficients
in polynomial matrix reduction. Doubling and truncating Krylov
chains by column rank profiles also occur in Neiger, Pernet and
Villard~\cite[Algorithm~3]{NPV24}.
Khichane and Neiger~\cite{KN26} give deterministic algorithms for
structured systems over a field. Berthomieu, Neiger and Passe~\cite{BNP26}
use displacement structure in the input to compute leading
submatrices of its Hermite form. For an arbitrary nonsingular input,
we obtain structure from the two quotients. The resulting system has
dimension $O(n+D)$. A joint bound on the heights of its minors lets
us recover the profile and the form exactly even when the leading
coefficient matrix is singular.

\paragraph{\emph{Deterministic Smith form.}}
Kaltofen, Krishnamoorthy and Saunders~\cite[Theorem~4.1]{KKS87}
proved polynomial-time computability over $\Q[x]$. Their argument uses
a coefficient array for shifted minors to control exceptional primes.
Section~\ref{sec:integer} derives two bounds. With the integer
arithmetic of \secref{sec:arith}, full-radix specialization costs
$\soft(n^{17/4+\varepsilon}d^2L)$ (Proposition~\ref{prop:fullradix}).
Theorem~\ref{thm:s-det} lowers the exponent of $n$ by $5/13$ for the
same $\varepsilon$. It uses a smaller radix for the initial factors
and recovers the remaining local orders by projections and convexity.

\paragraph{\emph{Las Vegas Smith form.}}
Storjohann and Labahn~\cite[Algorithm~3.1 and \S5]{SL97} use
preconditioned fraction-free triangularization, gcds with a power of
the determinant, trial divisions and integer evaluation.
For bounded $d$, their reported bound in Table~\ref{tab:prior} has
exponent $5$ in $n$. Optimizing the number of bordered rows gives
an exponent of $13/4+\varepsilon$. For fixed $n$ and $L$ polylogarithmic
in $d$, bordering all rows reduces the dependence on $d$ from quadratic
to $\soft(d^{3/2})$.
For the special pencil $xI-B$, the invariant factors are also accessible
through randomized Frobenius form algorithms for integer $B$
\cite[\S7.2]{KV04}. Section~\ref{sec:lv-compare} compares the certified
algorithm with direct Monte Carlo lifting for general $A$.

The numerical Smith exponents use the preprints of Zhou and Wang
\cite{ZW26} and Pass~\cite{Pass26}. Section~\ref{sec:arith} explains
their use over the integers and prime fields. Section~\ref{sec:detcost}
gives the deterministic reduction for other feasible exponents.
The integer algorithm of Storjohann~\cite[Theorem~14]{Sto96} also
applies to the specialization step. A related use of integer evaluation
for polynomial inversion appears in \cite{Li26}.
The full-row Las Vegas bound holds with cubic matrix arithmetic and
requires neither fast integer Smith form nor an integer rank computation.

\paragraph{\emph{Factored Hermite output.}}
Birmpilis, Labahn and Storjohann~\cite[Definition~1]{BLS} use a Smith
massager in the integer setting. We adopt the congruences of Labahn
and Storjohann~\cite[Definition~3]{LS26} after transposition to encode
a polynomial column module. Theorem~\ref{thm:masslower} applies to
every choice of reduced generators in this representation, even for a
cyclic quotient. It gives no lower bound for arbitrary compressed
descriptions or for the Smith diagonal alone.

\section{Degrees, heights and computation over prime fields}\label{sec:prelim}
We express the diagonal entries of both normal forms through ideals of minors
and set out the arithmetic used below. A bound on the total height of
polynomial factors, counted with multiplicity, lets us charge each
product tree only for the factors it contains.

\subsection{Determinantal divisors and coefficient sizes}
We use binary logarithms and put $\deg 0=-\infty$.
For a polynomial $p$, $\norm p$ is the largest absolute coefficient and $\norm p_1$ is the sum of the absolute coefficients.
For a matrix, $\norm A$ is the maximum of the entry norms.
Let
\[
 M=\norm A\ge1,\quad N=nd,\quad L=2+\log d+\log M,\qquad
 t_0=1+n\ceil{\log(2n(d+1)M)}.
\]
We store coefficients in binary lists. The bit height of an integer polynomial
is the largest bit length of a coefficient, including its sign. For rational
matrices we count the bits in the integer numerators and a common positive
denominator. We also consider reduced fractions and one denominator per
polynomial. Multiplying a uniform height bound by the number of coefficient
positions bounds storage from above. For a matching lower bound, many
coefficients must be large on a single input.

For $0\ne p\in\R$, let $\pp(p)$ be its primitive integer associate of positive leading coefficient and $\mon(p)=p/\lc(p)$.
We write $[i]=\{1,\ldots,i\}$, $[0]=\varnothing$. Denote the primitive gcd of all $i$-minors of $A$ by $\Gamma_i$, and that of the $i$-minors of its first $i$ rows by $\Lambda_i$. Put $\Gamma_0=\Lambda_0=1$.

\begin{proposition}[Determinantal divisors]\label{prop:prefix}
For $1\le i\le n$,
\[
 \mon(\Lambda_i)=\prod_{j\le i} H_{jj},
 \qquad \mon(\Gamma_i)=\prod_{j\le i}s_j,\qquad
 \Lambda_n=\Gamma_n=\pp(f).
\]
The quotients $\Lambda_i/\Lambda_{i-1}$ and $\Gamma_i/\Gamma_{i-1}$ are primitive integer polynomials.
The sum of the diagonal degrees in either form is $D$.
Thus $H$ has at most $n(D+n)$ coefficient positions under the row degree bounds, and the Smith diagonal has $D+n$.
\end{proposition}
\begin{proof}
By Cauchy--Binet, right multiplication by a unimodular matrix preserves
the ideal of maximal minors of the first $i$ rows. Applying the formula
to the matrix and its inverse gives the two inclusions. In the first $i$
rows of $H$, only the first $i$ columns give a nonzero maximal minor.
For the Smith form, apply the same argument on both sides of $A$.
The divisibility chain makes the product of the first $i$ diagonal entries
a generator of the ideal of all $i$-minors. Gauss's lemma gives the primitive
quotients. Taking degrees and counting positions by row proves the remaining
assertions.
\end{proof}

\begin{lemma}[Coefficient estimates]\label{lem:height}
Each $i$-minor $m$ satisfies $\norm m_1\le i!((d+1)M)^i<2^{t_0}$. If $g$ is a primitive integer divisor of a nonzero integer polynomial $w$, then
\begin{equation}\label{eq:mahler}
 \norm g_1\le 2^{\deg g}\MM(g),\qquad
 \MM(g)\le\MM(w)\le\norm w_1 ,
\end{equation}
where $\MM$ denotes Mahler measure.
In particular the coefficient bit heights of the diagonal of $H$ and of $S$ with a common denominator are $O(N+t_0)$.
The Smith diagonal occupies $\soft(n^2d(d+L))$ bits.
\end{lemma}
\begin{proof}
The determinant expansion and submultiplicativity of the coefficient $1$-norm give the first assertion.
For $g=a\prod_j(x-\alpha_j)$ put $\MM(g)=|a|\prod_j\max(1,|\alpha_j|)$. Expansion bounds $\norm g_1$ by $|a|\prod_j(1+|\alpha_j|)$.
The measure is multiplicative and at least one on nonzero integer polynomials.
The average of $\log|e^{i\theta}-\alpha|$ on the unit circle is $\log\max(1,|\alpha|)$, by the logarithmic series and continuity of the integral at the unit circle. Averaging the logarithm of $|w|$ gives the last bound in \eqref{eq:mahler}.

By Proposition~\ref{prop:prefix} every primitive diagonal factor divides $f$, hence its leading coefficient divides $\lc(f)$. Taking $|\lc(f)|$ as a common denominator adds at most $t_0$ bits to the numerator bound.
The degree sum gives the storage bound.
More locally, one may replace $f$ by any nonzero relevant $i$-minor for the $i$th diagonal factor, and $N$ by the degree of that factor in the first inequality of \eqref{eq:mahler}.
\end{proof}

\subsection{Arithmetic conventions}\label{sec:arith}
Integer multiplication, division, gcd, Chinese remaindering (CRT), simultaneous reduction and rational reconstruction take quasi-linear time in the relevant bit lengths \cite{GG13}.
The same holds for extended integer gcd and integer square root \cite[Chapter~1]{BZ10}.
Signed Kronecker substitution multiplies integer polynomials of degree $O(m)$ and height $O(b)$ in $\soft(m(b+1))$ bit operations.
Over a prime field, degree-$m$ multiplication, Euclidean division and gcd cost $\soft(m+1)$ field operations.
All small primes used below have $O(\log(2ndL))$ bits.

\paragraph{\emph{Integer and prime-field exponents.}}
For integer matrices of dimensions at most $m$ and entry bit lengths at most $b$, deterministic Smith form and ordered column rank each cost $\soft(m^\rho b)$ bit operations.
This follows from Zhou and Wang \cite[Theorems~1.1--1.2 and Lemma~6.2]{ZW26} and Pass's matrix multiplication bound \cite[Theorem~1.1]{Pass26}.
The fixed slack in $\rho$ absorbs subpolynomial factors in $m$.

To count bit operations over a prime field, we may lift a matrix product to
the integers, perform the exact divisions there and reduce the result.
To count field operations directly, fix the bilinear identity of
\cite[Section~4.3]{Pass26} for the chosen slack. Its integral encoders and
decoder compute $\Delta_0 XY$ for a fixed positive integer $\Delta_0$.
We call a prime \emph{eligible} if it does not divide $\Delta_0$.
When using this exponent, we restrict to eligible primes and scale by
$\Delta_0^{-1}$ at each recursive step. This gives $\omega=\rho$ over
these fields. Excluding finitely many primes changes only the constants
in our sieves and prime counts.

\paragraph{\emph{Polynomial matrices over a field.}}
\begin{enumerate}
\item Determinant and Hermite form of order $n$ and degree at most $d$ cost $\soft(n^\omega d)$ operations by \cite[Theorems~1.1 and 1.2]{LNZ17}.
To test singularity before a call requiring nonsingularity, compute a kernel basis with uniform shift $d$.
A nonempty kernel means that the determinant residue is zero.
\item For a matrix with $m$ rows and at most $m$ columns, let a nonnegative shift vector $u$ dominate its row degrees. A left kernel basis reduced for this shift costs
$\soft(m^\omega\max(1,\ceil{\sum_j u_j/m}))$ operations by transposition of \cite[Theorem~2.5]{LNZ17}. Pad with zero columns to give comparable dimensions if necessary.
A basis is reduced for a shift if the matrix of shifted leading coefficients has full row rank.
\item For Smith form use \cite[Algorithm~12, Proposition~41 and \S18]{Sto03}. Pad with an identity block to an order $m$ that is a power of two with $n\le m<2n$, then discard the added unit factors.
Use primes $p>8d(2n)^4$, choose a point $a$ with $f(a)\ne0\bmod p$, and use the lifting modulus $(x-a)^d$.
Such a point is found in a constant expected number of uniform trials since $\deg f\le nd$.
The field algorithm, including its randomized preconditioning and internal checks, returns the correct result or signals failure. Retry at the same prime, so the expected cost is $\soft(n^\omega d)$ per image.
\end{enumerate}
Since $\norm f_1<2^{t_0}$, signed CRT recovers $f$ deterministically from
primes of total bit length $\soft(t_0)$. Sieving consecutive primes, reducing
the input in batches and computing and combining determinant images cost
$\soft(n^{\omega+1}dL)$ bit operations.

If $f$ is constant, $A$ is unimodular over $\R$. We can immediately return
$H=S=I$, the zero reduced massager and the zero profile. If the caller
also requests the Hermite multiplier, we still need to compute $U=A^{-1}$
as in \secref{sec:multiplier}.

\subsection{Sampling primes in batches}\label{sec:sample}
Suppose at most $K$ primes are exceptional and we need at most $m$ primes,
where $K$ and $m$ are polynomially bounded in $n,d,L$. Choose a dyadic
interval $[X,2X]$ above the field-size threshold with at least
$16m(K+m+1)$ eligible primes. The prime number theorem allows a polynomial
choice of $X$ after an absolute adjustment for small parameters. Draw
independent uniform eligible primes by rejection sampling with a deterministic
polynomial-time primality test \cite{AKS04}. The expected bit cost per
prime is polylogarithmic.

By a union bound, the probability of drawing an exceptional or repeated
prime is less than $1/8$. Discard repetitions or restart the batch.
Enlarging the interval by a polynomial factor makes the failure probability
inverse polynomial. For a prescribed product length, budget at least one
bit per prime when choosing $m$ and stop once the product reaches the
target. The overshoot is at most $O(\log(2ndL))$ bits.
Sampling controls the cost of retries. Separate acceptance tests ensure
correctness.

\subsection{Exact scalar computation}\label{sec:scalar}
\paragraph{\emph{Division with a height bound.}}
Let the integer polynomials have degree $O(N)$ and height at most $b\ge N$.
By \eqref{eq:mahler}, an exact integer quotient of a nonzero dividend has
height at most $b+O(N)$. A zero dividend gives quotient zero.

To test divisibility by a nonzero polynomial, divide modulo primes that
avoid its leading coefficient. Reject on any nonzero remainder. Otherwise
reconstruct a quotient within the height bound by signed CRT and verify
the product over $\Z[x]$. This last check rules out false acceptance.
A sieve and simultaneous reductions give cost $\soft(Nb)$.
For $1\le b<N$ the same cost holds if we have an explicit $O(b)$ height
bound for both operands and the required quotient. We prove such a bound
before each use.

\paragraph{\emph{Greatest common divisors.}}
For nonzero $u,v$ with $b\ge N$, sample primes preserving both degrees.
Compute the monic modular gcds, scale them by $\lc(u)$ and reject
inconsistent degrees. At good primes these are the reductions of the
true monic gcd scaled by $\lc(u)$. This scaled polynomial is integral by
Gauss's lemma and has height $O(b)$. Take the primitive part of the
signed lift, verify exact division of both inputs and check that the
cofactors are coprime at a fresh prime preserving their degrees.

A nonconstant common divisor in characteristic zero would survive at
that prime. Primes introducing extra common factors divide the nonzero
resultant of the true cofactors or a relevant leading coefficient.
The Sylvester determinant bounds their total bit length by
$O(N(b+\log(N+1)))$. Including retries, the expected cost is $\soft(Nb)$.
With one zero input, take the primitive part of the other. For $w\ne0$,
the same procedure computes $\rad(w)=\pp(w/\gcd(w,w'))$, the product of
the distinct primitive irreducible factors. All bounds include screening
malformed candidates before further operations.

\subsection{An additive bound for the heights of factors}\label{sec:height}
Both the rank computation in \secref{sec:column-cost} and the reciprocal
certificate in \secref{sec:lv-phase} require a bound on the sum of factor
heights. Charging each divisor its worst-case height would exceed the
budget. We prove the single-factor estimate of Mignotte~\cite{Mig88} to
make its dependence on Mahler measure explicit, then sum over irreducibles
with multiplicity. Repeated cyclotomic factors need separate treatment
because their measure is one. In this lemma only, $M$ bounds the degree
and $T$ bounds the logarithm of the coefficient $1$-norm.
\begin{lemma}[Sum of factor heights]\label{lem:mass}
For $0\ne F\in\Z[x]$ of degree $\le M$, $\log\|F\|_1\le T$, $M,T\ge1$, write $F=c\prod_g g^{m_g}$ with $g$ distinct positive-leading primitive irreducibles. Then
\[
 \log|c|+\sum_g m_g\log\|g\|_1=\soft(T+\sqrt{MT}).
\]
In particular the estimate applies to any integral divisor, and the sum on the left is additive on products up to their signs.
\end{lemma}
\begin{proof}
The factor $x$ contributes zero. For noncyclotomic factors other than $x$, we use a lower bound on Mahler measure.
Cyclotomic factors have measure one, so we bound the sum of squared root multiplicities on the unit circle.
\smallskip\noindent\emph{A single irreducible factor.}
For $g$ of degree $e$, write $u=\log\MM(g)$, let $\alpha_i$ be the roots, set $a_i=\max(1,|\alpha_i|)$ and $z_i=\alpha_i/a_i^2$. We show
\[
 \log\|g\|_1=O\big(u+\log(2e)+\sqrt{e(u+\log(2e))\log(2e)}\big).
\]
We use natural logarithms for the next estimates. First observe that
$|\alpha_i-\alpha_j|\le a_i a_j |1-z_i\overline{z_j}|$.
For two points in the unit disk this follows by squaring, for two outside by inversion, and for one on each side it is equality. The nonzero integral discriminant gives
\[
 \sum_{i\ne j}\ln|1-z_i\overline{z_j}|
 \ge -2(e-1)\ln\MM(g).
\]
Put $q=1-1/(2e)$ and $p_k=\sum_i z_i^k$. Since $|1-qw|\ge q|1-w|$ for $|w|\le1$, and $1-q|z_i|^2\ge 1-q$, we get
\[
 \sum_{k\ge1}\frac{q^k|p_k|^2}{k}
 =-\sum_{i,j}\ln|1-qz_i\overline{z_j}|
 \le 2(e-1)\ln\MM(g)-e(e-1)\ln q+e\ln(2e).
\]
For $|\zeta|=1$, $|\zeta-\alpha_i|=a_i|1-z_i\bar\zeta|$. Applying the same smoothing and expanding the logarithm bounds $\ln|g(\zeta)|$ by
$\ln\MM(g)-e\ln q+\sum_{k\ge1}q^k|p_k|/k$. Cauchy--Schwarz and $\sum q^k/k=\ln(2e)$ give the claim, since each coefficient is bounded by the circle supremum.
 
For a nonzero root of infinite multiplicative order, Voutier's theorem \cite{Vou96} gives $\ln\MM(g)>\tfrac14(\ln\ln e/\ln e)^3$ for $e\ge3$.
Thus $u\ge 1/(10^5\log^3(2M))$.
This weaker explicit inequality also holds in degrees one and two.
Indeed if the leading or absolute constant coefficient is at least two then $\MM(g)\ge2$.
In the remaining quadratic case the monic polynomials with constant coefficient $\pm1$ and small middle coefficient either have roots of unity or Mahler measure at least $(1+\sqrt5)/2$, as follows from the quadratic formula.
Consequently the upper bound on $\log\|g\|_1$ is $\soft(u+\sqrt{eu})$. Summing with multiplicities gives $\soft(T+\sqrt{MT})$ by Cauchy--Schwarz, since $\sum m_gu\le T$ and $\sum m_ge\le M$.

\smallskip\noindent\emph{Concentration on the circle.}
For all distinct unit-circle roots $\alpha$ of $F$ with multiplicities $m_\alpha$ we have
\[
 \sum_\alpha m_\alpha^2\le 32\pi MT .
\]
Center an arc of angular radius $m_\alpha/(32M)$ at each such root.
At $\zeta$ on the circle let $b$ be the sum of the multiplicities of
roots whose arcs cover $\zeta$. If $b>0$, these $b$ roots, counted with
repetition, lie within $b/(32M)$ of $\zeta$. Divide $F$ by the monic
product of the corresponding linear factors in $\mathbb C[x]$.

At $\zeta$ the quotient has magnitude at most $\binom Mb\|F\|_1$.
To see this, divide each monomial $x^k$ separately. Its quotient vanishes
for $k<b$. For $k\ge b$, expanding the reciprocal of the reversed divisor
as a product of geometric series gives, at $\zeta$, the complete homogeneous
polynomial of degree $k-b$ in the $b$ roots and $\zeta$. Its $\binom kb$
terms have modulus one. The remainders cancel for $F$, so
$|F(\zeta)|\le2^T\binom Mb(b/(32M))^b\le2^{T-b}$.
The last bound also holds when $b=0$.

By Jensen's formula the average of $\log|F|$ is $\log\MM(F)\ge0$.
Thus the average of $b$ is at most $T$. Each arc contributes
$m_\alpha^2/(32\pi M)$ to this average, even when arcs overlap.
Summing proves the estimate.

\smallskip\noindent\emph{Cyclotomic factors.}
Let $m_l$ be the exponent of $\Phi_l$, and write $\varphi,\tau$ for Euler's totient and divisor count. Then
$\sum_l\varphi(l)m_l^2\le32\pi MT$.
Also $l\le2\varphi(l)^2\le2M^2$ for present factors, by the prime-power formula for $\varphi$. At radius $1-1/(2M)$ every $1-z^j$, $j\ge1$, has modulus between $1/(2M)$ and $2$. The product formula
$\Phi_l(z)=\pm\prod_{j\mid l}(1-z^j)^{\mu(l/j)}$
and Cauchy's coefficient inequality imply $\log\|\Phi_l\|_1=O(\tau(l)\log(2M))$.
Since $l/\varphi(l)\le\tau(l)$,
\[
 \sum_{l\le 2M^2}\frac{\tau(l)^2}{\varphi(l)}
 \le \sum_{l\le2M^2}\frac{\tau(l)^3}{l}
 \le \sum_{l\le2M^2}\frac{d_8(l)}l
 \le(1+\ln(2M^2))^8 .
\]
Here $d_8$ counts ordered factorizations into eight positive integers.
The middle inequality follows multiplicatively from $(a+1)^3\le\binom{a+7}{7}$. Cauchy--Schwarz now gives $\sum_l m_l\log\|\Phi_l\|_1=\soft(\sqrt{MT})$. Adding $\log|c|\le T$ finishes the proof.
\end{proof}

\begin{corollary}\label{cor:diag-height}
The diagonal factors of $H$ and $S$ have coefficient bit height $\soft(nW_*)$ with common denominator $|\lc f|$. The Smith diagonal occupies $\soft(n^2dW_*)$ bits.
\end{corollary}
\begin{proof}
Each primitive diagonal factor divides $f$ by Proposition~\ref{prop:prefix}.
By submultiplicativity its log $1$-norm is at most the additive sum for $f$.
Apply \lemref{lem:mass} with $M=N$, $T=t_0$, and allow a further $t_0$ bits for scaling.
The Smith diagonal has $D+n$ positions.
\end{proof}

\section{Hermite heights, modular reconstruction and output size}\label{sec:hermite}
The modular algorithm learns the Hermite degree profile as it runs.
Following \cite{Sto94,LLM96}, we associate a coefficient system with
each proposed profile. For the true profile, a maximal minor bounds the
common denominator of the output. For any proposal, augmented minors
bound the number of matching modular images needed to certify it.
An explicit family attains the resulting worst-case storage bound up
to logarithmic factors.

\subsection{A common denominator}
Let $\alpha=(\alpha_1,\ldots,\alpha_n)$ be any nonnegative integer vector of sum $D$. Define
\[
 q_\alpha=(n-1)d-D+\max_i\alpha_i,\qquad K_\alpha=n(q_\alpha+1).
\]
Then $0\le q_\alpha\le(n-1)d$ since $D/n\le\max_i\alpha_i\le D\le nd$. Also $\max_i\alpha_i\le q_\alpha+d$. For polynomial columns $u$ of degree at most $q_\alpha$ define the coefficient map
\begin{equation}\label{eq:coefficient}
 T_\alpha u=\left(\ip j(Au)_i\right)_{1\le i\le n,\ \alpha_i\le j\le q_\alpha+d}.
\end{equation}
It has $K_\alpha$ columns and $K_\alpha+nd-D$ rows. Its entries are input coefficients or zero. With $K=K_\alpha$, define the height bound
\begin{equation}\label{eq:capH}
 B_\alpha=4+\ceil{\log(n(d+1)M)}+(K+1)\ceil{\log(2(K+1)M)}.
\end{equation}

\begin{lemma}\label{lem:T}
Over any field in which $\deg\det A=D$ and the Hermite profile is $\alpha$, $T_\alpha$ is injective and the $j$th column $U_j$ of the Hermite multiplier solves
\begin{equation}\label{eq:systems}
 T_\alpha U_j=e_{(j,\alpha_j)} .
\end{equation}
For the characteristic-zero profile $\delta$, every nonzero maximal minor $\Delta$ of $T_\delta$ makes $\Delta U$ and $\Delta H$ integral.
The absolute value of $\Delta$ and the magnitudes of all coefficients of $\Delta U$ and $\Delta H$ are below $2^{B_\delta}$.
\end{lemma}
\begin{proof}
Since $\deg H\le\max\alpha_i$, the formula $U=\adj(A)H/\det A$ gives $\deg U\le q_\alpha$.
The defining pivot and reduction conditions give \eqref{eq:systems}.
For any nonzero $u$, write $u=Uv$ with polynomial $v$ and take its first nonzero coordinate $v_i$.
Then $(Au)_i=H_{ii}v_i$ has degree at least $\alpha_i$, so $T_\alpha u\ne0$.

Use the same rows defining $\Delta$ for all right-hand sides. Cramer's rule gives integral numerators for $\Delta U$.
Each determinant has magnitude at most $(\sqrt K M)^K$ by Hadamard, since $M\ge1$. Multiplication by $A$ increases the bound by at most $n(d+1)M$.
These estimates fit \eqref{eq:capH}, which also bounds the maximal minors and the order-$(K+1)$ minors augmented by any one right-hand side for an arbitrary $\alpha$.
\end{proof}

\begin{corollary}\label{cor:good}
The common-denominator bit height of $H$ is $\soft(n(q+1)L)\subseteq\soft(n^2dL)$.
The product of primes at which the degree or the Hermite form fails to specialize divides $|\Delta|$ for any $\Delta$ as in \lemref{lem:T}.
Every prime preserving $D$ and the true profile gives the correct specialization.
\end{corollary}
\begin{proof}
The least common denominator divides $|\Delta|$.
If $p\nmid\Delta$, both $H$ and $U$ reduce modulo $p$.
Since $\det U=1/\lc(f)$, we have $p\nmid\lc(f)$, and the reduced multiplier is unimodular.
The monic pivots and row reductions persist.
Conversely, if $p$ preserves $D$ and the profile, injectivity over $\F_p$ supplies a maximal minor nonzero modulo $p$.
Apply the same argument with this minor, which may depend on $p$.
\end{proof}

\subsection{A certificate for an unknown profile}
The systems \eqref{eq:systems} fix the high coefficients in each row.
A wrong profile may still give solutions with nonzero low coefficients
above the diagonal. For example,
$A=\left(\begin{smallmatrix}x&2\\0&1\end{smallmatrix}\right)$ has
profile $(1,0)$ modulo two. With this profile, $U=I$ solves
\eqref{eq:systems} over $\Q$, yet $AU$ has the entry $2$ above the
diagonal. The true profile is $(0,1)$.

\begin{lemma}[Profile certificate]\label{lem:profile}
Suppose $4B_\alpha+4$ distinct primes preserve $D$ and yield Hermite profile $\alpha$. Then $\alpha=\delta$ and the retained images determine $H$ by rational reconstruction.
\end{lemma}
\begin{proof}
Full column rank modulo any one retained prime gives full column rank
of $T_\alpha$ over $\Q$. If $T_\alpha$ is square, this gives a unique
solution to each system. Otherwise every augmented minor of order
$K_\alpha+1$ in \eqref{eq:systems} vanishes modulo all retained primes.
Their product exceeds the magnitude bound for each minor, so all these
minors vanish over $\Z$. Thus each system again has a unique solution.
Write $W$ for the matrix of solutions, choose a nonzero maximal minor
$\Delta_\alpha$ and put $J=AW$. All coefficients of $\Delta_\alpha W$
and $\Delta_\alpha J$ are integers of magnitude below $2^{B_\alpha}$.

At most $B_\alpha$ retained primes divide $\Delta_\alpha$. At every
other retained prime, uniqueness identifies the reduction of $W$ with
the modular multiplier. Each coefficient above the diagonal of
$\Delta_\alpha J$ is therefore divisible by a product larger than its
magnitude, so it vanishes. The equations already impose monic pivots
and row reductions. Since $\deg\det J=D$, $\det W$ is a nonzero constant.
Hence $J=H$. Corollary~\ref{cor:good} now applies to every retained prime.
Their product exceeds $2^{2B_\alpha+1}$, enough for unique reconstruction
with numerator and denominator below $2^{B_\alpha}$ in magnitude.
\end{proof}

\subsection{Profile-sensitive modular alternatives}\label{sec:mod-h}
For the true profile, $q_\delta=q$. Until we have a candidate, use the
uniform bound $B_{\max}$ given by \eqref{eq:capH} with $K=n((n-1)d+1)$.
Both algorithms first compute $f$ as in \secref{sec:prelim}. At each
prime preserving $D$, compute the full Hermite image and its diagonal
degrees.

\smallskip\noindent\emph{Random sampling.}
Draw one prime as in \secref{sec:sample} from an interval with at least $512(B_{\max}+1)^2$ primes. Restart on a degree drop.
Let $\alpha$ be the resulting profile. Draw $4B_\alpha+3$ additional primes independently in that interval. Restart on a duplicate, a degree drop or a different profile. Otherwise recover $H$ by CRT and rational reconstruction from all $4B_\alpha+4$ images.

\smallskip\noindent\emph{Deterministic enumeration.}
Sieve consecutive primes in batches of sizes $1,2,4,\ldots$. Discard primes dividing $\lc(f)$. Group the accumulated images by profile. Once a group with profile $\alpha$ has at least $4B_\alpha+4$ images, reconstruct $H$ from that group and return it.

\begin{theorem}[Modular reconstruction]\label{thm:h}
Random sampling and deterministic enumeration compute $H$ in expected and deterministic time, respectively,
\[
 \soft\big(n^{\omega+1}d(q+1)L\big)\subseteq\soft(n^{\omega+2}d^2L).
\]
\end{theorem}
\begin{proof}
The profile certificate ensures correctness. By Corollary~\ref{cor:good},
at most $B_\delta$ primes fail for the true profile. Thus the first
$5B_\delta+4$ eligible primes suffice for deterministic enumeration.
Doubling the batches costs at most a constant factor.

For random sampling, a union bound over at most $4B_{\max}+4$ draws
bounds the success probability away from zero. A good first draw limits
the trial to $4B_\delta+4$ field calls. An exceptional first draw costs
at most $O(B_{\max})$ calls and occurs with probability at most
$B_\delta/(512(B_{\max}+1)^2)$. The expected number of calls is therefore
$O(B_\delta)$, even including independent retries.

Field computations cost $\soft(n^\omega d B_\delta)$. Product and
remainder trees give cost $\soft(n^2d B_\delta)$ for grouped CRT,
simultaneous input reductions and reconstruction of $O(n^2d)$
coefficients. Random sampling processes the first prime separately and
the confirmation primes together. Even for an exceptional first draw,
the cost includes the extra $\soft(n^2dL)$ input scan. Deterministic
batches repeat the scan only logarithmically often.
An lcm tree gives the minimal common denominator if needed, since each
intermediate divides $|\Delta|$. Substituting
$B_\delta=\soft(n(q+1)L)$ gives the stated bound, including the initial
determinant computation.
\end{proof}

For $D=nd$ and $\max_i\delta_i=O(d)$ the bound becomes $\soft(n^{\omega+1}d^2L)$. If all $\delta_i=d$, then $q=0$ and the cost is $\soft(n^{\omega+1}dL)$.

\subsection{The worst-case size of the explicit form}
\begin{proposition}\label{prop:largeH}
For all sufficiently large $n$, every $d\ge1$ and every integer $b\ge1$, there are inputs of coefficient magnitude at most $2^b$ for which the coefficient bit height of $H$ is $\Omega(n^2db)$ and explicit $H$ requires $\Omega(n^4d^2b)$ bits. Its diagonal consists of monomials.
For coefficient magnitude at most one the corresponding bounds are $\Omega(n^2d)$ and $\Omega(n^4d^2)$.
\end{proposition}
\begin{proof}
Let $n=k+\ell$ with $k,\ell\ge2$ comparable, $a=2^b$, $m=\ell d$, $t_0'=e_1$ and $t'_j=e_{k+j}$ for $1\le j<\ell$. Define the columns of $A$ by
\[
\begin{aligned}
 c_i&=e_{i+1}-ae_i &&(1\le i<k),&
 c_k&=ax e_k-e_1-e_n,\\
 c_{k+j}&=t'_j-x^dt'_{j-1} &&(1\le j<\ell),&
 c_n&=x^dt'_{\ell-1}.
\end{aligned}
\]
In the quotient by the column module, unit eliminations express all generators in terms of $e_1$ and leave just the relation $x^m e_1=0$.
In particular $e_i=a^{i-1}e_1$ for $i\le k$ and $e_n=(a^kx-1)e_1$.
The quotient is cyclic of order polynomial $x^m$ and $e_n$ generates it. Put $R_m=\sum_{j=0}^{m-1}a^{kj}x^j$.
Then $e_1=-R_m e_n$. Reducing each $e_i$ for $i<n$ to a multiple of $e_n$ of degree below $m$ gives the Hermite columns, with last column $x^m e_n$.
Indeed the resulting triangular matrix lies in the module and its determinant has degree $m$, so it generates the module.
In particular
\[
 H_{ni}=a^{i-1}R_m\quad (1\le i\le k).
\]
Each of the $\Omega(km)$ coefficients at indices $j\ge m/2$ has $\Omega(kmb)$ bits.
This proves both bounds.
For magnitude one replace the first chain by $e_2=e_1$, $e_{i+1}=e_i+e_{i-1}$ for $2\le i<k$, and use $c_k=xe_k-e_1-e_n$.
The coefficient of $e_1$ in $e_k$ is a Fibonacci number of bit length $\Theta(k)$, which gives the analogous bounds with $b=1$.
\end{proof}

For example, with $k=\ell=2$, $d=1$ and $a=2$ the construction gives
\[
 A=\begin{pmatrix}-2&-1&-x&0\\1&2x&0&0\\0&0&1&x\\0&-1&0&0\end{pmatrix},
 \quad
 H=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\\1+4x&2+8x&x&x^2\end{pmatrix}.
\]
Proposition~\ref{prop:prefix} and Corollary~\ref{cor:good} give the matching storage bound $\soft(n^4d^2L)$.
The construction shows that the degrees and coefficient heights can grow together.
This worst-case comparison does not require every coefficient to attain the maximum bit length. For $n=1$, for example, monic normalization produces only $O(dL)$ bits.

\section{Exact rational multiplication from bounds on minors}\label{sec:dense}

The exact solver in \secref{sec:structured} needs a height bound that
controls matrix products throughout elimination. Entry denominators
alone give little information about minors. For example, the nonzero
entries of $I_m/2$ have denominator two, but its determinant has
denominator $2^m$. We bound the common denominator of all minors and
their largest magnitude. Under these bounds we adapt two ideas from
integer inversion~\cite{Li26} to arbitrary rational matrices. Removing
cyclic subgroups gives fractional parts. Absolute approximations then
recover integer parts.

For a rational matrix $X$ let $d_*(X)$ be the least positive common denominator of the determinants of all square submatrices. Include the empty determinant $1$. Define
\[
 \mathcal H(X)=\log d_*(X)+
       \log\max_{I,J:\, |I|=|J|}|\det X[I,J]|.
\]
Submatrices and transposes do not increase this number.
For matrices of dimensions at most $m$, multiplication, addition and horizontal or vertical concatenation have height at most the sum of the input heights plus $O(m\log(2m))$.
For multiplication use Cauchy--Binet.
For concatenation expand a minor on the selected columns or rows.
For addition expand by multilinearity and then apply the same rule.
The product of the two common denominators clears every term.
In particular an integer matrix with $b$-bit entries has height $O(m(b+\log(2m)))$. Throughout Sections~\ref{sec:dense} and~\ref{sec:structured}, height means $\mathcal H$ unless entry bit lengths are specified. Bounds on $\mathcal H$ are used only in the analysis.
The algorithms never enumerate minors.

\begin{lemma}[Product of rational matrices]\label{lem:dense}
Given two rational matrices of dimensions at most $m$ with $\mathcal H(X),\mathcal H(Y)\le B$ and $B\ge m$, one can compute $XY$ deterministically in $\soft(m^2B)$ bit operations. Entries may be in reduced form or with a common denominator of $O(B)$ bits.
It is enough that these assumptions hold up to polylogarithmic factors.
\end{lemma}
\begin{proof}
Pad with zeros to order $m$. We compute $XY$ modulo one and approximate
each entry to absolute error below $1/4$. Given a residue $r\in[0,1)$
and an approximation $z$, we recover the exact entry as
$r+\operatorname{round}(z-r)$, even for negative entries.

The two computations use different decompositions. For fractional parts,
$d_*(X)$ and $d_*(Y)$ bound the total bit lengths. For approximations,
a determinant on the pivot rows and columns gives the bound. Both use
fast scalar arithmetic and balanced trees for sums of fractions, gcds
and simultaneous remainders. A sum costs quasi-linear time in the total
operand length because the product of the denominators clears each
subtree. An lcm tree gives a common denominator for the entries.

\smallskip\noindent\emph{Finite denominators.}
For $X$ put $\mathcal G_X=(X\Z^m+\Z^m)/\Z^m$. Its order is $d_*(X)$.
Indeed integral unimodular transformations on both sides preserve the order and the common denominator of the minors, by Cauchy--Binet in both directions.
Apply Smith form to an integer multiple of $X$ for the proof only.
On the resulting rational diagonal the nonzero entries in lowest terms have denominators $d_1,\ldots,d_s$ in reverse divisibility order.
For each prime the largest denominator valuation of a minor is the sum of the negative parts of the diagonal valuations, attained by taking those diagonal entries.
The group order has precisely that valuation.

Start with $Z=X\bmod 1$. The least common denominator $d$ of its entries
is the group exponent. Stop if $d=1$. Otherwise we seek an element $u/d$
of order $d$, with $0\le u_i<d$. The order of a column of $dZ$ modulo
$d$ is $d$ divided by the gcd of $d$ and its entries. Combine columns
successively, maintaining an element whose order is the lcm of the
orders seen so far.

To merge the old and new vectors of orders $a,b$, split $d$ into two
coprime parts. The first contains all prime powers in $d$ supported on
primes dividing $b/\gcd(a,b)$. Compute it as
$\gcd(d,(b/\gcd(a,b))^{\ceil{\log d}})$ by modular powering.
Choose $e$ equal to one modulo the first part and zero modulo the
second. Take $e$ times the new vector plus $(1-e)$ times the old one.
At each prime this selects the larger order valuation, giving order
$\operatorname{lcm}(a,b)$.

Since $\gcd(d,u_1,\ldots,u_m)=1$, obtain $\lambda^\mathsf T u\equiv1\bmod d$ by extended gcd, reducing the coefficients modulo $d$ at each update.
Take $v^\mathsf T=\lambda^\mathsf T(dZ)\bmod d$ and replace $Z$ by $Z-uv^\mathsf T/d$ modulo one.
On the group this is the map $I-u\lambda^\mathsf T$, with kernel exactly the cyclic subgroup generated by $u/d$.
Indeed every element $z$ is killed by $d$, so a kernel element satisfies $z=u(\lambda^\mathsf T z)$ with $\lambda^\mathsf T z$ a multiple of $1/d$ modulo one. Conversely $\lambda^\mathsf T u\equiv1\bmod d$ kills the generator under this map.
The order drops by $d$ and the next exponent divides $d$.
The initial scan costs $\soft(m^2 B)$.
Each stage uses $O(m^2)$ scalar operations up to logarithms on $O(\log d)$-bit residues, including the column merges and the conversion of the residual to its next denominator. Charge this conversion to the current $\log d$.
Thus
\[
 X=U+\sum_i u_i v_i^\mathsf T/d_i,\qquad
 Y=V+\sum_j a_j b_j^\mathsf T/e_j,
\]
where $U,V$ are integral, the term vectors are integral residues, the denominators decrease by divisibility, and $\sum_i\log d_i=\log d_*(X)\le B$ and $\sum_j\log e_j=\log d_*(Y)\le B$. Obtain $U,V$ by balanced summation. Entries have $O(B+\log(2m))$ bits.

\smallskip\noindent\emph{Multiplying the fractional parts.}
The integral product $UV$ contributes zero modulo one. For the mixed
terms, simultaneously reduce $U$ modulo the $e_j$ and $V$ modulo
the $d_i$, then use matrix-vector and outer products.

For each $i$, the indices $j$ with $e_j\le d_i$ form a suffix.
Merge the decreasing lists once to locate all suffix starts. Compare
lengths before digits and charge each common prefix to the index that
advances. Skip empty suffixes. By divisibility, the first $e_j$ in
each nonempty suffix is a common denominator at most $d_i$.

Build suffix matrices backwards in total $\soft(m^2B)$ time.
Each entry has magnitude at most the number of terms times the largest
denominator in the suffix, so each intermediate numerator uses
$O(\log e_j+\log(2B))$ bits. A suffix $P/e_j$ contributes
$u_i(v_i^\mathsf T P)/(d_i e_j)$. One matrix-vector product and one
outer product compute it in $\soft(m^2\log d_i)$ bit operations.
Reverse the roles for the remaining pairs $d_i<e_j$.

The total length per output entry is $\soft(B)$ before balanced summation.
The resulting denominator divides the product of the two common entry denominators of $X,Y$ and has at most $2B+1$ bits.
This proves the asserted cost modulo one.

\smallskip\noindent\emph{Absolute approximation.}
Round $X$ to the nearest integer matrix. Until the residual vanishes,
choose an entry $\rho_i$ of largest absolute value, with column $u_i$
and row $v_i^\mathsf T$. Subtract $u_i v_i^\mathsf T/\rho_i$ rounded
entrywise to the nearest integer. Each step clears the pivot row and
column and preserves all previously cleared rows and columns, so at
most $m$ steps suffice. Reusing letters locally, write
\[
 X=E+\sum_i u_i v_i^\mathsf T/\rho_i,\qquad
 Y=F+\sum_j a_j b_j^\mathsf T/q_j .
\]
Here $\|u_i\|_\infty,\|v_i\|_\infty\le |\rho_i|$, with the analogous bounds for $Y$, and $\|E\|_{\max},\|F\|_{\max}\le m+1$ from the accumulated rounding errors.

The determinant of $X-E$ on the ordered pivot rows and columns equals $\prod_i \rho_i$.
Indeed, list the pivot rows and pivot columns separately in chronological order.
The restricted matrix of columns $u_i$ is lower triangular and the restricted matrix of rows $v_i^\mathsf T$ is upper triangular.
Both have diagonal $\rho_i$, with a single intervening factor $\diag(1/\rho_i)$. Expand this determinant using minors of $X$ and $E$.
The former have magnitude at most $2^B$ and the latter at most $2^{O(m\log(2m))}$ by Hadamard.
Thus, with $h_i=1+\ceil{\log(1+|\rho_i|)}$, $k_j=1+\ceil{\log(1+|q_j|)}$,
\[
 \sum_i h_i+\sum_j k_j=O(B+m\log(2m)).
\]
At step $i$ the current residual is bounded by $|\rho_i|$ and the next one by $2|\rho_i|+1$.
Thus a full scan and update cost $\soft(m^2h_i)$, and similarly for $Y$.
The elimination costs $\soft(m^2B)$ in total. Form $E,F$ exactly by balanced summation.
Compute their signed binary expansions once to the highest required precision.
Shorter truncations use the corresponding prefixes. Alternatively, prepare these truncations in advance by successively halving the precision.

\smallskip\noindent\emph{Products at unequal precisions.}
Put $b=100\ceil{\log(2m)}$. For $|\rho_i|\ge |q_j|$ use
\[
 \frac{u_i}{\rho_i}
 \left(\frac{(v_i^\mathsf T a_j)b_j^\mathsf T}{q_j}\right).
\]
Round the parenthesized row to $b$ fractional bits, sum it over such $j$ at fixed $i$, then form the outer product and round to $b$ fractional bits. Errors in the row are multiplied by at most one in each entry. Group the other pairs by $j$ using the transposed computation.
The row or column work per pair is $\soft(m(h_i+k_j+b))$ and the outer product work per group is $\soft(m^2(h_i+b))$ or $\soft(m^2(k_j+b))$. 

Each entry of the inner row has magnitude at most $m|\rho_i q_j|\le m|\rho_i|^2$.
Consequently the sums of rounded rows have $O(h_i+b+\log(2m))$ bits in the first grouping.
The second grouping is symmetric.
Since each side has at most $m$ terms, the combined cost up to logarithms is
\[
 \sum_{i,j}m(h_i+k_j+b)
 +m^2\left(\sum_i(h_i+b)+\sum_j(k_j+b)\right)=\soft(m^2B).
\]

For the product of the $i$th term with $F$, take the entries of $F$ to $h_i+b$ fractional bits from the stored prefixes, multiply exactly using the rank-one factorization and round the answer to $b$ fractional bits.
The error per entry is at most $(m+1)2^{-b}$ since the rank-one matrix has maximum entry magnitude at most $|\rho_i|<2^{h_i}$.
The work is $\soft(m^2(h_i+b))$. Treat $E$ times the $j$th term symmetrically. 

For $EF$ take $b$ fractional bits in each input and use ordinary cubic multiplication at this short precision.
It fits the budget because $B\ge m$.
The entrywise error here is at most $4(m+1)^2 2^{-b}$.
Use balanced trees for the final exact additions of dyadic numbers.
The total operand length per output position is $\soft(B)$ by the pivot sum. Repeated additions to an accumulator of maximum precision could instead cost a factor $m$ more. 

There are at most $m^2$ paired row roundings, $2m$ group roundings and $2m$ mixed terms.
The total entrywise error is at most $20(m+1)^3 2^{-b}<1/4$. Together the two computations cost $\soft(m^2B)$, including conversion of the final answers to lowest terms.
\end{proof}

\section{Structured rational systems and ordered rank profiles}\label{sec:structured}
Using \lemref{lem:dense}, we solve rational systems from a compact
description of the coefficient matrix. We select a column basis in the
prescribed order and use it for all right-hand sides. This order matters
in \secref{sec:explicit}, where the first dependence in a chain determines
a Hermite degree.

We say that $X$ has height budget $B$ if $\mathcal H(X)=O(B)$.
Write $Z_j$ for the ordinary lower
shift with $Z_j e_i=e_{i+1}$ for $i<j$, $Z_j e_j=0$.
Use the displacement $\mathcal D(X)=Z_h X-X Z_k$ for a
matrix with $h$ rows and $k$ columns.
A displacement factorization of width $r$ is an identity $\mathcal D(X)=UV\tr$ with $r$ columns in each factor.
The ordered column rank profile lists, in order, the columns that increase the rank of the prefix.
It is defined even when some leading columns vanish.
All rank tests and Gram matrices in this section are over $\Q$.

\begin{theorem}[Structured solve and column rank profile]\label{thm:structured}
Fix $1\le b\le m$ and $B\ge m\log(2m)$. Let $M$ be a symmetric
positive semidefinite rational matrix of order $m$ with
$\mathcal D(M)=UV\tr$ of width $O(b)$ and
$\mathcal H(M),\mathcal H(U),\mathcal H(V)=O(B)$.
One can deterministically find the ordered column rank profile
$I$ and apply the inverse of $M[I,I]$ to a block $Y$ of $O(b)$ right-hand sides with $\mathcal H(Y)=O(B)$, in $\soft(mbB)$ bit operations.
This bound on minors is joint across the block.
The input consists of the displacement factors and access to $O(b)$ specified rows and columns of $M$.
The cost of supplying them is additional.
The dimensions and the fixed partitions of the shifts specify the requests.

For a rational rectangular matrix $T$ with at most $m$ rows and columns, assume the corresponding access, $\mathcal D(T)=UV\tr$ of width $O(b)$ and $\mathcal H(T),\mathcal H(U),\mathcal H(V),\mathcal H(Y)=O(B)$.
The same cost suffices to find its column rank profile and solve $TX=Y$ for $O(b)$ right-hand sides, with $X$ supported on that profile, or to detect inconsistency.
In particular an integer matrix of entry bit length at most $t$ can be read in full within this bound if $B\ge m(t+\log(2m))$.
\end{theorem}
\paragraph{\emph{Proof strategy.}}
We first multiply a matrix of small displacement width by a block of columns.
We then recurse on a positive semidefinite matrix, allowing zero pivots and retaining boundary terms at each split.
To prevent height bounds from growing by a constant factor at every level, we express each node directly in terms of the original matrix.
Finally, we reduce the rectangular problem to its Gram matrix.

Three height bounds for matrices of dimensions $O(m)$ will be used
throughout. First, submatrices retain the budget. Second, a constant
number of sums, products, transposes and concatenations preserves an
$O(B)$ budget. The minor expansions have at most $2^{O(m\log(2m))}$
terms, each using at most one minor per input occurrence.

Third, eliminating a nonsingular principal block gives a Schur complement
of budget $O(B)$. Its minors are bordered minors of the original matrix
divided by the same pivot determinant. Clearing the common minor
denominator in each ratio bounds both the common denominator and the
numerators by $2^{O(B)}$. Complementary minors give the same bound for
inverses of nonsingular submatrices. Store each rational entry in lowest
terms after every exact operation. An lcm tree can also give a common
denominator in time quasi-linear in the number of positions times $B$.

\subsection{Multiplication by a block of columns}
Let $X$ have $h$ rows and $k$ columns, let $s=\max\{h,k,b\}$, and suppose that $X$ and the factors of $\mathcal D(X)=UV\tr$ have the bounds in the theorem.
To multiply $X$ or $X\tr$ by a block of $O(b)$ columns, pad with zero rows and columns to order $b\ell$, where
$\ell=\lceil s/b\rceil$. The padded displacement needs at most
one extra outer product, inserting the old last row immediately
below its old position if rows were appended. Cut this longer
shift into $b$ consecutive chains of length $\ell$. For the
resulting shift $S$, the displacement
\[
 SX-XS=UV\tr+(S-Z_{b\ell})X-X(S-Z_{b\ell})
       =\widehat U\widehat V\tr
\]
uses the padded factors and matrices of coordinate vectors paired
with the rows at chain ends and columns at chain starts. The
augmented factors have width $O(b)$ and budget $O(B)$, using
only these row and column requests in addition to the old last
row. To see this, the entire list of requested rows is one
submatrix, and likewise for the columns.

Order the chains in parallel by position, so $S$ now shifts
$\ell$ consecutive blocks of length $b$. Let $E$ inject at
the first block. Then
\[
 X-SXS\tr=GH\tr,\qquad
 G=[XE,\,-\widehat U],\qquad H=[E,\,S\widehat V].
\]
Telescoping gives $X=\sum_{j=0}^{\ell-1} S^jGH\tr(S\tr)^j$,
with an identical formula for $X\tr$ exchanging $G,H$.
For a block of right-hand sides $Y$ of budget $O(B)$, write
$G_i,H_i,Y_i$ for row blocks, indexed from zero. Compute
\[
 P_j=H\tr(S\tr)^jY=\sum_{i=0}^{\ell-1-j}H_i\tr Y_{i+j},
 \qquad
 (XY)_k=\sum_{j=0}^k G_{k-j}P_j .
\]
The first formula uses reversed $H_i\tr$ and coefficients
$\ell-1+j$ of the convolution. The second keeps the first
$\ell$ coefficients of the ordinary convolution.

Both convolutions cost $\soft(\ell b^2B)$ bits. Evaluate and interpolate
at $0,\ldots,2\ell-2$. To bound the heights at these points, write
$\sum_i z^i G_i$ as the product of $[I,zI,\ldots,z^{\ell-1}I]$ with $G$.
The left factor has rank $b$, and its nonzero minors have bit size
$O(b\ell\log(2m))$. The same argument applies to reversed blocks.

The second convolution uses only part of the first. To bound the
evaluations after truncation, use the identity
\[
 P(z)=\sum_{j=0}^{\ell-1}z^jP_j=H\tr(I-zS\tr)^{-1}Y.
\]
The inverse bound for the integer matrix $I-zS\tr$ gives the middle
factor budget $O(B)$. Thus Lemma~\ref{lem:dense} applies to the second
convolution without a bound on arbitrary minors of the stacked $P_j$.
The entries of the $P_j$ have magnitude at most $2^{O(B)}$ and a common
denominator dividing the product of the common denominators of $H$ and
$Y$. At each of the $2\ell-1$ points, both matrix products have dimensions
$O(b)$ and cost $\soft(b^2B)$ bit operations by Lemma~\ref{lem:dense}.

Clear common denominators for scalar evaluation, then restore the rational scales \emph{before} each matrix product in Lemma~\ref{lem:dense}.
This step matters because scaling a matrix by $c$ multiplies each order-$j$ minor by $c^j$.
For interpolation, the product of the common denominators of the two convolution inputs clears all evaluated products at once.
A product
tree of the monic linear factors at the evaluation points has
coefficient bit lengths $O(\ell\log(2m))$. At each reduction the
input polynomial has degree $O(\ell)$, and division by a product
of these factors increases bit lengths by $O(\ell\log(2m))$ at
most. Indeed the degree-$j$ coefficient of the reciprocal of
$\prod_{i=1}^r(1-z_i x)$ has magnitude at most
$\binom{r+j-1}{j}(2\ell)^j$ for these roots, by expanding the geometric series. Reversed monic division only requires $j=O(\ell)$, and the final subtraction obeys the same bit bound. Fast monic division at this cap can use reduction modulo a power of two with signed recovery.
For interpolation at $0,\ldots,q$ with $q=2\ell-2$, the derivative denominators
$(-1)^{q-i}i!(q-i)!$ all divide $q!$. Clear them by this common
multiple. Combining Lagrange numerators by the same product tree
uses heights $\soft(B)$. Thus each scalar evaluation or interpolation
batch costs $\soft(\ell B)$, within the stated bound over all
$O(b^2)$ positions. Divide back the known scales and reduce. The cost of one application, including the evaluated products, is $\soft(\ell b^2B)=\soft(sbB)$.

\subsection{Elimination with zero pivots}
For any positive semidefinite $X$ write $I_X$ for its ordered
column rank profile, $P_X$ for the diagonal selector of $I_X$,
and $W_X$ for the inverse of $X[I_X,I_X]$ extended by zero
rows and columns. At rank zero take $W_X=0$. A Gram representation
shows that $X[I_X,I_X]$ is positive definite and
$X W_X X=X$. In a principal split
\[
 X=\begin{pmatrix}A&C\tr\\ C&D\end{pmatrix},
 \qquad L=[-CW_A,\ I],\qquad F=D-CW_A C\tr ,
\]
we have $CW_A A=C$, since $A$ and $C$ come from the same first
set of Gram vectors. Thus $LX=[0,F]$. The matrix $F$ is the
Gram matrix of the remaining vectors after orthogonal projection
off the span of the first vectors. The ordered profile of $X$
is the concatenation of the profiles of $A$ and $F$, using
their original indices. Block inversion on the selected indices
gives
\begin{equation}\label{eq:structured-inverse}
 W_X=\begin{pmatrix}W_A&0\\0&0\end{pmatrix}+L\tr W_F L.
\end{equation}

We need to represent $W_X$ compactly even if many columns are
discarded. Suppose $\operatorname{rank}\mathcal D(X)\le r$.
There are at most $r$ transitions from a discarded index $i$ to a
selected index $i+1$. Indeed write $Xw_i=0$ with $w_i=e_i$
plus a combination of earlier coordinate vectors. Then
$\mathcal D(X)w_i=-XZ w_i$ is minus column $i+1$ plus earlier
columns. These vectors are independent by their last selected
indices. There are at most $r+1$ reverse transitions. Hence
$\mathcal D(P_X)$ has at most $2r+1$ nonzero entries, forming
a signed partial permutation. Its coordinate factors have negligible
height. Set
\[
 P=P_X,\qquad R=PXP+I-P,\qquad R^{-1}=W_X+I-P .
\]
Using the commutator product rule and
$\mathcal D(R^{-1})=-R^{-1}\mathcal D(R)R^{-1}$ gives
\begin{align*}
 \mathcal D(R)&=\mathcal D(P)XP+P\mathcal D(X)P+
                 PX\mathcal D(P)-\mathcal D(P),\\
 \mathcal D(W_X)&=-R^{-1}\mathcal D(R)R^{-1}+\mathcal D(P).
\end{align*}
These identities produce factors of width $O(b)$ from those of
$X$ of width $O(b)$, using only a constant number of applications
of $X$ and $W_X$ to $O(b)$ columns. All budgets are $O(B)$
whenever $X,W_X$ and the original factors have these budgets.

\subsection{Recursive construction}
At a node of order $s>b$, split as equally as possible, and
write $Z=\left(\begin{smallmatrix}Z_1&0\\ J&Z_2\end{smallmatrix}\right)$,
$J=e_1e_{\rm last}\tr$ in the child dimensions. If
$\mathcal D(X)=UV\tr$, then
\begin{equation}\label{eq:structured-schur}
 \mathcal D(A)=U_1 V_1\tr+C\tr J,\qquad
 \mathcal D(F)=(LU)(LV)\tr-FJ W_A C\tr.
\end{equation}
Here subscript $1$ restricts to the first child. The first identity
is the leading block of the commutator. The second follows by
multiplying the commutator by $L,L\tr$ and using $LX=[0,F]$.
In detail, $LZX L\tr=Z_2F$, whereas $LXZL\tr=FZ_2-FJW_A C\tr$.
Thus the correction at the left edge of the new interval must be retained.
For example, with $X=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$, $F=3/2$ and $L\mathcal D(X)L\tr=3/4$.
The correction subtracts $3/4$, as required for a scalar displacement.

First obtain the displacement and requested rows and columns of $A$
from the representation of $X$. Below the root, obtain these rows and
columns by applying the parent matrix to coordinate columns. Recurse
on $A$. Using the resulting representation of $W_A$ and applications
of $X$, form the factors and requested rows and columns of $F$.
Embedding and restricting a block of columns lets us apply $C$ and its
transpose without forming a dense off-diagonal block. Use $F=LXL\tr$.
The boundary correction needs only $F e_1$ and $CW_A e_{\rm last}$.

Recurse on $F$. By \eqref{eq:structured-inverse}, applying $W_X$ to
$O(b)$ columns takes a constant number of applications of $W_A,W_F,X$.
Use this formula to construct the displacement factors and requested
rows and columns of $W_X$ as above. Subsequent calls use the stored
representation without traversing the children.

At $s\le b$ obtain the full matrix by access or application.
The dense base case uses the same Gram splitting and
\eqref{eq:structured-inverse} down to scalar pivots, now storing
full matrices and using Lemma~\ref{lem:dense} at each step.
For scalar $x$ return $1/x$ when $x>0$ and zero otherwise.
At width $j$ the dense nonrecursive work costs $\soft(j^2 B)$,
giving $\soft(s^2 B)$ for the base case. Its application to
$O(b)$ columns fits $\soft(b^2B)$.

\subsection{A height bound uniform in the recursion depth}
We can bound all recursive nodes at once by returning to the original Gram matrix $M$. Index its positions by
$1,\ldots,m$. For the node on $(a,c]$, let $I_a$ be the
selected indices among $1,\ldots,a$ and $K=(a,m]$. Define
\[
 \Pi_a=E_K\tr-M[K,I_a]M[I_a,I_a]^{-1}E_{I_a}\tr,\qquad
 M^a=\Pi_a M\Pi_a\tr ,
\]
where $E_J$ injects coordinates at $J$ and an empty term is zero.
By the Gram interpretation, the node matrix is the restriction of $M^a$ to $(a,c]$.
Eliminating the previously selected indices in two stages gives the same projection as eliminating them all at once.
Since the selected vectors are independent, the projection coefficients are unique, so both methods give the same residual coordinate combinations.
The minor bounds therefore give $\Pi_a$, the node matrix and its selected inverse a budget of $O(B)$ independent of depth.

More explicitly, let $U_0,V_0$ be the original factors at $M$.
The node factors may be stored as the leading $c-a$ rows of
$\Pi_a U_0,\Pi_a V_0$ together with at most two outer products. With $X$ the node matrix and $e_1,e_{\rm last}$ in its dimensions, they are
\[
 -X e_1 b_a\tr\quad(a>0),\qquad
 M^a[(a,c],\{c+1\}]\,e_{\rm last}\tr\quad(c<m).
\]
Here $M^a$ keeps the original labels.
The vector $b_a$ records the coefficients of coordinate $a$ when projecting the vectors in $(a,c]$ onto the preceding selected vectors.
It is zero if $a\notin I_a$. Otherwise it is column $a$ of $M[(a,c],I_a]M[I_a,I_a]^{-1}$, with the original column labels.

A left child restricts the first boundary term, discards the second upon restriction of the right factor, and adds $C\tr J$ at the new right end.
For a right child $L$ transports the original factors to the new projections by uniqueness.
The old first term vanishes because $LX e_1=0$.
The new first term is $-FJ W_A C\tr$ from \eqref{eq:structured-schur}. Its row factor records the coefficients on the last coordinate of the eliminated interval. Expressing the projected vectors in the original coordinates changes only coefficients on still earlier indices, so that factor is the required one.
The second term is transported by $L$ on both sides.
In particular $Le_{\rm last}=e_{\rm last}$ in the new dimensions, and the boundary column becomes the cross column after projection by the Schur formula.
At each split discard the obsolete outer product as soon as it vanishes.
The surviving two boundary terms have factors drawn from the displayed projections and residuals, all of height $O(B)$.
Consequently the stored width is at most the original width plus two, and each factor has height $O(B)$ uniformly in depth.
The original projections themselves need never be computed.
All temporary matrices at a node use a constant number of
operations on the bounded data or on the corresponding child
inverses. The same argument applies within the dense base case.

\begin{proof}[Completion of Theorem~\ref{thm:structured}]
A node of size $s>b$ now has nonrecursive cost $\soft(sbB)$.
At any depth the node orders sum to at most $m$.
The depth is $O(1+\log(m/b))$ and the $O(m/b)$ dense leaves cost $\soft(b^2B)$ each.
This gives $\soft(mbB)$ including one final application of the selected inverse.

For $T$ of size $h\times k$ put $M=T\tr T$. Write $Z_h,Z_k$
for the two shifts, $P_h^-=I-Z_h\tr Z_h$ and
$P_k^+=I-Z_k Z_k\tr$, the last and first coordinate projectors.
Then
\[
 \mathcal D(T\tr)=Z_k\mathcal D(T)\tr Z_h+
             Z_k T\tr P_h^- - P_k^+T\tr Z_h,\qquad
 \mathcal D(M)=\mathcal D(T\tr)T+T\tr\mathcal D(T).
\]
A constant number of applications of $T$ and $T\tr$ now gives bounded displacement factors and the required Gram columns without forming the full Gram matrix.
When both dimensions are at most $b$ use dense multiplication.
If only one is below $b$, use the rectangular construction with $s=\max\{h,k,b\}$.
Since $M$ and $T$ have the same kernel, they have the same prefix
dependencies and ordered column rank profile. Set $X=W_M T\tr Y$.
If $Y=T X_0$, then $T\tr Y=M X_0$ and $M W_M M=M$ imply
$X-X_0\in\ker M=\ker T$. Thus $X$ solves every consistent system,
and the zero rows of $W_M$ impose the claimed support. An exact check
of $TX=Y$ detects inconsistency.
\end{proof}

\section{Explicit Hermite form from a quotient pairing}\label{sec:explicit}

Work in the $D$-dimensional quotient $\mathcal V=\R^n/A\R^n$.
Pairing with a basis of the quotient for $A\tr$ gives coordinates
on $\mathcal V$. We choose this basis modulo one prime, then work
over $\Q$. In the order specified below, the first dependence in
each chain $e_i,xe_i,x^2e_i,\ldots$ determines a diagonal degree.
The corresponding relations give the columns of $H$.

\begin{theorem}[Explicit column Hermite form]\label{thm:uniform}
For every nonsingular $A\in\Z[x]^{n\times n}$ of degree at most $d\ge1$,
\algref{alg:h-lv} (Las Vegas) and \algref{alg:h-det} (deterministic)
compute the explicit column Hermite form over $\R$ in
\[
 \soft(\BH)=\soft\big(n^3dL(n+D)\big)
\]
bit operations on every execution. Both algorithms determine the diagonal
degrees, even when the leading coefficient matrix is singular. They
return reduced rational coefficients and can supply a common denominator
at the same cost.
\end{theorem}

\subsection{Computing the determinant and adjugate}\label{sec:short-data}
Set $t=t_0+n+\ceil{\log(2N+2)}=\soft(nL)$ and $J=\adj A$.
By \lemref{lem:height}, each minor of $A$ has coefficient $1$-norm
below $2^t$. We compute $f$ and $J$ together by packing coefficients
into integers. This uses only the dense case of
\thmref{thm:structured} and is independent of the polynomial
inversion result of \cite{Li26}.

Set $T_0=2^{t+2}$ and form $Q=A(T_0)$ by signed packing.
The leading term of $f(T_0)$ dominates the lower terms, so $Q$ is
nonsingular. Its entries have $O(dt)$ bits. Ordinary matrix multiplication
gives $Q\tr Q$ with entries of $O(dt+\log n)$ bits.
Hadamard's inequality bounds $\mathcal H(Q\tr Q)$ by $O(ndt)$.
The dense recursion of \thmref{thm:structured} at width $n$ computes
the inverse in $\soft(n^3dt)$ bit operations. The determinant is the
product of the positive scalar pivots by the Schur determinant identity.
Each pivot has $O(ndt)$ bits, so a balanced product tree costs
$\soft(n^2dt)$ even with separate denominators. The inverse has
height $O(ndt)$ by complementary minors, and \lemref{lem:dense} applied
to $(Q\tr Q)^{-1}Q\tr$ gives $Q^{-1}$ within the same overall bound.

The positive square root of $\det(Q\tr Q)$ is $|\det Q|$.
To recover the sign, sieve odd primes until their product exceeds
$|\det Q|$. Since $\log|\det Q|=O(ndt)$, the prime number theorem
bounds the sieve limit by $O(ndt)$. By simultaneous reduction, find
an odd prime that does not divide $|\det Q|$. Computing $\det Q$
modulo this prime distinguishes the two signs. We now have
$f(T_0)=\det Q$ and $J(T_0)=(\det Q)Q^{-1}$. Decode the integers by
scanning their $(t+2)$-bit blocks from the low end with a signed carry.
The coefficients are unique because their magnitudes are below $T_0/2$.
Decoding is quasi-linear in the total padded length, and the complete
preparation costs $\soft(n^2Nt)$ bit operations.

For Hermite recovery we can skip the sign test. Decoding $|\det Q|$
and $|\det Q|Q^{-1}$ preserves $J/f$ because it changes at most the
common sign of $f$ and $J$. If $D=0$, return $I$. For the pairing
construction below assume $D>0$.

\subsection{A dual basis from one prime}\label{sec:dual-basis}
Put $\mathcal V'=\R^n/A\tr\R^n$. For $v\in\mathcal V'$ and
$u\in\mathcal V$ use the Laurent expansion at infinity to define
\begin{equation}\label{eq:laurent-pair}
 \langle v,u\rangle=[x^{-1}]\,v\tr A^{-1}u .
\end{equation}
Changing either representative adds a polynomial, which contributes
nothing to $[x^{-1}]$. For $u\ne0$ in $\mathcal V$, some coordinate
$i$ of $A^{-1}u$ has a nonzero coefficient at $x^{-a-1}$ for some
$a\ge0$. Pairing with $x^ae_i$ detects it. The Smith form gives
both spaces dimension $D$, so the pairing is perfect. The same proof
works over any field in which the determinant retains degree $D$.

Sieve the first $t+2$ eligible primes and reduce $\lc(f)$ modulo all of
them in a batch. Since $0<|\lc(f)|<2^t$, at least two primes survive.
Keep two. The deterministic algorithm uses the first, and the randomized
algorithm chooses between them with one fair bit. This selection costs
$\soft(t)$ bit operations on every execution.

\begin{lemma}[Lifting a basis]\label{lem:dual-basis}
Let $\ell_i$ be the column Hermite diagonal degrees of $A\tr$ modulo
the selected prime. Then the monomials
\[
 \mathcal B'=\{x^a e_i:1\le i\le n,\ 0\le a<\ell_i\}
\]
form a basis of $\mathcal V'$ over $\Q$.
\end{lemma}
\begin{proof}
Over the chosen prime field these $D$ monomials form a basis of the
left quotient by triangular reduction. Pair them with any monomial basis
of the right quotient over that field. By perfectness the resulting
square matrix has nonzero determinant. The rational pairing on the
same two lists reduces to this matrix, since division of $J$ by $f$ at
infinity introduces only powers of $\lc(f)$ in denominators.
Its determinant is therefore nonzero over $\Q$ as well.
\end{proof}

We retain only the lengths $\ell_i$. They give coordinates on
$\mathcal V$ even if they differ from the profile of $A\tr$ over $\Q$.
Choosing these coordinates is independent of predicting the profile
$\delta$ of $A$.

\subsection{Extracting single coefficients}\label{sec:extract-hermite}
For $1\le r\le 2D$ put $c_{ij,r}=[x^{-r}](J_{ij}/f)$.
Define $P(z)=z^{N-d}J_{ij}(1/z)$ and $Q(z)=z^D f(1/z)$. Then
\begin{equation}\label{eq:one-moment}
 c_{ij,r}=[z^{N-d-D+r}]\, P(z)/Q(z).
\end{equation}
A negative target index gives zero. Otherwise apply the even--odd
extraction of Bostan and Mori \cite{BM}. For a target index $m>0$,
truncate both polynomials after degree $m$. In $P(z)Q(-z)$ keep the
coefficients of the same parity as $m$ and in $Q(z)Q(-z)$ keep the
even coefficients. Renumber each list starting at zero.
The denominator product is even, so the desired coefficient now has
index $\lfloor m/2\rfloor$ in the new quotient. At index zero divide
the constant terms.

Initially $m\le2N$. After $a$ steps the coefficient $1$-norms are at
most $2^{O(2^at)}$ by submultiplicativity, while the lengths have fallen
to $O(1+N/2^a)$ by truncation. Thus signed packing and fast integer
multiplication give $\soft(Nt)$ bit operations per step.
There are $O(\log(2N))$ steps. Including reduction of the final fraction,
each requested coefficient costs $\soft(Nt)$, regardless of the degree
of the polynomial part of $J_{ij}/f$.

\subsection{One denominator for all minors}
Why does the solver use the joint height $\mathcal H$ of
\secref{sec:dense}? For $A=2xI_2$, the monomial pairing matrix is
$I_2/2$. The denominator $2$ clears every entry, yet the determinant
has denominator $4$.

\begin{lemma}[Joint height of the pairing]\label{lem:pair}
For the left basis $\mathcal B'$ and any list of right monomials
$x^k e_j$ with $0\le k\le D$, the matrix of pairings has height
$\mathcal H=O(nN(L+\log(2nN)))=\soft(Nt)$. The list may include
the right-hand sides used to recover all Hermite columns.
\end{lemma}
\begin{proof}
For one such monomial let $w=A^{-1}x^k e_j$.
Its largest Laurent exponent is at most $N-d-D+k\le N-d$.
Truncate $w$ to exponents $[-N,N-d]$ and impose the coefficient
equations of $Aw=x^k e_j$ on $[-N+d,N]$. The discarded terms of $w$
cannot affect these equations. For the difference $h$ of two solutions
the coefficients of $Ah$ vanish on this interval and no higher powers
can occur. Hence $\deg(Ah)<-N+d$ and
\[
 \deg h\le (N-d)-D+\deg(Ah)<-D,
\]
where degree denotes the largest exponent at infinity. All solutions
therefore agree at positions $-1,\ldots,-D$.

The same integer coefficient matrix, with $O(nN)$ rows and columns
and entries of magnitude at most $M$, works for all right monomials.
Choose a nonsingular submatrix $E$ of maximum order. Set the unselected
variables to zero and solve on the selected rows. Consistency and
maximal rank imply that this solution satisfies all the equations.
Each right-hand side restricts to a coordinate vector or zero.
The left index $(i,a)$ reads $[x^{-a-1}]w_i$, a uniquely determined
coordinate since $a<\ell_i\le D$. The right index $(j,k)$ selects the
equation at coordinate $j$ and exponent $k$.
Thus the entire pairing matrix is obtained by selecting rows and columns
of one $E^{-1}$, allowing zero padding and repeated indices.

Every minor is consequently zero or a signed subminor of $E^{-1}$.
Jacobi's complementary minor identity gives a common denominator
$|\det E|$ for all of them. Hadamard's inequality bounds the bit lengths
of this determinant and all complementary determinants by
$O(nN(L+\log(2nN)))$. This proves the assertion. The algorithm never
constructs $E$.
\end{proof}

\subsection{Structured access to the pairing matrix}
Order the right monomials $x^ke_j$ by decreasing $j$ and, within each
chain, increasing $k$. For lengths $0\le l_j\le D$, let $\mathcal T(l)$
be the matrix of pairings with $\mathcal B'$ for $0\le k<l_j$.
Reverse the left monomials within each chain. In zero-based local
indices its $(i,j)$ block is
\[
 \mathcal T(l)_{(i,a),(j,k)}=c_{ij,\ell_i-a+k},
 \qquad 0\le a<\ell_i,\quad 0\le k<l_j .
\]
Thus each block is Toeplitz. Empty chains contribute no rows or columns.

\begin{lemma}[Displacement and access]\label{lem:build}
If $\sum_j l_j\le n+2D$, the displacement of $\mathcal T(l)$ has
a factorization of width at most $2n$ whose two factors have joint
height $\soft(Nt)$ each. These factors, any $O(n)$ requested rows
and columns, and the pairing columns for $x^{l_j}e_j$ for all $j$
can be supplied in $\soft(n(n+D)Nt)$ bit operations.
\end{lemma}
\begin{proof}
Let $T=\mathcal T(l)$ and $u=\sum_j l_j$. The displacement is
empty when $u=0$. Assume $u>0$ for the factorization.
In $\mathcal D(T)=Z_D T-TZ_u$, the shifted entries cancel away from
the first row of each block row and the last column of each block column.
Let $E$ and $F$ select these rows and columns, respectively, by taking
the corresponding columns of the identity. Thus
\[
 \mathcal D(T)=E(E\tr\mathcal D(T))+
   \big((I-EE\tr)\mathcal D(T)F\big)F\tr .
\]
Each of the two terms has width at most $n$.
By \lemref{lem:pair} and the minor bounds of \secref{sec:structured},
the two concatenated factors have height $\soft(Nt)$.
Indeed they use only shifts, coordinate projections, differences and
a constant number of concatenations.

Including the right-hand sides, block $(i,j)$ uses at most
$\ell_i+l_j+1$ distinct indices in \eqref{eq:one-moment}, all in
$[1,2D]$. Since $\sum_i\ell_i=D$ and $\sum_j l_j\le n+2D$, there
are $O(nD+n^2)$ requests. Compute each coefficient once and store
it by block. Copying the $O(n(n+D))$ requested entries and taking
differences fits the same bit bound.
\end{proof}

\subsection{Determining the unknown lengths}
The standard monomials $x^ke_i$ with $0\le k<\delta_i$ form a basis
of $\mathcal V$. Triangular reduction gives spanning. For independence,
the first nonzero coordinate $i$ of a nonzero vector $Hw$ equals
$H_{ii}w_i$ and has degree at least $\delta_i$. To find $\delta_i$,
we track the first column omitted in chain $i$ by the ordered column
rank profile. Later columns in that chain may still be independent.

\begin{procedure}[Determining the diagonal degrees]\label{alg:lengths}
Start with $l_i=1$ and all indices unfrozen. In each round compute the
ordered column rank profile of $\mathcal T(l)$ by \thmref{thm:structured}.
Let $a_i$ be the first omitted exponent in chain $i$, or $l_i$ if
the profile includes the whole chain.
\begin{steps}
\step{Truncate} Compute the profile. Freeze every index with $a_i<l_i$.
A frozen index stays frozen, although its length may decrease.
\step{Grow} Set $l_i=a_i$ at frozen indices and $l_i=\min(D,2a_i)$ elsewhere.
\step{Finish} Perform steps 1 and 2 a total of $\ceil{\log D}$ times
(zero times if $D=1$). Compute one final profile and return its counts $a_i$.
\end{steps}
\end{procedure}

\begin{lemma}\label{lem:lengths}
Procedure~\ref{alg:lengths} returns $\delta$. The total initial length is
$n$ and in every subsequent round it is at most $2D$.
\end{lemma}
\begin{proof}
By \lemref{lem:dual-basis}, linear dependence of pairing columns is
equivalent to dependence in $\mathcal V$.
An omission at exponent $k$ in chain $i$ gives a relation in $A\R^n$
with first nonzero position $i$ of degree exactly $k$.
Indeed earlier columns use only lower powers of $e_i$ and coordinates
with larger indices. Hence $k\ge\delta_i$.
Freezing and all subsequent truncations preserve at least $\delta_i$
columns in a frozen chain. An unfrozen chain doubles until its length
reaches $D$. After the prescribed updates every chain therefore contains
its standard monomials. Also, every column counted before a first
omission increases the rank, so $\sum_i a_i\le D$ in every profile.
The update gives total length at most $2D$.

In the final profile, if $l_i>\delta_i$, subtracting column $i$ of $H$
from $x^{\delta_i}e_i$ expresses its class as a combination of earlier
standard monomials, all now present. The first omitted exponent is then
$\delta_i$. If $l_i=\delta_i$ the entire chain is selected, giving the
same count. This includes $D=1$, where no update is needed.
\end{proof}

\begin{example}[An independent column after a gap]
For $A=\left(\begin{smallmatrix}1&0\\-x&x^4\end{smallmatrix}\right)$
we have $e_1=xe_2$ and $x^4e_2=0$. At lengths $(2,2)$ the columns
are $e_2,xe_2,e_1,xe_1$ in that order. The third is dependent, yet
the fourth adds $x^2e_2$. Counting all selected columns for $e_1$
would give one. The first omission freezes its length at zero.
The other length grows to four, giving $(0,4)$.
\end{example}

\subsection{Recovering and certifying the columns}
For a proposed profile $\alpha\ge0$ with $\sum_i\alpha_i=D$,
the matrix $\mathcal T(\alpha)$ is square of order $D$. A single
solve gives the candidate columns. Testing the entries above the
diagonal then certifies the profile.

\begin{procedure}[Recovering the Hermite columns]\label{proc:recover}\leavevmode\par\nopagebreak
\begin{steps}
\step{Prepare} Supply the representation of $\mathcal T(\alpha)$
from \lemref{lem:build}. Pair $x^{\alpha_j}e_j$ with the same left
basis in the same order to obtain the right-hand side for column $j$.
\step{Solve} Apply \thmref{thm:structured} over $\Q$. Reject unless
$\mathcal T(\alpha)$ has rank $D$. Write $u_{ik,j}$ for the solution
coordinate on $x^ke_i$ for right-hand side $j$.
\step{Certify} Reject if $u_{ik,j}\ne0$ for any $i<j$ and $k<\alpha_i$.
\step{Return} Output the columns
\begin{equation}\label{eq:decode}
 \widehat H_j=x^{\alpha_j}e_j-
   \sum_{i=1}^n e_i\sum_{0\le k<\alpha_i}u_{ik,j}x^k .
\end{equation}
\end{steps}
\end{procedure}

\begin{lemma}[Exact profile certificate]\label{lem:recover-profile}
Procedure~\ref{proc:recover} accepts precisely the true profile $\delta$.
On acceptance its output is $H$.
\end{lemma}
\begin{proof}
When $\alpha=\delta$, the standard monomials form a basis, so
$\mathcal T(\delta)$ is nonsingular.
Column $j$ of $H$ has precisely the form \eqref{eq:decode} and lies
in $A\R^n$. Its correction coefficients therefore solve the same system.
Uniqueness gives $\widehat H_j=H_j$ and all upper entries vanish.
If $\delta_i=0$, row $i$ needs no correction. If $\delta_j=D$,
we must still pair $x^D e_j$ to form the right-hand side, even though
the profile computations never used that monomial.

Conversely, for an accepted proposal, every $\widehat H_j$ pairs to
zero with $\mathcal B'$. Perfectness gives $\widehat H=A\widehat U$
for a polynomial matrix $\widehat U$ over $\Q[x]$.
The test in step~3 forces all entries above the diagonal to vanish.
Each correction in row $i$ has degree below $\alpha_i$, so the
diagonal entries are monic of degrees $\alpha_i$ and the row degree
conditions hold. Since $\deg\det\widehat H=\sum_i\alpha_i=D$,
$\det\widehat U$ is a nonzero constant. Uniqueness of the Hermite form
now gives $\widehat H=H$ and $\alpha=\delta$.
\end{proof}

\begin{example}[Full rank alone is insufficient]\label{ex:rank-trap}
Take
\[
 A=\begin{pmatrix}2&x\\-1&0\end{pmatrix},\qquad
 H=\begin{pmatrix}1&0\\-1/2&x\end{pmatrix},\qquad
 \widehat H=\begin{pmatrix}x&-2\\0&1\end{pmatrix}.
\]
Here $d=1$ and $f=x$. Reduction modulo two preserves $D$ but gives
$\alpha=(1,0)$ instead of $(0,1)$. Over $\Q$ we have $xe_1=0$
and $e_2=2e_1$ in the quotient.
Thus $e_1$ is a basis and $\mathcal T(\alpha)$ has full rank.
Without step~3 the procedure would return the displayed $\widehat H$.
The nonzero coefficient $u_{1\,0,2}=2$ forces rejection.
\end{example}

\subsection{Two algorithms and their bit complexity}
Both algorithms use the same dual basis construction and recovery
procedure. A correct modular prediction lets \algref{alg:h-lv} skip
the deterministic search. The time bound holds even if both candidate
primes predict the wrong profile. For example, replace $2$ in
Example~\ref{ex:rank-trap} by the product of the first two eligible
primes. The determinant remains $x$, so both primes survive. Each
gives $(1,0)$ although the true profile is $(0,1)$.

\begin{algorithm}[Las Vegas explicit Hermite form]\label{alg:h-lv}\leavevmode\par\nopagebreak
\begin{steps}
\step{Prepare} Compute $f,J$ as in \secref{sec:short-data}.
Return $I$ if $D=0$. Choose a prime with one fair bit as in
\secref{sec:dual-basis}. Compute the left lengths $\ell$ from $A\tr$
at this prime.
\step{Propose} Compute the column Hermite profile $\alpha$ of $A$ at
the same prime.
\step{Verify} If $\alpha$ is nonnegative with sum $D$, run
Procedure~\ref{proc:recover}. On acceptance return its output.
\step{Finish} Otherwise run \algref{alg:h-det} with the previously
computed $f,J,\ell$ and return its answer.
\end{steps}
\end{algorithm}

\begin{algorithm}[Deterministic explicit Hermite form]\label{alg:h-det}\leavevmode\par\nopagebreak
\begin{steps}
\step{Prepare} Compute $f,J$ as in \secref{sec:short-data} unless
already available. Return $I$ if $D=0$.
If the left lengths $\ell$ are unavailable, compute them using the
first surviving prime of \secref{sec:dual-basis}.
\step{Determine the degrees} Compute $\delta$ by Procedure~\ref{alg:lengths}.
\step{Recover} Return the output of Procedure~\ref{proc:recover} with
$\alpha=\delta$.
\end{steps}
\end{algorithm}

\begin{proof}[Proof of \thmref{thm:uniform}]
For either choice of dual basis, \lemref{lem:lengths} gives the true
profile. Lemma~\ref{lem:recover-profile} accepts exactly this profile
and returns $H$. Thus both algorithms are correct on every execution.

\smallskip\noindent\emph{Preparation.}
Computing $f,J$ costs $\soft(n^2Nt)$. The prime selection costs
$\soft(t)$, and reducing the input costs $\soft(n^2dL)$.
The two field computations together cost at most $\soft(n^3d)$
by \cite[Theorem~1.2]{LNZ17}, using the classical exponent.
All these costs fit $\soft(n(n+D)Nt)$.

\smallskip\noindent\emph{Profiles and solves.}
By \lemref{lem:lengths} and the required sum for a proposed profile,
every pairing matrix used has $D$ rows and at most $n+2D$ columns.
Apply \thmref{thm:structured} with
\[
 m=n+2D,\qquad b=n,\qquad
 B=C_0Nt\ceil{\log(2N)}
\]
for a sufficiently large absolute constant $C_0$.
We have $b\le m$ and $B\ge m\log(2m)$ also for $D<n$.
Lemma~\ref{lem:pair} bounds the joint height of the matrix together
with the entire block of right-hand sides by $O(B)$.
The displacement factors satisfy the same bound by the construction
in \lemref{lem:build}. That lemma also pays for access to all specified
rows and columns. Each profile or solve therefore costs
$\soft(mbB)=\soft(n(n+D)Nt)$, including access.
There are at most $1+\ceil{\log D}$ degree profiles and at most two
recovery attempts.

\smallskip\noindent\emph{Output.}
By Cramer's rule, all solution coordinates are ratios of minors of the
augmented matrix to the same basis determinant. Clearing the joint
minor denominator gives integer numerators and a common denominator,
each of $O(B)$ bits. An lcm tree on the reduced entries gives the
least common denominator if requested.
There are at most $n(D+n)$ coefficient positions, so writing the
columns in \eqref{eq:decode} and reducing or clearing denominators
costs $\soft(n(D+n)B)$.
Since $Nt=\soft(n^2dL)$, the overall bound is
$\soft(n(n+D)Nt)=\soft(\BH)$.
\end{proof}

\begin{corollary}\label{cor:uniform}
The two algorithms match the worst-case explicit output size up to
logarithmic factors. Both admit the profile-sensitive bound
\[
 \soft\big(\min\{\BH,\ n^{\omega+1}d(q+1)L\}\big),
\]
with $\omega=\rho$ available on the retained prime fields.
\end{corollary}
\begin{proof}
Since $D\le nd$, the worst-case upper bound is $\soft(n^4d^2L)$.
Proposition~\ref{prop:largeH} supplies worst-case families of
sufficiently large order with $\Omega(n^4d^2\log M)$ output bits
for $M\ge2$ by taking $b=\lfloor\log M\rfloor$.
Its magnitude-one version gives $\Omega(n^4d^2)$ bits.

Interleave the chosen algorithm with the deterministic enumeration of
\secref{sec:mod-h}, giving each equal time from the outset. In particular,
enumeration can start before the adjugate is ready. Return the first
answer. Both algorithms are exact, and the total work is at most twice
that of the faster one, up to scheduling overhead. By \thmref{thm:h}
and \thmref{thm:uniform}, this gives the stated minimum on every
execution without prior knowledge of $q$.
\end{proof}

\begin{remark}[A larger set of proposal primes]
One can also guarantee a probability greater than one half of
bypassing the deterministic search. With $B_{\max}$ from
\secref{sec:mod-h} choose $r=2^{\ceil{\log(2(B_{\max}+1))}}$.
Sieve the first $r$ eligible primes and choose one uniformly using
$\log r$ fair bits. On a degree drop use the deterministic procedure
immediately. Corollary~\ref{cor:good} excludes at most
$B_\delta\le B_{\max}$ primes, and the sieve costs
$\soft(B_{\max})=\soft(n^2dL)$.
One trial followed, if needed, by the deterministic procedure gives
the same bound on every execution.
\end{remark}

\subsection{Returning the Hermite multiplier}\label{sec:multiplier}
The diagonal degrees of $H$ tell us how large a system to solve for
$U$. The coefficient map of \secref{sec:hermite} recovers all columns
at once, with one right-hand side per column. The parameter $q$ in
\eqref{eq:q} controls the system size.

\begin{theorem}[Explicit Hermite multiplier]\label{thm:multiplier}
Let $A\in\Z[x]^{n\times n}$ be nonsingular of degree at most $d\ge1$.
For any feasible exponent $2<\omega\le3$ as in \secref{sec:arith},
one can deterministically compute the column Hermite form $H$ over
$\R$ and the unique $U\in\GL_n(\R)$ satisfying $AU=H$ in
\begin{equation}\label{eq:mult-cost}
 \soft\!\left(\min\{\BH,\,n^{\omega+1}d(q+1)L\}
                 +n^3(q+1)^2L\right)
\end{equation}
bit operations, without knowing the profile in advance.
Here $\BH=n^3dL(n+D)$ and $q=(n-1)d-D+\max_i\delta_i$.

The worst-case bound $\soft(n^5d^2L)$ is optimal up to polylogarithmic
factors for explicit coefficient lists. For every sufficiently large $n$
and all integers $d,b\ge1$, there are inputs with $\norm A\le2^b$ for
which $U$ alone requires $\Omega(n^5d^2b)$ bits. Inputs with $\norm A=1$
can force $\Omega(n^5d^2)$ bits.
\end{theorem}

\begin{proof}
\emph{Finding the profile.}
For $n=1$ return $U=1/\lc(A_{11})$ and $H=AU$ in $\soft(dL)$ bit
operations. Assume $n\ge2$. Give \algref{alg:h-det} and the deterministic
enumeration of \secref{sec:mod-h} equal amounts of bit work until one
finishes. Both return the exact $H$ by \thmref{thm:uniform} and
\thmref{thm:h}. Its diagonal gives $\delta$, $D=\sum_i\delta_i$ and
$q$. Corollary~\ref{cor:uniform} bounds this stage by the minimum in
\eqref{eq:mult-cost}. Both alternatives cover the initial
$\soft(n^2dL)$ cost of reading and indexing $A$.

\smallskip\noindent\emph{One system for the multiplier.}
Put $K=n(q+1)$, $m=K+nd-D$ and $T=T_\delta\in\Z^{m\times K}$.
Since
\[
 q=\frac{n-1}{n}(nd-D)+\max_i\delta_i-\frac Dn
 \ \ge\ \frac{n-1}{n}(nd-D),
\]
we have $nd-D\le2q$ and $n\le K\le m\le K+2q\le2K$.
Let the $j$th column of $Y\in\Z^{m\times n}$ be $e_{(j,\delta_j)}$
in the indexing of \eqref{eq:coefficient}.

The identity $U=\adj(A)H/\det A$ gives $\deg U\le q$. Stack the
coefficients of each column of $U$ into a column of $X$.
By \lemref{lem:T}, $TX=Y$ and $T$ is injective. Thus $X$ is the
unique solution. We already know the profile, so we can omit the test
of the low coefficients. Even when $D=0$ and $H=I$, we still
need the solve because $U=A^{-1}$ may be nonconstant.

\smallskip\noindent\emph{Displacement and heights.}
Group the rows of $T$ by output coordinate $i$ and the columns by
input coordinate $j$, with exponents increasing within each group.
Block $(i,j)$ has entries
\[
 T_{(i,r),(j,h)}=[x^{\delta_i+r-h}]A_{ij},
 \qquad 0\le r\le q+d-\delta_i,\quad 0\le h\le q .
\]
Here $r$ is the offset from degree $\delta_i$, and missing coefficients
are zero. For $r>0$ and $h<q$, positions $(r-1,h)$ and $(r,h+1)$ agree.
Thus $G=Z_mT-TZ_K$ vanishes outside the first row of each block row
and the last column of each block column. Let $P$ and $Q$ contain
the corresponding coordinate vectors in $\Z^m$ and $\Z^K$, respectively.
Then
\[
 G=P(P\tr G)+\big((I-PP\tr)GQ\big)Q\tr .
\]
The projection removes the intersections already counted by the first term.
The factors $[P\ \ (I-PP\tr)GQ]$ and $[G\tr P\ \ Q]$ have width $2n$.
Their entries and those of $T$ are integers of magnitude at most $2\norm A$.

Choose $B=c\,m(L+\log(2m))$ with $c$ a sufficiently large absolute constant.
Hadamard's inequality bounds the joint minor height of $T$ and of each
factor by $O(B)$. All minors of $Y$ are $0$ or $\pm1$, so $\mathcal H(Y)=0$
for the entire block. From the indexed input we can form $T$ in full,
construct the factors and supply the requested rows and columns in
$\soft(m^2L)$ bit operations.

\smallskip\noindent\emph{Bit cost.}
Apply the rectangular part of \thmref{thm:structured} once, with width
parameter $n$ and all $n$ right-hand sides. The cost is
\[
 \soft(mnB)=\soft(nm^2L)=\soft(n^3(q+1)^2L).
\]
By \lemref{lem:T}, a fixed nonzero maximal minor of $T$ clears all
denominators. The reduced numerators and denominators have $O(B)$ bits.
Writing the $nK$ coefficients in lowest terms and, if desired, computing
a common denominator by an lcm tree cost $\soft(nKB)$, within the same bound.
Together with the first stage this proves \eqref{eq:mult-cost}.
Since $D\le nd$ and $q+1\le nd$, the worst-case cost is $\soft(n^5d^2L)$.

\smallskip\noindent\emph{Counting the output bits.}
Use the family in Proposition~\ref{prop:largeH} with
$k=\lfloor n/2\rfloor\ge3$, $\ell=n-k$, $a=2^b$ and $m_0=\ell d$.
The profile is $(0,\ldots,0,m_0)$, so $q=(n-1)d$.
Put $R=\sum_{j=0}^{m_0-1}a^{kj}x^j$. For $1\le i\le k$ the $i$th
Hermite column is $e_i+a^{i-1}R e_n$. Row $n$ of $AU=H$ gives
$U_{k,i}=-a^{i-1}R$. Rows $k,k-1,\ldots,2$ give
\[
 U_{k-1,i}=\mathbf 1_{i=k}-axU_{k,i},\qquad
 U_{r-1,i}=\mathbf 1_{i=r}+aU_{r,i}\quad(2\le r<k).
\]
The indicators affect only constant coefficients. Hence
\begin{equation}\label{eq:mult-powers}
 [x^j]U_{r,i}=a^{k-r+i-1+k(j-1)}
 \quad(1\le r<k,\ 1\le i\le k,\ 1\le j\le m_0).
\end{equation}
The mean exponent over these indices is $(km_0+k-1)/2$.
Since $a=2^b$, the unsigned binary lengths of these coefficients sum to
\[
 k(k-1)m_0\left(1+\frac{b(km_0+k-1)}2\right)
 =\Omega(k^4m_0^2b)=\Omega(n^5d^2b).
\]

\smallskip\noindent\emph{Inputs of magnitude one.}
For the second family of Proposition~\ref{prop:largeH}, let
$F_1=F_2=1$ and $F_{i+2}=F_{i+1}+F_i$. In the quotient,
$e_i=F_i e_1$ for $i\le k$ and $e_n=(F_kx-1)e_1$.
Thus $U_{k,i}=-F_i\sum_{j=0}^{m_0-1}F_k^jx^j$. The remaining rows give
\[
\begin{aligned}
 U_{k-1,i}&=\mathbf 1_{i=k}-xU_{k,i},&
 U_{k-2,i}&=\mathbf 1_{i=k-1}+U_{k-1,i},\\
 U_{r-1,i}&=\mathbf 1_{i=r}+U_{r,i}+U_{r+1,i}
 &&(2\le r\le k-2).
\end{aligned}
\]
For each positive power the first two values agree, and each subsequent
value is the sum of the preceding two. In the ranges of \eqref{eq:mult-powers},
\begin{equation}\label{eq:mult-fib}
 [x^j]U_{r,i}=F_{k-r}F_iF_k^{j-1}.
\end{equation}
For $j>m_0/2$ each coefficient needs at least
$\lfloor m_0/2\rfloor\log F_k=\Omega(km_0)$ bits.
There are $\Omega(k^2m_0)$ such coefficients, giving $\Omega(n^5d^2)$ bits.

For an integer magnitude cap $M\ge2$, take $b=\lfloor\log M\rfloor$.
Together the two families give $\Omega(n^5d^2(1+\log M))$ bits.
The ratio $(2+\log d+\log M)/(1+\log M)$ is at most $2+\log d$.
This proves worst-case optimality up to polylogarithmic factors.
All counted coefficients are integers, so a positive common denominator
per polynomial or for the entire matrix cannot shorten their numerators.
\end{proof}

\paragraph{\emph{An alternative proof of the worst-case upper bound.}}
Modular inversion recovers $(H,U)$ within the same worst-case bound.
Its dependence on $q$ differs from that in \eqref{eq:mult-cost}.

\smallskip\noindent\emph{Specialization.}
Use the deterministic enumeration in \secref{sec:mod-h}. By
\lemref{lem:profile}, the first successful group has the true profile
$\delta$. Retain $4B_\delta+4$ of its primes, with $B_\delta$ as in
\eqref{eq:capH}. For each retained $p$, \lemref{lem:T} over $\F_p$
gives a maximal minor $\Delta_p$ of $T_\delta$ nonzero modulo $p$.
Using this minor in the proof of Corollary~\ref{cor:good} shows that
both $H$ and $U$ specialize correctly. The minor may depend on $p$.
Any fixed nonzero maximal minor suffices for the height bound over $\Q$.

\smallskip\noindent\emph{Inversion over a prime field.}
Write bars for reduction modulo $p$. Form
\[
 C=\begin{pmatrix}\bar A&-\bar H\\0&I\end{pmatrix},\qquad
 C^{-1}=\begin{pmatrix}\bar A^{-1}&\bar U\\0&I\end{pmatrix}.
\]
Pad $C\tr$ by an identity block to obtain a matrix $F$ of power-of-two
order $r$ with $2n\le r<4n$. Row $i$ of $\bar H$ has degree $\delta_i$.
The sum of the column degrees of $F$ is therefore at most
$\sum_i\max(d,\delta_i)\le nd+D$. The average is at most $d$.
By Zhou, Labahn and Storjohann~\cite[Theorems~8 and~12]{ZLS15},
we can compute
\[
 F^{-1}=R\diag(b_1,\ldots,b_r)^{-1}
\]
with $R$ expanded in $\soft(n^3d)$ field operations.

We need degree bounds before reducing the fractions.
By \cite[Theorem~9 and \S5.1]{ZLS15}, column $R_{*j}$ generates the
polynomial kernel of the matrix obtained by deleting row $j$ of $F$.
Its entries have gcd one, since otherwise dividing the column by the gcd
would give a kernel vector outside its polynomial span.
A B\'ezout combination of the coordinates in
\[
 (\det F)R_{*j}=b_j\adj(F)_{*j}
\]
now gives $b_j\mid\det F$. Thus $\deg b_j\le D$. Since $\det F/b_j$
is a polynomial and each cofactor has degree at most $nd+D$, the
entries of $R$ also have degree at most $nd+D$.
The block of $F^{-1}$ in rows $n+1,\ldots,2n$ and columns $1,\ldots,n$
is $\bar U\tr$. The $n^2$ exact divisions and the transposition cost
$\soft(n^3d)$ field operations.

\smallskip\noindent\emph{Reconstruction and comparison.}
By Corollary~\ref{cor:good}, the first $5B_\delta+4$ eligible primes
suffice. Doubling the batch size changes the count by at most a constant
factor. The retained product exceeds $2^{2B_\delta+1}$, so
\lemref{lem:T} gives unique rational reconstruction.
Each prime has $O(\log(2ndL))$ bits. With $K=n(q+1)$, we have
$nK\le n^3d$ and $B_\delta=\soft(n(q+1)L)$. Including the enumeration
of \thmref{thm:h}, batched input reductions, inversion and reconstruction,
the bit cost is
\[
 \soft\big((n^3d+nK)B_\delta\big)
 =\soft\big(n^4d(q+1)L\big)\subseteq\soft(n^5d^2L).
\]

Since $\omega\le3$ and $q+1\le nd$, both terms in \eqref{eq:mult-cost}
fit the modular bound up to polylogarithmic factors. The two estimates
can differ by a polynomial factor. For $n=s^2$ with $s\ge2$, $d=1$
and $A=\diag(I_{s-1},xI_{n-s+1})$, we have $D=n-s+1$ and $q+1=s$.
Equation~\eqref{eq:mult-cost} gives $\soft(n^4)$ and modular inversion
gives $\soft(n^{9/2})$. This example compares upper bounds only.
The lower bound in \thmref{thm:multiplier} concerns the worst case
over all profiles.

\section{Deterministic Smith form by specialization and projection}\label{sec:integer}
Let $\sigma_i=\Gamma_i/\Gamma_{i-1}$, so $s_i=\mon(\sigma_i)$ and
$\sigma_i\mid\sigma_{i+1}$ in $\Z[x]$. Assume $D>0$.
Evaluating at a large integer radix determines the entire Smith diagonal.
Each determinantal divisor can acquire an extra integer factor, the
\emph{content} of its decoded coefficient list.
We bound these contents using a coefficient array related to \cite[\S4]{KKS87}.
This direct method suffices in bounded dimension.

For larger $n$ we use a smaller radix. The first $n-r$ entries depend
only on the \emph{ratios} of successive contents, which admit tighter bounds.
For the last $r$ entries we project complementary minors using short
blocks of the inverse series. This avoids forming the full adjugate.
The projections give exact local orders at each change of slope.
Convex interpolation fills in the remaining orders.

\subsection{Integer content and a direct construction}
\begin{lemma}[A bounded integer combination]\label{lem:bezout}
Let $M_1,\ldots,M_\nu$ be the $i$-minors of $A$. With
\[
 E=(2N+1)\bigl(t_0+\ceil{\log(2N+1)}\bigr)
\]
there are integer polynomials $a_j$ and an integer $c_i$ such that
\[
 \sum_{j=1}^\nu a_jM_j=c_i\Gamma_i,\qquad 0<|c_i|<2^E.
\]
\end{lemma}
\begin{proof}
By Gauss's lemma $Q_j=M_j/\Gamma_i\in\Z[x]$.
Reorder the minors so that $e=\deg Q_1$ is maximal.
If $e=0$, one nonzero constant quotient suffices.
Otherwise the other $Q_j$ generate the unit ideal modulo $Q_1$ in $\Q[x]$.
Reducing their B\'ezout coefficients modulo $Q_1$ gives polynomials $b_j$ of degree $<e$ with
$1-\sum_{j>1} b_jQ_j=b_1Q_1$. The left side has degree below $2e$, so $\deg b_1<e$ as well.

Thus $\Gamma_i$ lies in the rational span of $x^aM_j$ for $0\le a\le N$.
The coefficient matrix of these polynomials has at most $2N+1$ rows.
Choose a column basis and restrict it to rows giving a nonsingular square matrix.
Its determinant $c_i$ clears the coordinates of $\Gamma_i$ by Cramer's rule.
Each entry is zero or a minor coefficient of magnitude below $2^{t_0}$,
so Hadamard's inequality gives the bound. We never have to form this matrix.
\end{proof}

\begin{corollary}[Exceptional primes]\label{cor:exception}
If $p\nmid\lc(f)\prod_{i=1}^n c_i$, the monic determinantal divisors, and hence the Smith form, specialize correctly modulo $p$. The number of excluded primes is at most $t_0+nE$.
\end{corollary}
\begin{proof}
The primitive polynomial $\Gamma_i$ divides all $i$-minors and divides $f$, so it retains degree and remains a common divisor.
The combination in \lemref{lem:bezout} gives the reverse divisibility.
Take logarithms to bound the number of exceptions.
\end{proof}

\begin{lemma}[Balanced decoding]\label{lem:spec}
Set
\[
 H_0=N+t_0,\quad B_0=H_0+E+3,\qquad T=2^{B_0}.
\]
Then $A(T)$ is nonsingular. If $D_i^{\rm int}$ is its positive $i$th integer determinantal divisor, then
\[
 D_i^{\rm int}=e_i\Gamma_i(T),\qquad 1\le e_i\le |c_i|.
\]
The balanced base-$T$ digits of $D_i^{\rm int}$ are exactly the coefficients of $e_i\Gamma_i$ in increasing order.
\end{lemma}
\begin{proof}
Every primitive divisor of $f$ has coefficients of magnitude below $2^{H_0}$ by \lemref{lem:height}.
At $T$ its positive leading term dominates the sum in magnitude of all lower terms.
This applies in particular to $\pp(f)$ and each $\Gamma_i$.
The integer $\Gamma_i(T)$ divides all the evaluated minors, and \lemref{lem:bezout} shows that their gcd divides $c_i\Gamma_i(T)$.
Hence $e_i$ divides $|c_i|$.
The coefficients of $e_i\Gamma_i$ have absolute value below $2^{E+H_0}<T/2$.
Successively extracting the balanced residue modulo $T$ and dividing the difference by $T$ recovers the coefficients uniquely.
\end{proof}

\begin{procedure}[Full-radix specialization]\label{proc:fullradix}\leavevmode\par\nopagebreak
\begin{steps}
\step{Evaluate} Use the radix $T$ of \lemref{lem:spec}. Form $A(T)$ by signed packing and compute its integer Smith entries $a_1,\ldots,a_n$.
\step{Recover the prefixes} For $i=1,\ldots,n$, decode $D_i^{\rm int}=\prod_{j\le i}a_j$.
Divide the coefficient list by its positive content $e_i$ and set $v_i=D_i^{\rm int}/e_i$.
Put $v_0=1$.
\step{Recover the entries} For each $i$, divide $v_i$ exactly by $v_{i-1}$ in $\Z$.
Decode the quotient in the same radix, make the decoded polynomial monic and return the resulting diagonal.
\end{steps}
\end{procedure}

\begin{proposition}\label{prop:fullradix}
If integer Smith form on nonsingular matrices of order $n$ and entry bit length at most $b$ costs $\soft(n^\eta b)$ deterministically for $\eta\ge2$, Procedure~\ref{proc:fullradix} computes $S$ deterministically in $\soft(n^{\eta+2}d^2L)$ bit operations.
\end{proposition}
\begin{proof}
Primitivity and \lemref{lem:spec} give $v_i=\Gamma_i(T)$.
The polynomial $\Gamma_i/\Gamma_{i-1}$ is a primitive divisor of $f$, so the second decoding has no carries and gives the required factor.
Its monic associate is $s_i$.

We have $B_0=\soft(n^2dL)$, and the entries of $A(T)$ have $O(dB_0)$ bits.
Integer Smith therefore costs $\soft(n^\eta dB_0)$.
Each prefix product has $O(NB_0)$ bits, since it divides $|\det A(T)|$.
Processing blocks with a carry packs or unpacks the signed digits in time linear in the packed length.
Prefix products, gcd trees for the contents, integer divisions and normalization together cost $\soft(nNB_0)=\soft(n^4d^2L)$ bit operations.
This is absorbed since $\eta\ge2$.
\end{proof}

Using \cite[Theorem~1.1]{ZW26} with \cite{Pass26} gives $\eta=\rho$.
Alternatively, \cite[Theorem~14]{Sto96} gives $\eta=\omega+1$ with fast integer arithmetic.
In either case only integer matrices enter this Smith subroutine.

\begin{example}[An extra integer factor]
For $A=\diag(x,x+2)$ the first primitive divisor is $1$, but
$D_1^{\rm int}=\gcd(T,T+2)=2$ at every positive even $T$.
Removing the content of the digit list in Procedure~\ref{proc:fullradix}
recovers $1$.
\end{example}

\begin{example}[Many bad primes despite small output coefficients]\label{ex:bad}
Let $n=2m$, $d=1$ and take
\[
 \mathcal E=\{0,1,\ldots,m-1\}\cup\{m,2m,\ldots,m^2\},\qquad
 A=\diag(x-u)_{u\in\mathcal E}.
\]
The only nonunit Smith entry is $f$, of coefficient bit height $O(m\log(m+1))$.
Every prime $p\le m^2$ has the form $jm-u$ for some $1\le j\le m$ and $0\le u<m$.
Two roots then coalesce modulo $p$, so the rank at their common root drops by at least two.
The reduction of the characteristic-zero Smith form still has rank $n-1$ there.
By Chebyshev's estimate the log product of bad primes is $\Omega(m^2)$.
Thus output height alone cannot bound how many consecutive primes we need, even up to logarithmic factors.
\end{example}

\subsection{A smaller radix for individual entries}\label{sec:short}
For a sufficiently large power of two $T$ let $a_1\mid\cdots\mid a_n$ be the positive integer Smith entries of $A(T)$. Write
\[
 \prod_{\ell\le k}a_\ell=e_k\Gamma_k(T),\qquad e_0=1.
\]
For the rest of this section take
\[
 t=t_0+16n\ceil{\log(2n)}+4\ceil{\log(2N+2)}+8=\soft(nL).
\]
This choice covers the projected coefficient norms estimated below.
If $\log T>N+t+2$, the primitive divisors of $f$ with positive leading coefficients evaluate positively by \lemref{lem:height}.
As in \lemref{lem:spec}, we have $e_k\in\Z_{>0}$ and $\log e_k\le6Nt$.
For an individual integer Smith entry the relevant identity is
\[
 a_i=(e_i/e_{i-1})\sigma_i(T).
\]
We bound the numerator and denominator of $e_i/e_{i-1}$ in lowest terms.

\begin{lemma}[Content shared with a later factor]\label{lem:detgcd}
For $0\le k<j\le n$,
\[
 \log\gcd(e_k,\sigma_j(T))\le 10Nt/(n-j+1).
\]
\end{lemma}
\begin{proof}
The claim is immediate for $k=0$ or $\sigma_j=1$.
Otherwise put $V=f/\Gamma_k$. At each distinct root of $V$ choose a
$k$-minor whose quotient by $\Gamma_k$ is nonzero there.
Form a linear combination $J$ of these at most $N$ minors with
coefficients in $\{0,\ldots,N\}$. Each root rules out at most a fraction
$1/(N+1)$ of the choices, so some choice makes $U=J/\Gamma_k$ coprime to $V$.
Only the existence of $J$ matters.

The map $(a,b)\mapsto aJ+bf$, with $\deg a<\deg V$ and $\deg b<\deg U$, is the Sylvester map for $U,V$ followed by multiplication by $\Gamma_k$.
It has full column rank, and every maximal minor is divisible by $\Res(U,V)$.
Its entries have magnitude at most $(N+1)^2 2^t$ and its rank is at most $2N$.
Thus Hadamard's inequality gives $\log|\Res(U,V)|\le 10Nt$ even if $U$ has large coefficients.
Since $e_k\mid U(T)$, the resultant identity implies
$\gcd(e_k,\sigma_j(T))\mid\Res(U,\sigma_j)$.
Finally $\sigma_j^{n-j+1}\mid V$ in $\Z[x]$, so multiplicativity of resultants proves the bound.
\end{proof}

\begin{lemma}[Decoding the initial factors]\label{lem:detshort}
For $2\le r<n$, set $u=\ceil{64Nt/r}$, $B=8(u+N+t+4)$ and $T=2^B$.
The entries $a_i$ for $i\le n-r$ determine $\sigma_1,\ldots,\sigma_{n-r}$ in $\soft(nNB)$ additional bit operations.
\end{lemma}
\begin{proof}
\emph{Size of the content ratio.}
For each prime $\pi$ put $x_\ell=v_\pi(\sigma_\ell(T))$, $y_\ell=v_\pi(a_\ell)$ and $b_\ell=v_\pi(e_\ell)$.
Both $x$ and $y$ are nondecreasing, and $y_i-x_i=b_i-b_{i-1}$.
The negative part of this difference is at most $\min(b_{i-1},x_i)$.
For the positive part put $h=\lfloor r/2\rfloor$ and $j=i+h$.
Summing from $i$ to $j$ gives
\[
 b_j\ge b_j-b_{i-1}
 =\sum_{\ell=i}^j(y_\ell-x_\ell)\ge(h+1)(y_i-x_j).
\]
If $y_i>x_i$ then $y_i-x_i\le b_i$ and $y_i-x_i\le x_j+b_j/(h+1)$.
Thus the positive part is at most $\min(b_i,x_j)+b_j/(h+1)$.

Put $\rho_i=e_i/e_{i-1}$ and sum these inequalities with weights $\log\pi$.
Since $n-j+1\ge r/2$ and $h+1\ge r/2$, \lemref{lem:detgcd} for $(i-1,i)$ and $(i,j)$ and the bound $\log e_j\le6Nt$ give
\[
 \log\operatorname{den}(\rho_i)\le10Nt/r,\qquad
 \log\operatorname{num}(\rho_i)\le20Nt/r+12Nt/r .
\]
In particular, both numerator and denominator in lowest terms are at most $2^u$.

\emph{Recovering the polynomial.}
Write $m=\deg\sigma_i$, $c=\lc(\sigma_i)$. The coefficient bound $2^{N+t}$ gives
\[
 \left|a_i/T^m-\rho_i c\right|<2^{u+N+t+1-B}.
\]
Since $2^{-u}\le\rho_i c\le2^{u+N+t}$, the nearest integer to $\lfloor\log a_i\rfloor/B$ is $m$.
The displayed error is below $1/(2\cdot 2^{2u})$.
Continued fractions therefore recover the unique fraction $\rho_i c$ of denominator at most $2^u$ in that interval.
Fast Euclidean division with this denominator cutoff takes quasi-linear time in the input length.
Now $|\lc f|a_i/(\rho_i c)$ is the evaluation of $|\lc f|\sigma_i/c\in\Z[x]$, whose coefficients have magnitude below $T/2$.
Balanced digits followed by primitive normalization recover $\sigma_i$.
Each $a_i$ has $O(NB)$ bits since it divides $|\det A(T)|$. This proves the cost including the exact divisions.
\end{proof}

\subsection{Wronskian projections of complementary minors}\label{sec:proj}
Fix $2\le r<n$ with $r^2\le n$.
Multiplying the factors from \lemref{lem:detshort} gives one endpoint,
$\Gamma_{n-r}$. Every intermediate product is a primitive divisor of $f$.
The other endpoint is $\Gamma_n=\pp(f)$.

For the intermediate divisors we use the Wronskian criterion for linear
independence. For its role in preserving rank under projection, see
Forbes, Saptharishi and Shpilka~\cite[\S3.1]{FSS13}.
The projection gives the exact order whenever consecutive local Smith
exponents differ. At a tie it can overestimate the order.
We correct these overestimates by convex interpolation in \secref{sec:det-sweep}.

Write $X=\adj A$. Index the rows and columns of the projection matrix $P$ from zero and put
\[
 P_{ia}(z)=\binom ia z^{i-a}\quad(0\le a<r),\qquad P_j=(P_{ia})_{0\le i<n,\,0\le a<j}.
\]
Entries with $i<a$ are zero. Define $M(x,z)=P(z)\tr X(x)P(z)$, and write $M_j$ for its leading principal submatrix of order $j$.
For $1\le j<r$ put
\begin{equation}\label{eq:wronskian-data}
 U_j=f^{1-j}\det M_j,\qquad H_j=\pp\bigl(\gcd(f,([z^u]U_j)_u)\bigr).
\end{equation}
Set $H_0=\pp(f)$ and $H_r=\Gamma_{n-r}$.
By Cauchy--Binet and Jacobi's complementary-minor identity, $U_j$ is a signed sum of terms, each a complementary $(n-j)$-minor of $A$ times two $j$-minors of $P_j$.
Thus $U_j\in\Z[x,z]$, $\deg_x U_j\le N$ and $\deg_z U_j\le2nr$.
Each projection minor has $1$-norm at most $j!n^{j(j-1)/2}$, and the sum has at most $n^{2j}$ terms.
Since $r^2\le n$, these bounds give $\norm{U_j}_1<2^t$.

\begin{lemma}[Detection at a strict change]\label{lem:bend}
At a complex root $\alpha$ of $f$, write $v$ for order of vanishing and $\lambda_i=v(\sigma_i)$. Then
\[
 b_j=v(H_j)\ \ge\ a_j=v(\Gamma_{n-j})=\sum_{i=1}^{n-j}\lambda_i .
\]
There is equality at $0,r$ and at every $0<j<r$ with $\lambda_{n-j}<\lambda_{n-j+1}$.
\end{lemma}
\begin{proof}
The complementary-minor expansion gives the inequality.
Over the local ring at $\alpha$ the Smith exponents of $X=fA^{-1}$ in increasing order are
$v(f)-\lambda_{n-i+1}$, $1\le i\le n$. The first $j$ sum to $(j-1)v(f)+a_j$.
When $\lambda_{n-j}<\lambda_{n-j+1}$, the first $j$ indices form the unique subset of size $j$ attaining this minimum.
Divide the $j$th exterior power of $X$ by $(x-\alpha)^{(j-1)v(f)+a_j}$ and reduce at $\alpha$.
Exactly one diagonal entry of the corresponding exterior power of the Smith diagonal survives.
The two invertible changes of basis give a rank-one matrix whose factors are nonzero exterior products of $j$ independent vectors.

Pair either product with the exterior product of the columns of $P_j$.
If $V$ has the $j$ independent vectors as columns, the pairing is $\det(V\tr P_j)$,
the Wronskian of their coefficient polynomials with derivatives divided by factorials.
Choose a basis of these polynomials with distinct degrees $e_i$ by constant row operations.
The leading coefficient of the new determinant is the product of the new leading coefficients times
$\det(\binom{e_i}{a})_{i,a}$, a nonzero Vandermonde determinant divided by $\prod_{a<j}a!$.
The basis change affects the determinant only by a nonzero scalar.
Both Wronskians are nonzero in $\C[z]$, so we can use the same $z$ on both sides without making their product vanish.
After division by $f^{j-1}$ some coefficient of $U_j$ has order exactly $a_j$.
Taking the gcd with $f$ preserves this order. The endpoint equalities hold by definition.
\end{proof}

Since $a_j-a_{j-1}=-\lambda_{n-j+1}$ is nondecreasing, $a$ is convex.
It is also the greatest convex minorant of $b$. Indeed, $a$ and $b$ agree
at the endpoints and wherever the slope changes. Between successive
such indices, every convex minorant lies below the chord, which is $a$.

\begin{example}[Cancellation at a tie]\label{ex:projection-tie}
At a tie the minimum in the exterior power may occur more than once. The projected gcd can then strictly exceed the required divisor. For example take
\[
 A=\diag\left(\begin{pmatrix}0&x\\-x&0\end{pmatrix},I_2\right),
 \qquad S=\diag(1,1,x,x).
\]
For $r=2$ the skew-symmetric block of $\adj A$ contributes zero to
the quadratic form at $P_1=(1,z,z^2,z^3)\tr$.
Thus $U_1=x^2(z^4+z^6)$ and $H_1=x^2$, whereas $\Gamma_3=x$.
At $x=0$ interpolation between the endpoint orders $2$ and $0$
recovers the correct middle order $1$.
\end{example}

\subsection{One permutation for all primes}\label{sec:smith-screen}
A column permutation of $A$ lets us make the required leading determinants
nonzero at a common point in \eqref{eq:wronskian-data}.
We fix this permutation once so every prime gives images of the same
integer polynomials.
Choose a pilot prime larger than $(r+2)N+2n+2$ that preserves $\lc(f)$ and find $c\in\{0,\ldots,N\}$ with $f(c)\ne0$ in the field.
Row pivoting on $A(c)^{-1}$ gives a permutation matrix $\Pi$ such that every leading minor of $\Pi A(c)^{-1}$ is nonzero.
Replace $A$ by $A\Pi^{-1}$ and use the corresponding $f$ and $X$, including the determinant sign.
This leaves the Smith divisors unchanged.
In particular, the initial factors and the two endpoints already obtained remain valid.

At $z=0$ the columns of $P$ are the first $r$ coordinate vectors. Thus $U_j(c,0)$ is a nonzero signed complementary minor of $A(c)$ for $1\le j<r$.
Sieve primes above the pilot threshold, excluding divisors of $\lc(f)$, $f(c)$ or any of these minor values.
Evaluating the minors at $|c|\le N$ bounds the log product of the excluded primes above the threshold by $\soft(r(N+t))$.
For each candidate prime preserving $\lc(f)$ and $f(c)$, invert $A(c)$ and test the leading minors of orders $1,\ldots,r-1$ by elimination.
Use the exclusions of \secref{sec:arith} throughout.
Reduce the inputs in batches and stop when the accepted primes have log product greater than $t+2$.
Finding the pilot value $c$ takes one multipoint evaluation of $f$.
Ordinary row pivoting at the pilot prime uses $O(n^3)$ operations just once.
By the prime number theorem, sieving and all screening, including the pilot, have bit cost
\begin{equation}\label{eq:smith-screen}
 \soft\big(r(N+t)(n^2d+n^\beta+r^3)\big),
\end{equation}
where $\beta>2$ is a feasible multiplication exponent over the retained prime fields.
Here $r(N+t)n^2d$ absorbs the one-time pivoting cost.

\subsection{Short windows of the inverse series}\label{sec:windows}
Fix an accepted prime and write $u=x-c$, $A_0(u)=A(c+u)$,
$F=A_0^{-1}=\sum_{i\ge0}F_i u^i$ and $F_i=0$ for negative indices. Define
\[
 R_a=u^{-a}\left(I-A_0\sum_{0\le i<a}F_i u^i\right).
\]
Then $\deg R_a<d$, $R_0=I$, and $FR_a=\sum_{j\ge0}F_{a+j}u^j$.
The residual $R_a$ thus encodes the entire tail starting at $a$,
yet depends only on the preceding $d$ coefficients of $F$.
For $a\ge d$ the window $\mathcal W_a=(F_{a+j})_{-2d\le j<d}$ therefore
determines both $R_a$ and $R_{a-d}$.

\smallskip\noindent\emph{Adding two windows.}
For $a,b\ge d$, compute $\mathcal W_{a+b}$ from $\mathcal W_a,\mathcal W_b$ using
\[
 F_{a+b+j}=
 \begin{cases}
 \displaystyle\sum_{h=0}^{d-1}F_{b+j-h}[u^h]R_a,&-d\le j<d,\\[4pt]
 \displaystyle\sum_{h=0}^{d-1}F_{b+j+d-h}[u^h]R_{a-d},&-2d\le j<-d .
 \end{cases}
\]
The smallest coefficient index requested in $FR_a$ or $FR_{a-d}$ is $b-d\ge0$.
The offsets from $b$ on the right lie in $[-2d+1,d-1]$, inside $\mathcal W_b$. At $a=d$ the second product uses $R_0=I$.
Two polynomial matrix products of degree $O(d)$ suffice for these sums.
Computing the residuals also takes a constant number of such products.
The total cost per addition is $\soft(n^\beta d)$ field operations.

Set $m=\ceil{\sqrt n}$ and $h_0=\ceil{(N+1)/(md)}=O(\sqrt n)$.
Newton doubling computes the first $(m+1)d$ coefficients of $F$, enough for $\mathcal W_{md}$.
Starting with this window, add the increment $md$ repeatedly to obtain $R_{vmd}$ for $0\le v<h_0$, using $R_0=I$.
This costs $\soft(n^\beta d(m+h_0))$. Retain only the initial series and the short residuals.

\subsection{From short windows to the Wronskian projection}\label{sec:moments}
On each anti-diagonal of $X$, the weights in a projection entry
are polynomials of degree at most $2r-2$ in one index. We recover
all their moments by pairing $O(\sqrt r)$ vectors on each side.

\smallskip\noindent\emph{Computing balanced power moments.}
Put $q_0=\ceil{\sqrt{2r}}$ and $w=\ceil{\sqrt{nr}}$.
For $0\le a,b<q_0$ and $0\le i,k<n$ use vectors
\[
 (l_a)_i=i^a z^i,\qquad (w_b)_k=k^{q_0 b}z^k
 \qquad(0^0=1).
\]
First compute $l_a\tr Fw_b$ through degree $N$ in $u$ at $2n-1$ distinct values of $z$.
Write $F\bmod u^{md}=\sum_{e=0}^{m-1}u^{ed}F^{(e)}$, with $\deg F^{(e)}<d$.
At each sample multiply the matrix with rows $l_a\tr F^{(e)}$ by the matrix with columns $R_{vmd}w_b$. The dimensions are
\[
 (q_0m)\times n\quad\text{by}\quad n\times(q_0 h_0).
\]
For fixed $(a,b,v)$ shift each product by $ed$, sum over $e$ and truncate to length $md$.
This computes $l_a\tr FR_{vmd}w_b\bmod u^{md}$, including the overlaps between adjacent products.
The residual identity in Section~\ref{sec:windows} makes this precisely the desired block starting at $vmd$.
Truncate the last block at degree $N$, multiply the assembled scalar series by $f(c+u)$ modulo $u^{N+1}$ and shift back to $x$.
Since $\deg X\le N$, we have recovered each contraction $l_a\tr Xw_b$ exactly.
Its degree in $z$ is at most $2n-2$, so interpolation at the chosen samples suffices.

Multipoint evaluation in $z$ for each coefficient and vector index supplies the rows and columns at all samples in $\soft(n^2 d q_0(m+h_0))$ operations.
Both outer dimensions are $O(w)$.
Splitting the inner dimension into blocks of width $w$ gives total product cost $\soft(n^2 w^{\beta-1}d)$ over the samples.
Interpolation, Taylor shifts and assembling the products cost $\soft(n^2rd)$ by fast scalar arithmetic.
The Taylor shifts are on the recovered scalar contractions of degree at most $N$.
The primes exceed all required Taylor indices.

\smallskip\noindent\emph{Changing the moment basis.}
Fix an anti-diagonal $\ell=i+k$ and a coefficient of $x$. Denote the corresponding coefficient of $X_{ik}$ by $\xi_{ik}$.
The recovered moments use weights $i^a(\ell-i)^{q_0b}$.
For each $h=0,\ldots,2r-2$ write $h=a+q_0b$ with $0\le a,b<q_0$, possible since $q_0^2\ge2r$.
The corresponding weight has degree $h$ in $i$ and leading coefficient $(-1)^{q_0b}$.
Triangular substitution therefore recovers
\[
 \mu_h=\sum_{i+k=\ell}i^h \xi_{ik},\qquad 0\le h\le2r-2,
\]
in $O(r^2)$ operations. Only the change of polynomial basis must be
invertible. The moments may be dependent, as on a short anti-diagonal.

For $0\le a,b,j<r$ define
\[
 \mathcal M_{aj}=\mu_{a+j},\qquad
 T_{jb}=(-1)^j\binom bj\ell^{b-j}\ (j\le b),\qquad
 C_{aj}=[y^j]\binom ya,
\]
with $T_{jb}=0$ for $j>b$. Expanding the binomial polynomials gives
\[
 (C\mathcal M T C\tr)_{ab}
 =\sum_{i+k=\ell}\binom ia\binom kb \xi_{ik}.
\]
Place this coefficient at $z^{\ell-a-b}$ in entry $(a,b)$ of $M$. A negative exponent has zero weight.
Over all anti-diagonals and all coefficients of $x$ this costs $\soft(nN r^\beta)$ field operations.

\subsection{Computing only the leading determinants}\label{sec:lead}
For fixed $x$, we need only the leading principal minors as polynomials in $z$.
The next lemma restricts the bordered-minor recursion of \lemref{lem:tree}
to the columns that determine these minors.

\begin{lemma}\label{lem:lead}
Let $\beta>2$ be a feasible exponent for matrix multiplication over the ground field.
Let $B_0$ be a square polynomial matrix of order $r$ and degree at most $\Delta\ge1$.
If every leading principal minor is nonzero, all leading principal minors can be computed in $\soft(r^\beta\Delta)$ field operations.
\end{lemma}
\begin{proof}
\emph{Data at a node.}
Number the rows and columns from one.
For an interval $(a,b]$ of width $m'=b-a$, consider the rows supported
in the first $b$ positions that annihilate the first $a$ columns of $B_0$.
Let $C$ be a row-reduced basis of this module. Its row degrees sum to
at most $a\Delta$ by the complementary-minor argument in \eqref{eq:rho} below.
We store the full row degrees but only columns $a+1,\ldots,b$ of $C$ and $CB_0$.
At the root $C=I$.

Split the interval at its midpoint $c$. For the left child a multiplier must annihilate columns $c+1,\ldots,b$ of $C$ to restrict the support.
For the right child it must annihilate columns $a+1,\ldots,c$ of $CB_0$ to impose the additional kernel equations.
Both constraints are available in the stored columns.
In each child the new basis is $KC$, where $K$ is a left kernel basis of the corresponding constraint.
Every row of the child module has unique coordinates in the parent basis, so this gives the entire child module.

\emph{Leaf computation.}
Visit the left child first. Let $d_i$ be the leading determinant of order $i$, with $d_0=1$.
At leaf $i$ the matrix $C$ has one row and the bordered identity gives
\[
 d_i=\big(d_{i-1}(CB_0)_i\big)/C_i .
\]
The preceding leading block is nonsingular, so $C_i\ne0$.
Multiply before dividing, since $C_i$ need not divide $(CB_0)_i$.
These products and exact divisions cost $\soft(r^2\Delta)$ over all leaves.

\emph{Cost at an internal node.}
Let $s_j=\deg C_{j,*}+\Delta$, $R=r\Delta$.
For either child take an $s$-row-reduced multiplier $K$ that is a left kernel basis of its constraint.
Its cost is $\soft((m')^{\beta-1}R)$ by \cite[Theorem~2.5]{LNZ17}, since $\sum_j s_j\le R$.
Since $C$ is row reduced, the predictable degree property gives
$s'_i=\max_j(\deg K_{ij}+s_j)$ for the new full row degrees plus $\Delta$.
The leading matrix of $KC$ is the product of the shifted leading matrix of $K$ with the row-leading matrix of $C$.
Both have full row rank, so $KC$ is row reduced and $\sum_i s'_i\le R$ by the same complementary-minor bound.

For either retained slice $V$, row $j$ has degree at most $s_j$. We compute $KV$ by two degree splittings.
First put $e=\ceil{R/m'}$ and write row $j$ of $V$ in blocks of length $e$ with shifts $z^{he}$ for $0\le h\le\lfloor s_j/e\rfloor$, padding the whole row uniformly.
There are $O(m')$ blocks across all rows.
Expand the matching column of $K$ into columns multiplied by those same powers of $z^e$.
Every expanded entry $z^{he}K_{ij}$ has degree at most $s'_i$ because $he\le s_j$.

Now split the expanded rows of $K$ into blocks of length $e$.
The bound $\sum_i s'_i\le R$ gives $O(m')$ rows after splitting.
Multiply the resulting matrices, recombine the shifts and discard columns outside the child.
The cost including the expansions is $\soft((m')^\beta e)=\soft((m')^{\beta-1}R)$.
Since $\beta>2$, summing over the balanced tree gives $\soft(r^\beta\Delta)$.
\end{proof}

\smallskip\noindent\emph{Recovering the projected determinants.}
At each accepted prime evaluate $M(x,0)$ and $f(x)$ at $(r+1)N+1$ distinct points.
Together, $f$ and the $U_j(x,0)$ with $1\le j<r$ exclude at most $rN$ points.
Use leading elimination on the first $r-1$ rows and columns and retain $N+1$ points that pass all tests.
Multipoint evaluation and screening cost $\soft(Nr^4)$, within $\soft(nNr^\beta)$ since $r^2\le n$ and $\beta>2$.

At each retained $x$, the first $r-1$ leading principal minors of $M(x,z)$
are nonzero at $z=0$. Apply \lemref{lem:lead} to the leading block of
order $r-1$ with $\Delta=2n$. Divide the minor of order $j$ by $f(x)^{j-1}$
\emph{before} interpolating in $x$, since the degree bound $\deg_x U_j\le N$
applies to the quotient. Evaluation, leading determinants and interpolation
together cost $\soft(nNr^\beta)$ per prime.
Signed Chinese remaindering recovers the integral $U_j$.

\subsection{Deterministic gcd of a list}\label{sec:det-list}
Each $U_j$ has $O(nr)$ coefficients in $z$. We bound the bad primes for the
whole list by summing the logarithms of the relevant resultants.
In the next proof $H_i$ denotes a successive gcd, independently of \eqref{eq:wronskian-data}.

\begin{lemma}\label{lem:detprime}
For $b_1,\ldots,b_m\in\Z[x]$ of degree at most $N$ and coefficient height at most $t$, one can deterministically compute the primitive gcd of $f,b_1,\ldots,b_m$. The cost is
\[
 \soft\bigl(mN(N+t)+N^2t\bigr).
\]
\end{lemma}
\begin{proof}
Start with $H_0=\pp(f)$. For each entry test exact divisibility by the current gcd, skipping a divisible entry. Relabel the entries that change it as $b_i$, $1\le i\le l$. Write
\[
 H_i=\pp(\gcd(H_{i-1},b_i)),\quad
 g_i=H_{i-1}/H_i,\quad w_i=b_i/H_i,\;
 d_i=\deg g_i,\; R_i=\Res(g_i,w_i)\ne0.
\]
Here $d_i>0$ and $\sum d_i\le N$.
Every exact quotient in these tests has height $O(N+t)$ by the divisor bound.
\secref{sec:scalar} gives deterministic division with verification in $\soft(N(N+t))$ per entry.

\smallskip\noindent\emph{An aggregate estimate.}
We claim that $\sum_i\log|R_i|=O(Nt)$. In the coefficient space through degree $2N$ take the list
\[
 \{x^a H_i:1\le i\le l,\ 0\le a<d_i\}
 \ \cup\ \{x^a f:0\le a\le 2N-D\}.
\]
These columns have distinct degrees. Replace $H_i$ by $b_i$ in each block.
The change of basis is block triangular. Indeed, modulo the earlier blocks
and the multiples of $f$, block $i$ acts by multiplication by $w_i$ modulo $g_i$.
Reduction discards only multiples of $g_iH_i=H_{i-1}$, and the earlier
blocks and $f$-columns span all such multiples through degree $2N$ by
their degree ranges. The determinant of the change of basis has absolute value
\[
 \prod_i\frac{|R_i|}{\lc(g_i)^{\deg w_i}},
\]
where the denominator in each factor comes from the norm formula for multiplication modulo $g_i$.
Equivalently, one can use the eigenvalues of the companion matrix counted with multiplicity.
Restrict both lists to a row selection on which the first determinant is nonzero.
It is then an integer of absolute value at least one.
The second determinant has magnitude at most $2^{O(Nt)}$ by Hadamard's inequality.
Finally $\prod_i\lc(g_i)^{\deg w_i}\le|\lc f|^N$, proving the aggregate estimate.

\smallskip\noindent\emph{Computing each transition.}
Double the number of consecutive primes in successive batches.
Reduce $\lc(f)$ and $\lc(b_i)$ simultaneously over each batch, discarding primes dividing either value.
Compute monic gcds of the reductions of $H_{i-1},b_i$ and retain images with the smallest degree.
Reduction cannot lower the true gcd degree, and equality holds away from divisors of $R_i$.
At each retained prime form the monic quotient of $H_{i-1}$ by that gcd, scaled by $\lc(f)$.
Reconstruct by signed CRT and take the positive-leading primitive part.
Reject zero or oversized lifts before division, using a height bound $N+2t+3$ for the scaled quotient, valid because $g_i\mid f$.

Require the predicted quotient degree, exact division into $H_{i-1}$, and divisibility of $b_i$ by the complementary factor.
These tests certify the answer since the complementary factor is common and its degree attains the modular upper bound.
A batch of total prime bit length $O(N+t+\log |R_i|)$ with a sufficiently large constant contains enough primes of correct degree to reconstruct this lift.
In particular one can double without knowing $R_i$.
Sieving, simultaneous reductions, modular gcds and verification cost $\soft(N(N+t+\log |R_i|))$ per transition.
The aggregate estimate and $l\le m$ give the required total.
\end{proof}

\subsection{Convex interpolation without factoring}\label{sec:det-sweep}
Compute the $H_j$ of \eqref{eq:wronskian-data} using \lemref{lem:detprime}.
We compute the convex minorant at all roots simultaneously without finding the roots.

\smallskip\noindent\emph{Choosing the fields.}
Compute $F=\rad(f)=\pp(f/\gcd(f,f'))$ using the same lemma and exact division. In this call use the enlarged integer height
\[
 t_{\partial}=t+\ceil{\log(N+1)}+2,
 \qquad \norm{f'}_1\le N\norm f_1.
\]
Thus the deterministic gcd costs $\soft(N^2t)$ including differentiation and normalization.
Sieve primes $p>2N$ with $p\nmid\lc(f)$ such that $\bar F$ is squarefree, tested by a field gcd.
The excluded prime product from the leading coefficient and discriminant has log $O(Nt)$.
Indeed the Vandermonde formula for the discriminant and Hadamard give
$|\operatorname{disc}F|\le m^m\MM(F)^{2m-2}$ for $m=\deg F$, and $\MM(F)\le\MM(f)\le2^t$.
Sieving through $\soft(Nt)$ yields enough acceptable primes for more than $2(N+2t+4)$ bits.
Screening them costs $\soft(N^2t)$ bit operations, including batched reductions.

Since $F$ contains each primitive irreducible divisor of $f$ once,
the reductions of these divisors are separable, pairwise coprime and
of unchanged degree. Thus every root over the algebraic closure of the
finite field has the same list of multiplicities in the $H_j$ as some
complex root. No matching of individual roots is needed.

\smallskip\noindent\emph{Simultaneous sweeps.}
At each accepted prime start with the monic reductions $B_j$ of $H_j$.
At all internal positions use the previous sweep to evaluate the right-hand side of
\[
 B_j\ \longleftarrow\ \gcd\big(B_j,\operatorname{sq}(B_{j-1}B_{j+1})\big),
 \qquad v(\operatorname{sq}(Q))=\lfloor v(Q)/2\rfloor .
\]
Here $v$ ranges over root multiplicities and $\operatorname{sq}(Q)$ is monic.
Keep the two endpoints fixed.
At any root put $e_j=v(B_j)-a_j$. Initially $e_j\ge0$ by \lemref{lem:bend}.
Since $2a_j\le a_{j-1}+a_{j+1}$, rounding down the average cannot take the new valuation below $a_j$.
At strict vertices the errors stay zero.
At all other internal indices the target sequence is linear, so
$0\le e'_j\le(e_{j-1}+e_{j+1})/2$. This inequality also holds at the strict vertices.

Use the potential $\Phi=\sum_{j=1}^{r-1}j(r-j)e_j$.
Since the average of the two adjacent weights is $j(r-j)-1$, we obtain
\[
 \Phi'\le\Phi-\sum_{j=1}^{r-1}e_j\le(1-4/r^2)\Phi .
\]
Initially $\Phi\le Nr^3$.
After $O(r^2\log(2Nr))$ sweeps all integer errors vanish. We can also stop at a fixed point.

\smallskip\noindent\emph{Halving multiplicities.}
To compute $\operatorname{sq}(Q)$ for monic $Q$ of degree below $p$, start with $a=\gcd(Q,Q')$, $b=Q/a$, $c=Q'/a$.
At iteration $j$, starting at one, form $e=c-b'$, $w_j=\gcd(b,e)$ and replace $(b,c)$ by $(b/w_j,e/w_j)$.
Stop when $b=1$.
The logarithmic derivative $c/b$ loses one unit of residue at each remaining root per step.
Thus $w_j$ contains the roots of original multiplicity exactly $j$, once each.
The sum of active degrees is $\deg Q$.
Fast gcd, powering and a product tree give $\prod_j w_j^{\lfloor j/2\rfloor}$ in $\soft(N)$ field operations.
Every product $B_{j-1}B_{j+1}$ has degree at most $2N<p$.

Each sweep uses $O(r)$ gcds and multiplicity halvings per prime.
After the final sweep, multiply the monic $B_j$ by $\lc(f)$, lift and take
primitive parts. This works because $\lc(\Gamma_i)\mid\lc(f)$ and the
scaled lifts have height at most $N+2t+3$. The total prime bit length is
$O(N+t)$, so the sweeps and reconstruction cost $\soft(r^3N(N+t))$.
Divide consecutive prefixes exactly and make the quotients monic.

\subsection{Deterministic algorithm and total cost}\label{sec:detcost}
\begin{algorithm}[Deterministic Smith form]\label{alg:s-det}\leavevmode\par\nopagebreak
\begin{steps}
\step{Set parameters} Compute $f$ as in \secref{sec:prelim}.
Return $I$ if $D=0$.
For $n=1$ return $\mon(f)$.
Set $r=\ceil{n^{5/13}}$.
If $r\ge n$ or $r^2>n$, use Procedure~\ref{proc:fullradix} and return.
\step{Initial factors} Set $B$ as in \lemref{lem:detshort}.
Compute the integer Smith entries of $A(2^B)$ and decode $\sigma_1,\ldots,\sigma_{n-r}$.
Set $H_0=\pp(f)$ and $H_r=\prod_{i\le n-r}\sigma_i$.
\step{Projections} Fix the permutation and primes of \secref{sec:smith-screen}.
Compute $M$ from inverse windows and power moments as in Sections~\ref{sec:windows} and~\ref{sec:moments}.
Recover the $U_j$ by \secref{sec:lead} and the $H_j$ by \lemref{lem:detprime}.
\step{Recovery} Run the simultaneous sweeps of \secref{sec:det-sweep} and reconstruct $\Gamma_{n-j}$ for $1\le j<r$.
Return the monic associates of the initial factors and of the remaining successive quotients.
\end{steps}
\end{algorithm}
\begin{theorem}[Deterministic Smith bound]\label{thm:s-det}
For every nonsingular input, \algref{alg:s-det} computes the monic Smith diagonal deterministically in
$\soft(n^{201/52+\varepsilon}d^2L)$ bit operations.
\end{theorem}
\begin{proof}
The initial factors and the endpoint $H_r$ are exact by \lemref{lem:detshort}.
Permuting columns preserves the determinantal divisors.
The inverse windows give the exact projection over each retained field.
Interpolation and CRT recover the integral $U_j$ within the stated bounds.
By \lemref{lem:bend} and the convex sweeps, the recovered primitive divisors
have the correct valuations at every irreducible factor of $f$.
They therefore equal the remaining $\Gamma_i$.
Proposition~\ref{prop:prefix} proves correctness after normalization.
The fallback is exact by Proposition~\ref{prop:fullradix} and occurs only in bounded dimensions.

\smallskip\noindent\emph{Costs for general exponents.}
Suppose an integer Smith computation on $b$-bit entries costs $\soft(n^\eta b)$, with $\eta\ge2$.
Let $\beta>2$ be feasible over the retained prime fields.
For $2\le r<n$, $r^2\le n$, the bit cost of the initial specialization, including decoding, is
\begin{equation}\label{eq:det-radix}
 \soft\big(n^\eta d(N+t+Nt/r)\big),
\end{equation}
since $nN=n^2d$.
In addition to screening in \eqref{eq:smith-screen}, the projection costs
\begin{equation}\label{eq:det-project}
 \soft\big(dt(n^\beta\sqrt n+n^2w+n^2w^{\beta-1}+n^2r^\beta)\big),\qquad
 w=\ceil{\sqrt{nr}} .
\end{equation}
In order, the terms account for the inverse windows, row and column evaluations,
block products, and the combined cost of moment conversion and leading determinants.
We use $\soft(t)$ bits of accepted primes.
This bound includes batched input reduction, determinant computation and signed CRT of the $U_j$, which have $O(nr^2N)$ coefficients in total.
Finally, the bit cost of the gcds and recovery is
\begin{equation}\label{eq:det-recovery}
 \soft\big(nr^2N(N+t)+rN^2t+r^3N(N+t)+nN(N+t)\big).
\end{equation}
There are $O(r)$ gcd lists of length $O(nr)$ each, giving the first two terms by \lemref{lem:detprime}.
The remaining terms cover the sweeps, prefix products and successive exact divisions.

\smallskip\noindent\emph{Balancing the three dominant terms.}
By \secref{sec:arith} and \cite[Theorem~1.1]{ZW26} we may take $\eta=\beta=\rho$.
Write $r\asymp n^\gamma$, so $w\asymp n^{(1+\gamma)/2}$.
The term proportional to $1/r$ in \eqref{eq:det-radix} and the last two terms of \eqref{eq:det-project} give the respective exponents
\[
 \underbrace{\rho+2-\gamma}_{\text{specialization}},\qquad
 \underbrace{3+\tfrac{1+\gamma}{2}(\rho-1)}_{\text{block products}},\qquad
 \underbrace{3+\gamma\rho}_{\text{moment conversion and determinants}} .
\]
At $\rho=9/4$ and $\gamma=5/13$ all three equal $201/52$.
Adding $\varepsilon$ to $\rho$ increases each by at most $\varepsilon$.

For this choice $w=O(n^{9/13})$, so the first two terms of \eqref{eq:det-project} have exponents at most $15/4+\varepsilon$ and $3+9/13$, respectively.
The remaining terms of \eqref{eq:det-radix} have exponent $\rho+1$.
Since $r^3=O(n^2)$, the screening cost \eqref{eq:smith-screen} is at most
\[
 \soft\left(n^{3+5/13}d(d+L)+n^{1+5/13+\rho}(d+L)\right).
\]
Its larger exponent is $189/52+\varepsilon$.
The terms in \eqref{eq:det-recovery} have exponents at most $49/13,44/13,41/13$ and $3$, respectively.
Using $d(d+L)=O(d^2L)$ proves the stated bit bound.
\end{proof}

\section{Bordered minors and preconditioning}\label{sec:tree}
Both remaining algorithms use bordered minors of a preconditioned matrix.
Section~\ref{sec:lasvegas} certifies the last $s$ invariant factors
using the last $s$ rows of minors and the boundary pivot $D_{n-s}$.
Section~\ref{sec:factored} uses all rows to construct the generators
and the Hermite profile. One procedure handles both cases.

For each required constant matrix $P$ or $Q$, draw the entries
independently and uniformly from $\{1,\ldots,W_0\}$, then test the
matrix for nonsingularity. Set
\[
 W_0=128(n+1)^2(N+1)^2,\qquad
 t=4+n\ceil{\log(4n^4(d+1)W_0^3M)}.
\]
Here $t=\soft(nL)$ and $t\ge n$. Reject singular choices.
For $B=PAQ$ or $B=AQ$, write
\[
 D_i=\det B[[i],[i]],\qquad D_0=1.
\]
For $i\ge1$ let $F_i$ be the final row of $\adj(B[[i],[i]])$, padded with zeros to length $n$.
Let $F$ be the matrix with these rows, and write $T=FB$ in this and the following sections. Expanding a determinant in its last column gives
\begin{equation}\label{eq:flags}
 F_{ii}=D_{i-1},\qquad T_{ii}=D_i,\qquad
 T_{ij}=\det B[[i],(1,\ldots,i-1,j)]\quad(j\ge i).
\end{equation}
The matrix $F$ is lower triangular and $T$ is upper triangular.
Every minor of $A$ or $B$ and every entry of $FP$ has coefficient
$1$-norm below $2^t$. Indeed, each entry of $B$ has norm at most
$(d+1)n^2W_0^2M$. Expand the minors and allow a further factor $nW_0$ for $FP$.

\begin{lemma}[Generic leading minors]\label{lem:generic}
If $D>0$, then with probability at least $7/8$ the choices are nonsingular, all leading minors are nonzero and, for every $i$,
\begin{equation}\label{eq:unitflags}
 \gcd(D_i/\gamma_i,f)=1,
 \qquad
 \gamma_i=\begin{cases}\Gamma_i & (B=PAQ),\\
                         \Lambda_i & (B=AQ).
          \end{cases}
\end{equation}
The quotients are in $\Z[x]$ for every choice of integer preconditioners.
\end{lemma}
\begin{proof}
The divisibilities follow from Cauchy--Binet.
Fix a complex root $\alpha$ of $f$. Consider all $i$-minors of $A$ for
$B=PAQ$ and only those on the first $i$ rows for $B=AQ$.
After division by $\gamma_i$ these minors have gcd one, so at least
one is nonzero at $\alpha$. Permutations can move it to the leading position.
Thus $(D_i/\gamma_i)(\alpha)$ is a nonzero polynomial in the sampled
entries of total degree at most $2i$. The permutations witness
nonvanishing even if they lie outside the sampling set.
The product of the polynomial tests over all $i$ and at most $N$ distinct roots, together with the determinant tests for $P,Q$, has degree at most $Nn(n+1)+2n$.
The polynomial identity bound over the sampling set gives the result.
Since $f$ has a root, the tests also ensure nonzero leading minors.
\end{proof}

\subsection{Restricting the triangular computation}
The complete triangular array has $\Theta(n^2)$ polynomials, each of degree at most $N$.
To compute the last $s$ rows of \eqref{eq:flags}, we keep only the required
columns of each intermediate basis and update them using shifted kernels
\cite{ZLS12,LNZ17}.

\begin{lemma}[Restricted computation]\label{lem:tree}
Let $1\le s\le n$ and $k=n-s$. Over a field, given $B$ of degree at most $d$, one can compute $D_k$ and all $T_{ij}$ with $k<i\le j\le n$ in
\begin{equation}\label{eq:treecost}
 \soft(n^\omega d+s^2N)
\end{equation}
field operations, or signal a zero pivot among $D_k,\ldots,D_n$. For $s=n$ one may also compute $FP$ for a given constant matrix $P$ within the same bound.
\end{lemma}
\begin{proof}
For an interval $(a,b]\subseteq(k,n]$ of width $m=b-a$, let $\mathcal K_{a,b}$ be the module of polynomial row vectors supported on $[b]$ that annihilate the first $a$ columns of $B$. Enter the interval only after checking $D_a\ne0$.
Then the module has rank $m$.
Write $C$ for a row-reduced basis of $\mathcal K_{a,b}$ and $\rho_i$ for its ordinary row degrees.
We first prove
\begin{equation}\label{eq:rho}
 \sum_{i=1}^m\rho_i\le ad .
\end{equation}
Discard the zero coordinates beyond $b$.
The module is the left kernel of $B[[b],[a]]$ over the polynomial ring.
The kernel is saturated because the target is torsion free.
The quotient of the ambient module by the kernel is therefore free over this PID.
A kernel basis thus extends to a unimodular matrix, so its maximal
minors have gcd one.
Over the fraction field the maximal minors of $C$ are proportional, up to the complementary signs, to the complementary $a$-minors of $B[[b],[a]]$.
To see this, use the invertible leading block to write the latter matrix after a column transformation as $\binom{I_a}{X}$. Its left kernel has basis $(-X\ I_m)$, for which expansion along identity columns gives the assertion.
Both changes of basis multiply the relevant arrays of minors by common nonzero factors.
The primitive array of complementary minors therefore agrees up to a unit with the maximal minors of $C$.
All have degree at most $ad$. Some maximal minor of $C$ attains the sum of row degrees by full rank of the row-leading matrix.
This proves \eqref{eq:rho}, including $a=0$.

\smallskip\noindent\textit{Initialization.}
Compute $D_k$ separately, interpreting $D_0=1$, and abort on zero.
At the root $(k,n]$ compute $C$ by a left kernel basis with uniform shift $d$, or use $I$ if $k=0$. Keep only the last $s$ columns of $C$ and $CB$, together with the degrees $\rho_i$ of the \emph{full} rows.
To compute the slice of $CB$, split each row of $C$ into blocks of $d$ coefficients.
By \eqref{eq:rho} there are at most $s+N/d$ blocks in total. Multiply the resulting balanced matrix by the last $s$ columns of $B$ in $\soft(n^\omega d)$ operations. Shifting and adding the blocks recovers the desired slice.
When computing $FP$ with $s=n$, carry the additional matrix $CP$ throughout. Its initial value is $P$.

\smallskip\noindent\textit{Recursion.}
For $m>1$ put $c=\lfloor(a+b)/2\rfloor$. First find a left kernel basis $K$ of the submatrix of $C$ on columns $c+1,\ldots,b$, reduced with shift $(\rho_j+d)_j$.
By uniqueness of coordinates in the parent basis, $KC$ spans exactly
$\mathcal K_{a,c}$. Process the left subtree first, so $D_c\ne0$ is
known before entering the right subtree.
For the right child take the shifted left kernel basis of columns
$a+1,\ldots,c$ of $CB$. Its product with $C$ spans exactly $\mathcal K_{c,b}$.
The stored slices supply both constraints, and the nonvanishing of
$D_a,D_c$ fixes their ranks and hence the numbers of basis rows.

For either child the predictable degree property gives its full row degrees as
\[
 \rho'_i=\max_j(\deg K_{ij}+\rho_j).
\]
Indeed at this degree the coefficients form the product of the shifted leading matrix of $K$ and the row-leading matrix of $C$.
Both have full row rank, as does their product. Adding $d$ uniformly to the shift preserves the leading matrix.
Thus we know the row degrees of the new row-reduced basis even after discarding columns. Update the slices by left multiplication by $K$.

\smallskip\noindent\textit{Normalization.}
At a leaf $(i-1,i]$ the single basis row $C_1$ spans the fraction-field line of $F_i$. Its $i$th entry is nonzero since $D_{i-1}\ne0$. Consequently compute
\[
 T_{ij}=\frac{D_{i-1}(C_1 B)_j}{(C_1)_i},\qquad
 (F_iP)_j=\frac{D_{i-1}(C_1P)_j}{(C_1)_i}
\]
for the requested entries. Multiply before dividing.
These are exact polynomial divisions by \eqref{eq:flags}. Check $D_i=T_{ii}\ne0$ before proceeding.
Thus a zero pivot causes a bounded failure even on a bad modular image.

\smallskip\noindent\textit{Cost.}
At an internal node $\sum_j(\rho_j+d)\le bd\le N$, and the shift dominates the degrees of both constraints. Computing the two kernels costs $\soft(m^{\omega-1}N)$ operations.
In a product updating a slice, every summand in output row $i$ has degree at most $\rho'_i+d$. Classical matrix multiplication with fast scalar polynomial products costs $\soft(msN)$ per node because $\sum_i(\rho'_i+d)\le N$ in either child.
For $CP$ the same estimate holds with $s=n$. 
The widths at any depth sum to at most $s$, so the total cost including all levels is $\soft(s^{\omega-1}N+s^2N)$.
The leaf operations cost $\soft(s^2N)$.
Since $s^{\omega-1}N\le n^\omega d$, adding the initialization proves \eqref{eq:treecost}.
\end{proof}

\begin{corollary}\label{cor:treebits}
Over $\Z[x]$ the data of \lemref{lem:tree}, in one or both orientations, can be proposed with a zero-error success test in expected work per trial
\[
 \soft\big((n^\omega d+s^2N)t\big).
\]
Conditional on nonzero required pivots, a trial succeeds with probability at least $7/8$.
\end{corollary}
\begin{proof}
Choose a fresh batch of distinct primes of product greater than $2^{t+2}$.
At each prime, precondition $A$ in $\soft(n^\omega d)$ operations and
apply \lemref{lem:tree}. Reconstruct by signed CRT. The kernel bases may
vary across primes, but \eqref{eq:flags} identifies each output residue
with a minor or linear combination satisfying the height bound above.
If all required pivots are nonzero, choose one nonzero coefficient from each.
Every prime that kills a pivot divides the product of these coefficients,
so there are $O(nt)$ such primes.
Apply \secref{sec:sample}. Abort the entire trial on a zero pivot.
This rule also handles the case where the selected preconditioners give an identically zero leading minor. Reducing the inputs in batches and reconstructing $O(s^2)$ polynomials of degree $O(N)$ fits the claimed cost.
\end{proof}

\section{Las Vegas Smith form}\label{sec:lasvegas}
Assume $D>0$. Fix $1\le s\le n$ and set $k=n-s$.
Use $t,W_0$ from \secref{sec:tree} and $\rho,W_*$ as in \eqref{eq:clv}.
The algorithm proposes individual Smith factors and certifies them in
two groups. One ordered rank computation certifies the first $k$.
For the last $s$ we check divisibility of bordered minors in both
orientations and coprimality of the pivot quotients. When $s=n$ we
skip the rank computation.

The individual factors have total degree $D$. Their prefix products
have total degree at most $nD$, so we form them over small prime
fields whenever possible. A single reciprocal sum of squares tests all
required orders on the unit circle. Short integer witnesses cover the
other nonzero roots. We check zero directly.

\subsection{Trailing rows and the local certificate}\label{sec:lv}
Sample $P,Q$ as in \secref{sec:tree}.
Apply Corollary~\ref{cor:treebits} to $B=PAQ$ and $B\tr$ to obtain $D_k$ and the two arrays of \eqref{eq:flags} for $k<i\le j\le n$. Denote the entries of the respective arrays by $T^+_{ij},T^-_{ij}$.
The two orientations share the same leading minors $D_i$. Include the boundary pivot as a row of its own, setting
\[
 \mathcal J_k=(D_k),\qquad
 \mathcal J_i=(T^+_{ij},T^-_{ij})_{j=i}^n\quad(k<i\le n).
\]
Here $D_0=1$. Reject any zero required pivot. In particular, $D_n\ne0$ certifies nonsingularity of both constant matrices.
Each entry $J$ has degree at most $N$ and $\|J\|_1<2^t$. There are $O(s^2)$ entries in all.
Reconstruction takes $\soft((n^\rho d+s^2N)t)$ expected bit operations per trial.
By \lemref{lem:generic}, the preconditioners satisfy \eqref{eq:unitflags} with probability at least $7/8$. Conditional on this event, the independent reconstruction batch succeeds with probability at least $7/8$.

The candidates $g_1,\ldots,g_n$ are primitive integer polynomials with positive leading coefficients. We require
\begin{equation}\label{eq:chain}
 g_1\mid\cdots\mid g_n,\qquad
 G_0=1,\qquad G_i=\prod_{j=1}^i g_j,\qquad
 G_n=g=\pp(f).
\end{equation}
Write $h_i=\deg g_i$ and $a_i=\deg G_i=\sum_{j\le i}h_j$.
This specifies every prefix $G_i$ without expanding it over $\Z$.

\begin{lemma}[Local triangular certificate]\label{lem:local}
Suppose $G_i=\Gamma_i$ for $i\le k$ and \eqref{eq:chain} holds. Suppose also that
\begin{align}
 &D_i\ne0,\quad G_i\mid D_i,\quad \gcd(D_i/G_i,f)=1
       &&(k\le i\le n),\label{eq:pivots}\\
 &G_i\mid T_{ij}^{+},\quad G_i\mid T_{ij}^{-}
       &&(k<i\le j\le n).\label{eq:both}
\end{align}
Then $G_i=\Gamma_i$ for every $i$.
\end{lemma}
\begin{proof}
Fix an irreducible divisor $\pi$ of $f$ and work in the discrete valuation ring $\mathcal O=\Q[x]_{(\pi)}$ with valuation $v$.
The constant preconditioners preserve the local Smith exponents.
For $k>0$ partition $B$ into four blocks with $B_{11}$ of order $k$.
Cramer's rule expresses every entry of $B_{11}^{-1}B_{12}$ and $B_{21}B_{11}^{-1}$ as a signed $k$-minor divided by $D_k$.
Each numerator is divisible by $\Gamma_k=G_k$ and $D_k/G_k$ is a unit in $\mathcal O$. Thus both matrices have entries in $\mathcal O$.
Unimodular block elimination splits $B$ as the direct sum of $B_{11}$ and its Schur complement $\Sigma$.

The local exponents of a direct sum form the sorted multiset union of the lists for the two summands.
For $B_{11}$ they sum to $v(D_k)=v(\Gamma_k)$, the minimum possible sum of $k$ exponents of $B$.
Hence $B_{11}$ contributes exactly the first $k$ exponents, allowing ties.
When $k=0$ start with $\Sigma=B$.

Eliminate $\Sigma$ in order over the fraction field.
After eliminating the first $i-1$ rows and columns of $B$, the block determinant formula gives the remaining entries at $(i,j)$ and $(j,i)$ as $T_{ij}^{+}/D_{i-1}$ and $T_{ij}^{-}/D_{i-1}$.
The pivot is $D_i/D_{i-1}$.
The two unit triangular factors of the $LDU$ decomposition therefore have off-diagonal entries $T_{ij}^{\pm}/D_i$ for $j>i$.
By \eqref{eq:pivots} and \eqref{eq:both}, these factors and their inverses lie over $\mathcal O$.
Since $v(D_i)=v(G_i)$ for $i\ge k$, the remaining pivots have valuations
\[
 v(D_i/D_{i-1})=v(g_i)\qquad(i>k).
\]
The chain \eqref{eq:chain} orders these valuations consistently with the first $k$ exponents.
This holds at every irreducible divisor of $f$. The product condition excludes other factors, and primitivity and the leading signs fix the units.
\end{proof}

Both orientations are essential. For
$B=\left(\begin{smallmatrix}x&0\\1&x\end{smallmatrix}\right)$ the
proposal $(x,x)$ passes the leading-minor and upper tests with $k=0$.
The transposed test rejects it because $x\nmid1$. The true factors are $(1,x^2)$.

\subsection{Coefficient bounds and scalar arithmetic}\label{sec:lv-precision}
The additive estimate of \lemref{lem:mass} supplies one bound
\[
 C=\soft(t+\sqrt{Nt})=\soft(nW_*)
\]
on the sum of the log $1$-norms of the primitive irreducible factors of each of $f,f'$ and the nonzero $J$ above, counted with multiplicity and including the log magnitude of the content.
For instance, the estimates in its proof permit
\[
 C=10^{12}(T_1+\ceil{\sqrt{M_1 T_1}})\ceil{\log(2M_1+2)}^{12},
 \quad M_1=2N,\quad T_1=2t+\ceil{\log(2n(N+1))}+4 .
\]
These parameters account for $\|f'\|_1\le N\|f\|_1$.
In particular, $\sum_i\log\|g_i\|_1\le C$ for every genuine chain, and every integral quotient of a nonzero $J$ has log norm at most $C$.
For products of a fixed number of such polynomials and for leading-coefficient scalings we use the sum of the corresponding bounds with $O(\log(2N))$ guard bits per product.

Compute $F_{\rm rad}=\rad(f)$ once by a primitive gcd with $f'$ and exact division.
The procedure of \secref{sec:scalar} works with a cap of $O(C)$ even if $C<N$, since \lemref{lem:mass} bounds every true divisor and cofactor, including the leading-coefficient scaling of a monic gcd.
Verify both divisions by multiplication and check coprimality of the cofactors at a fresh prime preserving their degrees.
Hadamard's inequality bounds the log magnitude of the nonzero cofactor resultant by $O(N(C+\log(2N)))$.
The sampling rule of \secref{sec:sample} therefore gives expected cost $\soft(NC)$, with local retries.
Below, a capped exact division always includes multiplication to check the answer in $\Z[x]$.

\paragraph{\emph{A short derivative estimate.}}
For $G\mid Z$, with $G$ primitive and $Z$ equal to $f$ or a nonzero row entry, write $G^{[j]}=[y^j]G(x+y)$.
Listing the roots $\alpha_1,\ldots,\alpha_{\deg G}$ with repetitions gives
\begin{equation}\label{eq:hasse}
 \frac{ZG^{[j]}}{G}=
 \sum_{\substack{I\subseteq[\deg G]\\ |I|=j}}
 \frac{Z}{\prod_{\ell\in I}(x-\alpha_\ell)} .
\end{equation}
In each summand, division by one linear factor increases the maximum coefficient magnitude by at most $N+1$.
Indeed, use synthetic division from the leading end for $|\alpha_\ell|\le1$ and from the constant end otherwise.
Thus each summand has coefficients bounded in absolute value by $2^t(N+1)^j$.
There are at most $(N+1)^j$ summands and the sum belongs to $\Z[x]$.
We use $j=1$ for logarithmic derivatives and higher orders for the witnesses in \secref{sec:lv-low}.

\subsection{Reconstructing individual factors}\label{sec:rank}
We first lift logarithmic derivatives from small-prime images.
At higher precision we need only as many coefficients per factor as
its degree plus one.

\paragraph{\emph{Proposals over prime fields.}}
Put $b_1=t+2\ceil{\log(N+1)}+3$.
Sample a fresh batch of distinct primes with log product exceeding $b_1+2$ by \secref{sec:sample}.
Require $p>N$ and preservation of $\deg f$. A bar denotes reduction modulo the prime at hand.
We obtain monic factors $u_i$ at each prime by one of two methods.
\begin{itemize}
\item For $k>0$ require $p>8d(2n)^4$ and compute the Smith diagonal of $\bar A$ by the Las Vegas field algorithm of \secref{sec:prelim}.
By Corollary~\ref{cor:exception}, the number of exceptional primes is polynomial in $n,d,L$.
\item For $k=0$ all pivots are available.
Compute the monic gcds $U_i=\gcd(\bar f,\bar D_i)$.
Require $U_0=1$, $U_n=\mon(\bar f)$ and $U_{i-1}\mid U_i$.
Set $u_i=U_i/U_{i-1}$ and require $u_i\mid u_{i+1}$ for $i<n$.
On the event of \lemref{lem:generic}, $\pp(\gcd(f,D_i))=\Gamma_i$.
The coprime cofactors $f/\Gamma_i$ and $D_i/\Gamma_i$ stay coprime outside the primes dividing the nonzero resultants or the relevant leading coefficients.
Their degrees are at most $N$ and heights at most $O(C)$, so the total number of exceptional primes across all $i$ is polynomial in $n,d,L$.
This version avoids field Smith computations.
\end{itemize}
In either case the entire batch is good with conditional probability at least $7/8$.
On a good batch each $u_i$ is the monic reduction of $\sigma_i=\Gamma_i/\Gamma_{i-1}$.
The verification will also be sound for an exceptional batch.

Require a common degree list $h_i=\deg u_i$ across the batch, with $h_i$ nondecreasing and $\sum_i h_i=D$.
Compute the signed lifts $L_i$ of
\[
          \bar f\,u_i'/u_i \pmod p .
\]
The quotients are polynomials since $u_i\mid\bar f$.
On a good batch the lifts equal $f\sigma_i'/\sigma_i\in\Z[x]$, of coefficient bit length at most $b_1$ by \eqref{eq:hasse}.
Reject inconsistent lifts, heights exceeding $b_1$ and degrees exceeding $D-1$.
This stage costs $\soft(n^\rho dt)$ in expectation, since the scalar work per prime costs $\soft(nN)$ field operations.

\paragraph{\emph{Reconstruction at higher precision.}}
Complete the field checks before raising the precision.
For $h_i=0$ take $g_i=1$ and require $L_i=0$.
For $h_i>0$ write $w=z^{h_i}Y(1/z)$ for the reversal of a prospective monic degree-$h_i$ factor $Y$.
Put $F^*=z^D f(1/z)$ and $L_i^*=z^{D-1}L_i(1/z)$.
Logarithmic differentiation gives
\[
 zw'/w=h_i-L_i^*/F^*,\qquad w(0)=1.
\]
Check that the right-hand side has zero constant term, divide it by $z$, integrate with zero constant and exponentiate through degree $h_i$.
Use one common batch of sieved primes $>N$ avoiding $\lc(f)$.
All integration denominators are units. For a target logarithm $v$, the update $w\leftarrow w(1+v-\log w)$ doubles the precision, with $\log w$ obtained by integrating $w'/w$.
The series therefore cost $\soft(h_i+1)$ field operations per factor and prime.

Reduce $F^*$ once per batch. For each $L_i^*$ read only the first
$h_i+1$ positions, padding with zeros as needed. These lengths sum to
$D+n$ even on a rejected trial.
Recover $\lc(f)w$ by signed Chinese remaindering with log product $>C+t+3$.
On good data this polynomial is integral because $\lc(\sigma_i)\mid\lc(f)$.
Reverse the list at length $h_i+1$, keeping trailing zeros in $w$ to preserve factors of $x$.
Reject a zero lift, an excessive height, a degree mismatch or an incorrect leading coefficient before taking the positive-leading primitive part $g_i$.

\paragraph{\emph{Checks before verification.}}
Before building any product tree, recheck the degrees and the bound $C$
on the sum of the log $1$-norms of the normalized entries. Allow $n$ extra
bits when summing rounded-up lengths. A balanced tree now multiplies even
a false tuple in $\soft(NC)$ bit operations.
Verify the exact product $g=\pp(f)$ and check consecutive divisibilities
by capped exact divisions. The total degree, counting one extra position
per operation, is $O(N)$. These checks and the higher-precision series
cost $\soft(NC)$ in total. Reducing all $n$ full length-$N$ lists of
coefficients of the $L_i$ at this precision would lose this bound.

Require agreement up to units of the entire tuple with one common original field image.
When $k>0$, each true $\Gamma_i$ divides every $i$-minor over $\Z[x]$ and retains its degree at the common prime because $\Gamma_i\mid f$.
Its reduction therefore divides the modular prefix, giving
\begin{equation}\label{eq:lv-dominance}
                 \deg\Gamma_i\le a_i .
\end{equation}
When $k=0$ the algorithm needs no such inequality.
Every surviving $g_i$ and $G_i$ divides $f$, even for a false proposal.

\subsection{Certifying the first factors by rank}
Skip this step if $k=0$.
For $q\ne0$ let $\nu(q)$ be the rational dimension of the kernel of multiplication by $A$ on $(\R/(q))^n$. Write $s_j$ for the true monic Smith entries.
\begin{lemma}\label{lem:null}
Assume \eqref{eq:chain} and \eqref{eq:lv-dominance}.
The first $k$ proposed factors are correct up to units if and only if
\begin{equation}\label{eq:null}
 \nu(g_i)=\deg G_i+(n-i)\deg g_i\qquad (1\le i\le k).
\end{equation}
\end{lemma}
\begin{proof}
Smith equivalence descends modulo $g_i$. In one coordinate the kernel is generated by $g_i/\gcd(g_i,s_j)$ modulo $g_i$. Hence
\[
 \nu(g_i)=\sum_{j=1}^n \deg\gcd(g_i,s_j)
 \le \deg\Gamma_i+(n-i)\deg g_i
 \le \deg G_i+(n-i)\deg g_i.
\]
Equality for every $i\le k$ forces $\deg\Gamma_i=\deg G_i$, hence $\deg s_i=\deg g_i$ by successive differences.
Equality in the first inequality also forces $s_i\mid g_i$.
Conversely, correctness through $k$ gives equality by divisibility of the true chain.
Constant factors give zero-dimensional tests and repeated $g_i$ require only one test.
\end{proof}

\subsection{Batching the nullity tests}
Put $h=\deg g_k$. If $h=0$ all tests are trivial.
Otherwise $h\le D/(s+1)$ since $g_k^{s+1}\mid f$.
The key to batching is to represent each nonunit $g_i$ under test by a
suffix of one list. Set $g_0=1$ and list the nonconstant quotients
$g_i/g_{i-1}$ for $i=k,k-1,\ldots,1$ in that order.
Group adjacent quotients into products $Q_1,\ldots,Q_m$. A quotient of degree greater than $d$ forms its own group.
Within each intervening run, close a group as soon as its degree reaches $d$, retaining a final short group if necessary.
An ordinary group has degree below $2d$, and $m=O(1+h/d)$.
Write $\Delta_j=\deg Q_j$.
The exact divisions and balanced products for all groups together cost $\soft(NC)$.
Indeed $\sum_{i\le k}\deg g_i\le D$, all group products divide $g_k$, and the total degree at each product-tree level is at most $h$.

In this construction the $u_j$ are vector variables, independent of the field images in \secref{sec:rank}.
For $1\le j\le m$, introduce vector polynomials $u_j,v_j$ of degrees $<\Delta_j,<d$, respectively, and put $v_0=0$. Form the square rational linear map of order $n(h+md)$ with output blocks
\begin{equation}\label{eq:chainmap}
       A u_j+v_{j-1}-Q_j v_j,\qquad \deg(\text{block }j)<d+\Delta_j.
\end{equation}
Take all $v$ columns first.
Process $u$ blocks in order $m,m-1,\ldots,1$.
If the list within block $j$ is $q_1,\ldots,q_b$, use the following basis in each coordinate.
Process $\ell$ in decreasing order and keep all coordinates of a group together.
The basis consists of
\[
 (q_1\cdots q_{\ell-1})x^a,\qquad
 0\le a<\deg q_\ell,\qquad \ell=b,b-1,\ldots,1.
\]
These polynomials have distinct degrees from $0$ to $\Delta_j-1$.
A cut after group $\ell$ restricts $u_j$ to all multiples of $P=q_1\cdots q_{\ell-1}$ of degree $<\Delta_j$, with all earlier $u$ blocks zero.
The later blocks are unrestricted.

\begin{lemma}\label{lem:batch}
The nullity at this cut equals $\nu(q)$ for $q=(Q_j/P)Q_{j+1}\cdots Q_m$. One ordered column rank profile supplies all of \eqref{eq:null}.
\end{lemma}
\begin{proof}
The zero earlier inputs force $v_1=\cdots=v_{j-1}=0$ in a kernel vector. Write $u_j=Pz$, $b'=Q_j/P$. Cancelling $P$ gives $Az=b'v_j$. Put
\[
 w=z+\sum_{i=j+1}^m b'Q_{j+1}\cdots Q_{i-1}u_i.
\]
Successive divisions by $b',Q_{j+1},\ldots,Q_m$ give a bijection of the allowed $u$ inputs with all $w$ of degree $<\deg q$.
The equations telescope to $Aw=qv_m$.
Conversely, if $q\mid Aw$, reduction modulo $b'$ gives $v_j=Az/b'$ of degree $<d$.
After division by $b'$, reduction modulo the next factor gives $v_{j+1}=(Au_{j+1}+v_j)/Q_{j+1}$, again of degree $<d$.
Continue to the last block.
Thus the $v$ variables are uniquely determined.
Count the profile indices in each prefix and subtract from its width.
\end{proof}

\subsection{Column heights and the cost of the rank test}\label{sec:column-cost}
Write $H_*=N/s\ge d$ and let $b_j$ be the additive sum of \lemref{lem:mass} for $Q_j$, including its content.
Since $(\prod_j Q_j)^{s+1}\mid f$,
\[
                 \sum_j b_j\le C/(s+1)=\soft(nW_*/s).
\]
Every integral subproduct in group $j$ has log $1$-norm at most $b_j$.
A $v$ column from this group has height $O(1+b_j)$ and an ordinary $u$ column has height $O(L+b_j)$, including the multiplication by $A$.
For a large singleton the $u$ basis consists of monomials, so its columns have height $O(L)$.
Using $\Delta_j<2d$ for ordinary groups gives the following bound on the sum of column heights.
\[
 O\big(n((d+h)L+d\sum_j b_j)\big)=\soft(nH_*W_*).
\]

To make the height bound uniform, use signed digits in base $2^b$ with
$b=\ceil{W_*+\log(2n)}$. Replace each column $c=\sum_{\ell=0}^{a-1}2^{b\ell}c_\ell$
by its $a$ consecutive digit columns. Add rows imposing
$z_{\ell+1}=2^b z_\ell$ on the variables of this group.
At every original column boundary, retaining the first variable of each
group maps the new kernel bijectively onto the old one. Unused groups
have zero variables. The resulting matrix has order $\soft(nH_*)$
and entry height $O(b)$.
Apply \cite[Theorem~1.2 and Lemma~6.2]{ZW26}.
At each required cut, subtract the number of selected columns in the prefix
from the number of digit columns there. The bijection gives the original
prefix nullity regardless of which columns are selected within a digit group.

Construct successive partial products within each ordinary group and convolve each with the $n^2$ entries of $A$.
There are at most $\Delta_j<2d$ partial products in an ordinary group. Thus construction costs
\[
 \soft\left(n^2(dhL+d^2\sum_j b_j)\right)
 \subseteq \soft((nH_*)^2W_*).
\]
Here $d^2n/s=dH_*\le H_*^2$. Large singletons require only shifts.
Writing the matrix and splitting its columns fit the same quadratic bound.
The total cost of the ordered rank computation, apart from the scalar work already counted, is $\soft((n^2d/s)^\rho W_*)$.

\subsection{One reciprocal test for all trailing rows}\label{sec:lv-phase}
We must certify $G_i\mid J$ for all $k\le i\le n$ and $J\in\mathcal J_i$.
At zero, sum the orders of the factors to obtain $v_0(G_i)$ and compare
it with $v_0(J)$, taking $v_\alpha(0)=+\infty$ for a zero polynomial.
On the unit circle we align the phases of the row contributions so
that their leading terms cannot cancel.
Write $\rev_b P=x^bP(1/x)$ for $\deg P\le b$. Set
\[
 Y_i=\sum_{J\in\mathcal J_i}J\rev_N J,\qquad
 Z_i=x^{a_i}Y_i,\qquad
 B_j=g_j\rev_{\deg g_j}g_j .
\]
Define the polynomial $\mathcal T$ and the common test by
\begin{equation}\label{eq:aggregate}
 \mathcal T=\sum_{i=k}^n Z_i\prod_{j=i+1}^n B_j,\qquad
 g\rev_D g\ \mid\ \mathcal T .
\end{equation}
We reconstruct a bounded quotient and verify it by exact multiplication.
A quotient above the prescribed height may cause rejection.
The next lemma gives the two guarantees we need.

\begin{lemma}[Combined reciprocal certificate]\label{lem:lv-circle}
If $G_i\mid J$ for every $i\ge k$ and $J\in\mathcal J_i$, the bounded test accepts.
If it accepts, $v_\alpha(J)\ge v_\alpha(G_i)$ for every such pair and every $\alpha$ on the unit circle.
The test costs $\soft(s^2Nt+NC)$ bit operations, including on rejected candidates.
\end{lemma}
\begin{proof}
\emph{Completeness.}
Suppose $G_i$ divides every entry $J$ in its row and write $J=G_iQ_{i,J}$. Reversing both factors with the prescribed padding gives
\[
 \rev_N J=(\rev_{a_i}G_i)(\rev_{N-a_i}Q_{i,J}).
\]
The quotient in \eqref{eq:aggregate} is therefore
\[
 \sum_{i=k}^n x^{a_i}\sum_{J\in\mathcal J_i}Q_{i,J}\rev_{N-a_i}Q_{i,J}.
\]
Its log norm is at most $2C+O(\log(2n))$, which gives the reconstruction bound.

\emph{Soundness on the circle.}
For $x=e^{\mathrm i\theta}$ the real coefficients give
\[
 x^{-(N+D)}\mathcal T(x)=
 \sum_{i=k}^n\sum_{J\in\mathcal J_i}
     |J(x)(g/G_i)(x)|^2 .
\]
The shifts give each summand the same phase, since $a_i+N+(D-a_i)=N+D$.
In the real local parameter $\theta$, each nonzero squared modulus has
a positive leading Taylor coefficient. The sum therefore has the least
order among its terms. The parametrization has nonzero derivative and
at least one pivot is nonzero, so for $|\alpha|=1$ we obtain
\[
 v_\alpha(\mathcal T)=2\min_{i,J}\big(v_\alpha J+v_\alpha g-v_\alpha G_i\big).
\]
Conjugation gives $v_\alpha(g\rev_D g)=2v_\alpha g$, proving the claim.

\emph{Cost.}
Form the $Y_i$ in $\soft(s^2Nt)$ bit operations.
For an interval $I=[a,b]$ of row indices, store
\[
 B_I=\prod_{j=a}^b B_j,\qquad
 \mathcal T_I=\sum_{i=a}^b Z_i\prod_{j=i+1}^b B_j,
\]
with $B_0=1$. A leaf $i$ stores $(B_i,Z_i)$.
Merge neighboring intervals $I_1,I_2$ by
\[
 (B_{I_1}B_{I_2},\ \mathcal T_{I_1}B_{I_2}+\mathcal T_{I_2}).
\]
For an interval $I$ set $b_I=\sum_{j\in I,\ j>0}\log\|g_j\|_1$.
Both polynomials have degree $O(N)$ and log norm at most
$2b_I+O(t+\log(2n))$ by the formula for the weighted sum.
At each level the intervals are disjoint, so $\sum_I b_I\le C$ up to
rounding. Using the actual operand heights and convolution guard bits
gives $\soft(N\sum_I(t+b_I))$ per level and $\soft(N(st+C))$ for the
tree. Charging $C$ at every node would lose this saving.

Build the divisor in \eqref{eq:aggregate} from the full product $g$ even when the tree begins at $k>0$.
Reconstruct the signed quotient within the bound above and check it by multiplication in $\Z[x]$ as in \secref{sec:scalar}.
Reject if reconstruction or the equality fails. This costs $\soft(NC)$.
\end{proof}

\begin{example}[Why the phases must agree]
Let $N\ge 3$, $h=1+x$ and $g_1=g_2=g_3=h$.
Take a boundary row $(1)$ at index zero and subsequent lists $(1)$, $(h,h)$ and $(h^2)$.
Without the shifts $x^{a_i}$ in \eqref{eq:aggregate}, the three nonboundary terms sum to
\[
 x^{N-2}h^4(x^2+2x+1)=x^{N-2}h^6 .
\]
The boundary term is divisible by $h^6$ as well, so the unshifted test passes.
After alignment the three terms give $4x^{N+1}h^4$, and the test rejects.
These lists illustrate the polynomial identity. They need not be the rows of one input matrix.
\end{example}

The restriction to the circle is necessary. For $G=x-2$ and $J=2x-1$ we have $G\rev_1G=J\rev_1J$, yet $G\nmid J$.
We handle the remaining roots using short witnesses.

\subsection{Short witnesses for the remaining roots}\label{sec:lv-low}
Set
\[
 R=\min\{N,\ceil{10^5t\ceil{\log(2N)}^3}\}.
\]
Any nonzero root of $G_i$ of multiplicity $>R$ is a root of unity.
Indeed it has at least that multiplicity in $f$.
For a noncyclotomic irreducible $q\ne x$ the proof of \lemref{lem:mass} gives $\log\MM(q)\ge1/(10^5\log^3(2N))$. Multiplicativity and $\log\MM(f)\le t$ therefore exclude multiplicity above $R$.

For each nonconstant $G_i$ with $i\ge k$ choose $c_{ij}$ independently and uniformly from $\{1,\ldots,W_0\}$. With the Hasse derivatives of \eqref{eq:hasse}, define
\begin{equation}\label{eq:lv-hasse-comb}
 P_i=\sum_{j=1}^R c_{ij}G_i^{[j]},\qquad E_i=fP_i/G_i.
\end{equation}
At a root of $G_i$ of multiplicity $m\le R$, the $m$th Hasse derivative is nonzero. Conditional on the other coefficients, at most one choice of $c_{im}$ causes cancellation.
The probability of any such cancellation is below $1/8$ by a union bound over at most $(n+1)N$ roots across the rows.

\paragraph{\emph{Constructing the witnesses.}}
If $Z=f$ or $Z$ is a nonzero row entry divisible by $G_i$, then $ZP_i/G_i$ is integral. By \eqref{eq:hasse} its coefficient bit lengths are at most
\begin{equation}\label{eq:witness-cap}
 b_{\rm w}=t+2R\ceil{\log(N+1)}+\ceil{\log(1+RW_0)}+4=\soft(t).
\end{equation}
Reconstruct $E_i$ within this bound. For each $J\in\mathcal J_i$ require an integer polynomial $V_{i,J}$ of degree at most $N$ and coefficient bit length at most $b_{\rm w}$ satisfying
\begin{equation}\label{eq:witness-check}
 V_{i,J}f=JE_i\qquad\text{in }\Z[x].
\end{equation}
When $G_i\mid J$, the witness $JP_i/G_i$ satisfies these bounds. For $G_i=1$, skip row divisibility but keep the pivot test.

Sieve distinct primes exceeding $N$ and avoiding $\lc(f)$ until their log product exceeds $b_{\rm w}+2$.
Sieving up to $\soft(N+t+b_{\rm w})$ and excluding divisors of $\lc(f)$ in a batch fit the claimed cost.
Reduce the $g_j$ simultaneously and form the prefixes in each field.
Using factorial convolution, compute $P_i$ in $\soft(N)$ operations per row and prime from
\[
 [x^a]P_i=\sum_{\substack{1\le j\le R\\a+j\le a_i}}
 \frac{(a+j)!}{a!\,j!}\,[x^{a+j}]G_i\,c_{ij}.
\]
Indeed reversing the sequence of factorial-weighted coefficients of $G_i$ gives all these sums by one convolution.
Divide $fP_i$ by $G_i$ in each field and reconstruct $E_i$ by signed CRT.
Fix this lift before dividing $JE_i$ by $f$ to reconstruct $V_{i,J}$.
The same prime list suffices for both lifts, since all divisor degrees are preserved.
Reject a nonzero modular remainder, a degree above $N$ or a height exceeding \eqref{eq:witness-cap}.
Check each identity \eqref{eq:witness-check} by integer multiplication.
The total cost is $\soft(NC+nNt+s^2Nt)$.
The first term pays for batched reductions of the individual factors, the second for all prefixes at short precision and the third for the witnesses.

A unique bounded lift can still fail the integer identity.
Take $f=x-8$, $E=1$, $J=x^3-1$ and $V=x^2+8x+64$.
Then $Vf-JE=-511=-7\cdot73$. The congruence holds modulo both $7$ and
$73$, and $511>2\|V\|_\infty$, yet $Vf\ne JE$.

\subsection{One fresh prime for all remaining checks}\label{sec:lv-fresh}
The next step uses each fixed $E_i$ only through \eqref{eq:witness-check} and a modular divisibility test.
This avoids a separate exact product $E_iG_i$ at high precision for every row.

\begin{lemma}[Verification without expanding the integer prefixes]\label{lem:lv-inject}
After the checks at zero, the test of \lemref{lem:lv-circle} and the exact identities \eqref{eq:witness-check}, one fresh prime suffices to certify \eqref{eq:pivots} and \eqref{eq:both}.
A bad choice can cause rejection but never false acceptance.
\end{lemma}
\begin{proof}
Draw a fresh prime $p>N$ after fixing the operands.
Require preservation of $\deg f$ and all required pivot degrees and check that $\overline{F_{\rm rad}}$ is squarefree.
Reject if any check fails.
Reduce the radical and the individual $g_i$ once in $\soft(NC)$ bit operations.
Form all prefixes successively in $\soft(nN)$ field operations.
The degree and radical checks ensure that distinct primitive irreducible factors of $f$ retain their degrees and have disjoint squarefree reductions.
Thus one primitive divisor of $f$ divides another over $\R$ exactly when the same divisibility holds after reduction.

For nonconstant $G_i$ put $K_i=\pp(f/\gcd(f,E_i))$ for the proof only.
Cancelling the gcd in \eqref{eq:witness-check} gives $K_i\mid J$. In the field compute
\[
 \widehat K_i=\bar f/\gcd(\bar f,\bar E_i).
\]
The primitive part of the characteristic-zero gcd divides both operands and retains its degree as a divisor of $f$.
It follows that $\widehat K_i\mid\bar K_i$ up to units, even if $E_i=0$.
Extra modular common factors can only \emph{shrink} the quotient $\widehat K_i$.

Let $B_i^{\rm low}$ be the product of the irreducible factors of $G_i$ with multiplicities between $1$ and $R$, each raised to its full multiplicity.
Squarefree decomposition of $\bar G_i$ gives $\overline{B_i^{\rm low}}$ up to units, by the radical check.
Test the first divisibility in
\[
 \overline{B_i^{\rm low}}\mid\widehat K_i\mid\overline{K_i}
 \quad\Longrightarrow\quad
 B_i^{\rm low}\mid K_i\mid J.
\]
The implication back to characteristic zero is valid because both
$B_i^{\rm low}$ and $K_i$ divide $f$. This certifies multiplicities
from $1$ through $R$. Larger multiplicities occur only at zero or on
the unit circle, where the earlier tests apply.
Hence $G_i\mid J$ for every row entry, including the boundary pivot $D_k$.

Now $\bar D_i/\bar G_i$ is the reduction of the exact quotient for every $i\ge k$.
Require its gcd with $\bar f$ to be constant.
The degree checks ensure that a common nonconstant factor in characteristic zero would survive.
All field tests cost $\soft(N)$ operations per row. For the squarefree decomposition use the multiplicity classes computed in \secref{sec:integer}, which apply since $\deg G_i<p$.
\end{proof}

\paragraph{\emph{Probability of rejecting a true assertion.}}
For good derivative choices, $P_i$ is nonzero at every root of multiplicity at most $R$ in $G_i$.
On genuine data, reconstruction of \eqref{eq:lv-hasse-comb} is exact, and at each such root $v(E_i)=v(f)-v(G_i)$. Hence $B_i^{\rm low}\mid K_i$.
The modular inclusion can fail only through degree loss, a collision in the radical or a prime divisor of a nonzero resultant of coprime cofactors after removing the true gcd.
The same resultant argument applies to the pivot tests.
Hadamard's inequality bounds the total log product of excluded primes by a polynomial in $n,d,L$.
Applying \secref{sec:sample} to their union gives rejection probability at most $1/8$ on true assertions.

\begin{example}[Why the radical must remain squarefree]
Fix a prime $p>2$ and set $a=x-2$, $b=x-2-p$, $f=ab$, $E=a$.
Then $K=b$ and $a\nmid K$ in characteristic zero.
Modulo $p$, $\bar a=\bar b$ divides $\bar f/\gcd(\bar f,\bar E)$ and the degree of $f$ is unchanged.
The primitive radical acquires a repeated root, so the squarefreeness check in Lemma~\ref{lem:lv-inject} detects this collision.
\end{example}

\subsection{Complete Las Vegas procedure}
\begin{algorithm}[Las Vegas Smith form]\label{alg:s-lv}\leavevmode\par\nopagebreak
\begin{steps}
\step{Prepare} Compute $f$ by signed CRT. If $D=0$, return $I$.
Compute $\rad(f)$, choose $s$ as in \secref{sec:lv-compare} and put $k=n-s$.
On failure in the following steps restart at step~2 with independent random choices.
\step{Bordered minors} Compute $D_k$ and the trailing rows in both orientations as in \secref{sec:lv}. Reject a zero required pivot.
\step{Individual factors} Reconstruct $g_1,\ldots,g_n$ as in \secref{sec:rank}. Check the degrees, height sum, product, divisibility chain and agreement with a common field image.
\step{Early factors} For $k>0$ verify \eqref{eq:null} by one ordered column rank profile, omitting zero-dimensional tests.
\step{Trailing rows} Include the boundary row. Check the orders at zero, the common reciprocal condition \eqref{eq:aggregate} and, where required, the short identities \eqref{eq:witness-check}.
Apply the fresh-prime test of \lemref{lem:lv-inject}.
\step{Output} Return $\diag(\mon(g_1),\ldots,\mon(g_n))$.
\end{steps}
\end{algorithm}

\begin{theorem}[Las Vegas Smith bound]\label{thm:s-lv}
For every nonsingular input \algref{alg:s-lv} returns the monic Smith diagonal in expected $\soft(\CLV)$ bit operations, with $\CLV$ given by \eqref{eq:clv}.
With all rows the expected cost is $\soft(n^4dL+n^2d\sqrt{dL})$ even with
cubic matrix arithmetic. For bounded $d$, optimizing $s$ gives
$\soft(n^{13/4+\varepsilon}L)$.
\end{theorem}
\begin{proof}
For $k>0$, Lemmas~\ref{lem:null} and~\ref{lem:batch} give the true first $k$ prefixes on acceptance.
For $k=0$ only $G_0=1$ is needed.
By \lemref{lem:lv-inject} all required row and pivot conditions hold.
Thus \lemref{lem:local} proves correctness on every acceptance, even when all proposal primes are exceptional.

For the true prefixes, every required minor divisibility holds.
Under the conditions of \lemref{lem:generic} all pivot coprimality assertions hold as well.
Each of the five events below has probability at most $1/8$ conditional on the preceding good choices.
\begin{enumerate}
\item The preconditioners fail the conditions of \lemref{lem:generic}.
\item The independent reconstruction batch loses a required pivot.
\item The proposal batch contains an exceptional prime or a repetition.
\item A derivative combination vanishes at a required low-multiplicity root.
\item The fresh verification prime rejects a true assertion.
\end{enumerate}
The sieved reconstruction batches preserve degrees deterministically. Internal exact Las Vegas routines retry locally.
A trial therefore succeeds with probability at least $3/8$, conditional on any previous history.

The determinant costs $\soft(n^\rho dt)$ bit operations by \secref{sec:prelim}, and the radical costs expected $\soft(NC)$.
Including this preparation, the uniform expected cost conditional on reaching a trial is at most
\[
  \soft\left(n^\rho dt+NC+nNt+s^2Nt+
      \mathbf{1}_{s<n}(nN/s)^\rho W_*\right).
\]
Trial $j$ is reached with probability at most $(5/8)^{j-1}$.
Weighting the conditional costs by these probabilities gives the same expected bound even when duration and success are dependent.
Substituting $N=nd$, $t=\soft(nL)$ and $C=\soft(nW_*)$ and minimizing over $s$ gives \eqref{eq:clv}.
For $s=n$ the rank term is absent and the remaining terms fit $\soft(n^4dL+n^2d\sqrt{dL})$, even if the field computations use exponent three.
For bounded $d$ take $s=\ceil{n^{(\rho-1)/2}}$.
The row cost then has exponent $\rho+1$ in $n$ and the rank cost has exponent at most $\rho(5-\rho)/2\le\rho+1$ since $(\rho-1)(\rho-2)\ge0$.
\end{proof}

\subsection{Choice of the trailing size and comparisons}\label{sec:lv-compare}
Balancing the growing and decreasing terms in \eqref{eq:clv} gives the candidate
\[
 s_0=\min\left\{n,\left\lceil
 \left(n^{2\rho-2}d^{\rho-1}W_*/L\right)^{1/(\rho+2)}
 \right\rceil\right\}.
\]
Compare the cost at $s_0$ with that at $s=n$, where the rank term disappears.
Equivalently, evaluate the bound at powers of two up to $n$ and at $n$ itself, rounding the input parameters to powers of two within constant factors.
Rounding an optimal $s$ up to the next such choice at most doubles it.
The row term increases by at most a factor of four and the rank term cannot increase.

\paragraph{\emph{What certification costs.}}
For comparison, consider direct reconstruction from modular Smith
images without a final certificate. Set $h=N+t_0$. By \lemref{lem:height}
each coefficient of a monic factor is a fraction with numerator and
denominator of magnitude below $2^h$, obtained by dividing a primitive
factor by its leading coefficient. Use \secref{sec:sample} to draw
$2h+3$ primes above $8d(2n)^4$, allowing $t_0+nE$ exceptions by
Corollary~\ref{cor:exception}. Report failure on a repetition, a degree
drop, inconsistent degree lists or failed rational reconstruction.
With probability at least $7/8$ the primes are distinct and all images
specialize correctly. On this event the product exceeds $2^{2h+1}$
and the reconstruction is exact.

Using \cite[Proposition~41]{Sto03} as in \secref{sec:arith}, this
Monte Carlo procedure takes expected
$\soft(n^\omega dh)=\soft(n^{\omega+1}d(d+L))$ bit operations,
including the batched reductions and reconstruction of $O(N+n)$
coefficients. The exceptional event can yield an undetected error.
For bounded $d$ and $\omega=\rho$, \thmref{thm:s-lv} attains the same
order with zero error. The comparison is obtained by combining the
field algorithm and the height bounds above.

\paragraph{\emph{The number of bordered rows.}}
To compare the costs of modular precision and bordered minors, consider the benchmark
\begin{equation}\label{eq:prior-lv}
 \soft\left(n^{\rho+1}d(d+L)
       + n^2dL\min\{n^2,(n^\rho d)^{2/3}\}\right).
\end{equation}
The new bound is no larger up to logarithmic factors throughout the parameter range.
Indeed take $s=\min\{n,\ceil{(n^\rho d)^{1/3}}\}$.
The two terms independent of $s$ are covered by the first term of \eqref{eq:prior-lv}, since $W_*=O(d+L)$, and the row cost by the second.
When $s<n$ one has $d<n^{3-\rho}$.
Using $W_*/L\le 2\sqrt d$, the ratio of the rank term to the row cost is bounded by
\[
 \frac{(n^2d/s)^\rho W_*}{s^2n^2dL}
 \le 2n^{(4\rho-6-\rho^2)/3}d^{(4\rho-7)/6}
 \le 2n^{(-6\rho^2+27\rho-33)/6}.
\]
The last exponent is negative.
At $s=n$ the rank term is absent.
In particular the exponent for bounded $d$ decreases from $2+2\rho/3$ to $\rho+1$.
For $d=n$ and polylogarithmic $L$, the full-row bound is $\soft(n^5)$ compared with $\soft(n^{\rho+3})$ in \eqref{eq:prior-lv}.
The two estimates may coincide in other regimes.

The benefit of reconstructing the individual factors is most visible at high degree.
If $d=n^4$ and $L$ is polylogarithmic in $n$, taking $s=n$ gives $\soft(n^8)$.
For $s<n$ the rank term already exceeds this cost.
Charging $n$ high-precision prefix computations at the full
degree bound would give $n^3dW_*=\soft(n^9)$ for reconstruction alone.
These are upper bounds for two ways of accounting for the work.

\section{Factored Hermite form}\label{sec:factored}
To specify $H$, it suffices to describe $A\R^n$ and give the diagonal
degrees of $H$. Two triangular computations recover these data. The
first gives congruences for module membership, the second the degree
profile. A remainder tree reduces the generators. We count the cost
of expanding requested columns of $H$ separately.

\begin{definition}[Factored column Hermite output]\label{def:mass}
For the Smith form $S$ of $A$ and the column Hermite profile $\delta$, the factored output is $(S,Y,\delta)$ where $Y\in\R^{n\times n}$ satisfies
\begin{equation}\label{eq:mass}
 A\tr Y\equiv0\pmod S,\qquad VY\equiv I\pmod S
       \quad\text{for some }V\in\R^{n\times n}.
\end{equation}
Both congruences use modulus $s_i$ in column $i$. Each entry of column
$i$ of $Y$ must have degree below $\deg s_i$, so this column vanishes
when $s_i=1$. Following the integer convention of \cite[Definition~3]{LS26},
we call $Y$ a reduced right Smith massager of $A\tr$.
\end{definition}

\begin{lemma}[Column recovery]\label{lem:recover}
The pair $(S,Y)$ determines $A\R^n$. Given $\delta$, we can recover any
column of $H$ by solving a consistent linear system over $\Q$ with a unique solution.
\end{lemma}
\begin{proof}
Consider the map
\[
 \phi:\R^n\longrightarrow\bigoplus_i\R/(s_i),\qquad
 v\longmapsto\big((Y\tr v)_i\bmod s_i\big)_i.
\]
The second congruence in \eqref{eq:mass} makes $\phi$ surjective.
Indeed, for any vector $w$ of representatives, $V\tr w$ maps to the
class of $w$. The first congruence gives $A\R^n\subseteq\ker\phi$.
Equality follows since both spaces have codimension $D$ over $\Q$.

For column $j$ impose $v_i=0$ for $i<j$, $v_j=x^{\delta_j}+u_j$,
and $v_i=u_i$ for $i>j$, where $\deg u_i<\delta_i$.
Set $\phi(v)=0$ by equating the coefficients of the remainders.
Column $j$ of $H$ solves this system. Any difference of solutions is
a vector $Hw$ of degree below $\delta_i$ in each row $i$.
If $w\ne0$ and $i$ is its first nonzero coordinate, then
$(Hw)_i=H_{ii}w_i$ has degree at least $\delta_i$, a contradiction.
\end{proof}

The transpose in Definition~\ref{def:mass} is essential.
The two distinct lower Hermite forms
$A_c=\left(\begin{smallmatrix}1&0\\ c&x\end{smallmatrix}\right)$,
$c=0,1$, have the same $S=\diag(1,x)$ and profile $(0,1)$.
The matrix $\diag(0,1)$ would satisfy the congruences for both inputs
if we replaced $A_c\tr Y$ by $A_cY$.

\subsection{Two triangular computations}
We use $B=PAQ$ to find the generators and $B=AQ$ to find the profile.
Apply \lemref{lem:tree} with $s=n$ to each matrix, choosing fresh
constant preconditioners each time. In the notation of
\secref{sec:tree}, set
\begin{equation}\label{eq:beta}
 \beta_0=1,\quad \beta_i=\pp(\gcd(D_i,f)),\quad
 Z=\diag(\beta_i)^{-1}T .
\end{equation}
Indices in diagonal matrices here run from $1$ to $n$.
Require nonzero pivots, $\beta_n=\pp(f)$, exact integer polynomial
division for $Z$ and
\begin{equation}\label{eq:units}
 \gcd(D_i/\beta_i,f)=1\quad(1\le i\le n).
\end{equation}
The unit test \eqref{eq:units} is separate from the gcd computation
in \eqref{eq:beta}. For instance, $D_i=x^2$ and $f=x$ give
$\beta_i=x$, leaving the common factor $x$ in $D_i/\beta_i$ and $f$.

\begin{lemma}[Unreduced massager]\label{lem:unred}
Use $B=PAQ$ with both preconditioners nonsingular. In addition to
\eqref{eq:beta}--\eqref{eq:units}, require the exact divisions
\[
 W=\diag(\beta_{i-1})^{-1}FP\in\Z[x]^{n\times n},\qquad
 \sigma_i=\beta_i/\beta_{i-1}\in\Z[x]
\]
and the chain $\sigma_i\mid\sigma_{i+1}$ for $i<n$.
Then $s_i=\mon(\sigma_i)$, and reducing column $i$ of $W\tr$ modulo
$\sigma_i$ gives a matrix $Y$ satisfying Definition~\ref{def:mass}.
\end{lemma}
\begin{proof}
The identities in \eqref{eq:flags} give
\[
 WAQ=\diag(\sigma_i)Z,\qquad
 \det W=\det P\prod_{i=1}^n\left(\frac{D_{i-1}}{\beta_{i-1}}\right),\qquad
 \det Z=\prod_{i=1}^n\left(\frac{D_i}{\beta_i}\right).
\]
Both $W$ and $Z$ are invertible over the localization at each
irreducible factor of $f$. The $\sigma_i$ are ordered by divisibility
and their product is $\pp(f)$. Local equivalence at these factors
therefore proves the Smith claim, and Gauss's lemma gives primitivity.

Transposing yields $A\tr W\tr=Q^{-\mathsf T}Z\tr\diag(\sigma_i)$.
Since $\det W$ is coprime to $f$, the adjugate identity and a scalar
B\'ezout relation give an inverse of $W\tr$ modulo $f$. This inverse
supplies the second congruence modulo each $s_i$, since $s_i\mid f$.
Columnwise reduction preserves both congruences.
\end{proof}

\begin{lemma}[Column profile]\label{lem:profile2}
For $B=AQ$ with no left preconditioner, the tests
\eqref{eq:beta}--\eqref{eq:units} give $\beta_i=\Lambda_i$ and
$\delta_i=\deg\beta_i-\deg\beta_{i-1}$. No Smith divisibility chain
is required for these quotients.
\end{lemma}
\begin{proof}
At any irreducible $g\mid f$ the matrix $Z$ is invertible over $\Q[x]_{(g)}$ by \eqref{eq:units}. We have
\[
 BZ^{-1}=F^{-1}\diag(\beta_i).
\]
The left side has entries in this local ring. The right side is lower
triangular, so the only nonzero maximal minor of its first $i$ rows is
the leading minor $\prod_{j=1}^i(\beta_j/D_{j-1})$.
By \eqref{eq:units} it equals $\beta_i$ times a local unit.
The invertible right transformations preserve the ideal generated by
these minors. Hence $v_g(\Lambda_i)=v_g(\beta_i)$ for each $g\mid f$.
Both polynomials are primitive with positive leading coefficient and
divide $f$, by Proposition~\ref{prop:prefix} and \eqref{eq:beta}.
They are therefore equal. Taking successive degree differences gives
the desired profile.
\end{proof}

The two lemmas certify every accepted choice. To see why the divisions
succeed on the good event of \lemref{lem:generic}, recall that then
$\beta_i=\Gamma_i$ for $PAQ$ and $\beta_i=\Lambda_i$ for $AQ$.
Every nonzero entry in row $i$ of $T$ is a maximal minor of the first
$i$ rows. For $PAQ$, each entry of $F_iP$ is an integer linear
combination of $(i-1)$-minors of $B$. Cauchy--Binet and Gauss's lemma
give all required divisions. Neither computation calls \algref{alg:s-lv}.

\subsection{Height bounds for the triangular computations}\label{sec:factheight}
A dividend can have degree $N$ even when $D$ is small. We control
coefficient growth by using the degree of the
divisor $\beta_i$, which is at most $D$.

\begin{lemma}[Division by a factor of small degree]\label{lem:short-divisor}
Let $U,V\in\Z[x]$ be nonzero with $\deg U\le N$ and $V\mid U$.
Then
\[
 \norm{U/V}\le (N+1)^{\deg V}\norm U .
\]
\end{lemma}
\begin{proof}
Factor $V$ over $\C$ for the proof. For one exact division by
$x-\alpha$, write the dividend and quotient coefficients as $u_j$
and $v_j$, with zero padding.
If $|\alpha|\le1$, use $v_{j-1}=u_j+\alpha v_j$ starting at the
leading end. If $|\alpha|>1$, use
$v_j=(v_{j-1}-u_j)/\alpha$ starting at the constant end.
Either recurrence bounds each quotient coefficient by $(N+1)$ times
the largest absolute dividend coefficient. Iterate over the linear
factors, counting multiplicities. Finally divide by $\lc(V)$, whose
absolute value is at least one.
\end{proof}

Use the height parameter $t=\soft(nL)$ of \secref{sec:tree} and put
\[
 H_*=C_1\big(t+D\ceil{\log(2N)}+1\big)
\]
for a sufficiently large absolute constant $C_1$.
The entries of $T$, $FP$ and $f$ have degree at most $N$ and
coefficient $1$-norm below $2^t$. Since $\beta_i\mid f$ and
$\deg\beta_i\le D$, \lemref{lem:short-divisor} bounds the heights of
all nonzero entries of $W,Z$ and both cofactors $D_i/\beta_i$ and
$f/\beta_i$ by $H_*$. The primitive $\beta_i$, the $\sigma_i$ and the
quotients in the divisibility chain, whenever exact, are themselves
divisors of $f$. Their heights fit $H_*$ by \eqref{eq:mahler}.
These bounds allow leading-coefficient scaling in the modular gcd.

\smallskip\noindent\emph{Exact divisions and pivot gcds.}
Use the scalar procedures of \secref{sec:scalar} with the explicit cap
$H_*$ even when $H_*<N$. Reject a nonzero modular remainder, an
oversized candidate, or a failed multiplication check in $\Z[x]$.
For each pivot gcd, verify both divisions and test coprimality of the
cofactors at a fresh prime preserving their degrees. A nonconstant
common factor in characteristic zero would survive this test.
For the true gcd, Hadamard's inequality bounds the bit length of the
nonzero cofactor resultant by $O(N(H_*+\log(2N)))$. Sampling as in
\secref{sec:sample} and retrying locally gives expected cost
$\soft(NH_*)$ per gcd. Reject the trial before computing gcds if any
required pivot is zero.

\smallskip\noindent\emph{Unit tests.}
To check \eqref{eq:units}, reuse the quotients $D_i/\beta_i$.
Fix all operands from both computations, then draw one fresh prime.
Reject the trial if any operand or $f$ drops in degree, or if any
gcd in \eqref{eq:units} over this field differs from one.
Preserving degrees rules out false acceptance. When all assertions hold,
the same resultant bound and a union bound over both computations
give rejection probability at most $1/8$ with the sampling rule of
\secref{sec:sample}. This saves another exact gcd on the enlarged quotients.

\subsection{Reduction at increasing precision}
To reduce column $i$ of $W\tr$ modulo $\sigma_i$, we split each
dividend into blocks and increase the precision as we merge them.
This avoids using the final precision on every coefficient of a long
dividend when the modulus has small degree.

\begin{lemma}[Scaled block remainder]\label{lem:scale}
Let $g\in\Z[x]$ have degree $h\ge1$, leading coefficient $a>0$ and $\MM(g)\le2^t$.
For an integer polynomial $b$ of degree below $u$, where $u\ge h$, and coefficient magnitudes below $2^{H_*}$, one has
\begin{equation}\label{eq:remcap}
 a^u(b\bmod g)\in\Z[x],\qquad
 \bit\big(a^u(b\bmod g)\big)\le K_u:=H_*+10(u+1)(t+1)+10.
\end{equation}
\end{lemma}
\begin{proof}
The remainder is computed over $\Q$. Pseudo-division clears the
denominators by $a^u$. For the size bound, write the reciprocal of
the reversed modulus as
\[
 \frac{1}{z^h g(1/z)}
 =\frac1a\prod_{\ell=1}^{h}(1-\alpha_\ell z)^{-1}
 =\sum_{j\ge0}c_jz^j.
\]
Its coefficient recurrence gives $a^{j+1}c_j\in\Z$. Since each $\max(1,|\alpha_\ell|)\le2^t/a$, the power series expansion gives
\[
 |c_j|\le a^{-1}\binom{h+j-1}{j}(2^t/a)^j .
\]
For $j<u$ the binomial coefficient is at most $2^{h+j}$ and
$a\le2^t$, so $a^u|c_j|\le 2^{ut+2u}$.
Pad the dividend to length $u$, reverse it and multiply by this series.
The first $u-h$ coefficients give the reversed quotient. After scaling
by $a^u$, each quotient coefficient has magnitude at most
$(u+1)2^{H_*+ut+2u}$. Multiply the scaled quotient by $g$ and subtract
from $a^u b$. Since $\norm g_1\le2^{h+t}$, the result fits
\eqref{eq:remcap}, including a sign bit.
\end{proof}

\begin{lemma}[Remainder tree]\label{lem:remtree}
With the hypotheses of \lemref{lem:scale}, let $\deg b\le N$, $h\le N$ and $H_*\ge t$. The exact remainder can be written using
\[
 \soft\big(N(H_*+ht)\big)
\]
bit operations.
\end{lemma}
\begin{proof}
Pad the coefficient list to the least length $h2^j\ge N+1$ with
$j\ge0$. This length is below $2(N+1)$. Split the list into blocks
of length $h$ and read each as a polynomial starting at exponent zero.
At a leaf, store the block itself multiplied by $a^h$, since its degree
is below $h$. To merge two adjacent blocks of length $u/2$, let
$r_0,r_1$ be their unscaled residues. The new residue is
\[
 (r_0+x^{u/2}r_1)\bmod g.
\]
Use primes avoiding $a$ with product greater than $2^{K_u+2}$.
Undo the child scales modulo each prime by multiplying by $a^{-u/2}$.
Compute $x^{u/2}\bmod g$ by binary powering, combine the two residues,
and multiply by $a^u$. Signed CRT recovers the exact scaled result
by \lemref{lem:scale}. Reduction commutes with these computations
because division by $g$ introduces only powers of $a$ in denominators.

Each node costs $\soft(hK_u)$, including powering, prime selection,
simultaneous reductions and CRT. Indeed $\norm g_1\le2^{h+t}$ fits the
cap since $u\ge h$, and a sieve with batched reductions excludes
divisors of $a$ since $\log a\le t$.
There are $O((N+1)/u)$ nodes at length $u$. Summing over
$u=h,2h,4h,\ldots$ gives
\[
 \soft\left(\sum_u\frac{N+1}{u}\,h(H_*+ut)\right)
 =\soft\big(N(H_*+ht)\big).
\]
Remove the final scale, reducing fractions if desired, within this cost.
\end{proof}

\subsection{Algorithm and expected bit cost}
\begin{algorithm}[Las Vegas factored Hermite form]\label{alg:fact}
Compute $f$. If $D=0$, return $(I,0,0)$. On a failed test restart
at step~1 with fresh random choices. The exact scalar gcds retry locally.
\begin{steps}
\step{Construct generators} Take $B=PAQ$.
Apply Corollary~\ref{cor:treebits} with $s=n$, carrying the additional
matrix $CP$ in the tree to recover $FP$.
Compute \eqref{eq:beta} and perform the exact divisions and chain
checks in \lemref{lem:unred}. Keep $W$, the primitive $\sigma_i$ and
$S=\diag(\mon(\sigma_i))$.
\step{Compute the profile} Take $B=AQ$ with fresh $Q$.
Recompute $T,D_i,\beta_i$ and verify the exact divisions in
\eqref{eq:beta}. Keep $\delta_i=\deg\beta_i-\deg\beta_{i-1}$.
\step{Certify} In both computations require nonzero pivots and
$\beta_n=\pp(f)$, rejecting zero pivots as soon as they occur.
Test \eqref{eq:units} jointly as in \secref{sec:factheight}.
\step{Reduce} Set column $i$ of $Y$ to zero if $\sigma_i=1$.
Otherwise apply \lemref{lem:remtree} entrywise to column $i$ of
$W\tr$ modulo $\sigma_i$. Return $(S,Y,\delta)$.
\end{steps}
\end{algorithm}

\begin{theorem}[Factored Hermite form]\label{thm:fact}
\algref{alg:fact} computes the triple of Definition~\ref{def:mass}
with zero error in expected $\soft(\BH)=\soft(n^3dL(n+D))$
bit operations for each fixed input.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:unred} and~\ref{lem:profile2} certify every accepted
trial. A trial makes two preconditioner choices and runs two
reconstruction batches. By \lemref{lem:generic} and
Corollary~\ref{cor:treebits}, each fails with probability at most $1/8$
conditional on all preceding successes. If all four succeed, the exact
divisions and chain tests pass, and the joint unit tests fail with
probability at most $1/8$. A union bound gives success probability
at least $1-5/8=3/8$ per trial.

For $s=n$, the two triangular computations take expected
$\soft(n^2Nt)$ bit operations by Corollary~\ref{cor:treebits}, even
with cubic field arithmetic. This includes $FP$, since the tree carries
$CP$ before reconstruction. The $O(n^2)$ scalar divisions, gcds and
checks cost expected $\soft(n^2NH_*)$ by \secref{sec:factheight}.
These costs include rejected candidates and apply whenever a trial
begins. Trial $j$ is reached with probability at most $(5/8)^{j-1}$.
Summing the weighted costs gives $\soft(n^2N(t+D))$ expected bit
operations through certification.

For the final reductions write $h_i=\deg\sigma_i$.
Each $\sigma_i$ divides $f$, so $\MM(\sigma_i)\le2^t$ and
$\sum_i h_i=D$. The entries of $W$ have degree at most $N$
and height bounded by $H_*\ge t$. Lemma~\ref{lem:remtree} gives
\[
 \soft\left(n\sum_{h_i>0}N(H_*+h_it)\right)
 \subseteq\soft\big(n^2N(t+D)+nNDt\big).
\]
The same estimate covers an optional common denominator.
Every final scale divides $\lc(\pp(f))^{2(N+1)}$ since
$\prod_i\sigma_i=\pp(f)$. For the at most $nD$ coefficients in the
nonunit columns, clearing to this denominator and optionally removing
a common gcd costs $\soft(nNDt)$. Unit columns are zero.
The monic Smith entries use the same denominator and $O(D+n)$
positions. Since $t\ge n$, $N=nd$ and $t=\soft(nL)$,
the sum of all costs is
$\soft(n(n+D)Nt)=\soft(\BH)$.
\end{proof}

\section{Lower bounds and the role of representation}\label{sec:masslower}
A reduced massager has $nD$ coefficient positions. How many must hold
large coefficients? Its entries need not divide the determinant, so
\lemref{lem:height} gives no direct bound. We construct a family in
which every reduced massager is large. Evaluating at two roots makes
the argument work even with a separate denominator for each polynomial.

\begin{theorem}[Worst-case size of factored output]\label{thm:masslower}
For every sufficiently large $n$, $d\ge1$ and integer $b\ge1$ there is an input of degree at most $d$ and coefficient magnitude at most $2^b$ with cyclic quotient for which every reduced right Smith massager of $A\tr$ occupies $\Omega(n^4d^2b)$ bits.
The bound holds with rational coefficients in lowest terms, a separate common denominator per polynomial, or a single common denominator. Inputs of coefficient magnitude one can force $\Omega(n^4d^2)$ bits.
\end{theorem}
\begin{proof}
\smallskip\noindent\emph{A cyclic presentation.}
Take $r,k\ge2$ comparable in size, $h=\lceil d/2\rceil$, $m=rh$, $a=2^b$ with $b\ge1$, and $\lambda=a^k$.
Write $P_j(z)=1+z+\cdots+z^{j-1}$.
Use the following relations as the columns of $A$ on generators $v_0,\ldots,v_{3r-1}$, $t_1,\ldots,t_r$, $w_1,\ldots,w_k$ and $z_i,z'_i$ for $0\le i<r$.
\[
\begin{aligned}
 v_j&=x^{2h}v_{j-1} &&(1\le j<3r),\\
 t_1&=P_h(x^2)v_0,\qquad t_j=x^{2h}t_{j-1}+t_1 &&(2\le j\le r),\\
 w_j&=aw_{j-1}\quad(w_0=t_r),\qquad x^2t_r=w_k &&(1\le j\le k),\\
 z_i&=v_{i+r}-v_i,\quad z'_i=v_{i+2r}-v_{i+r}+xz_i &&(0\le i<r).
\end{aligned}
\]
Implement each $x^{2h}u$ by a fresh generator $u'=x^hu$ followed by $x^hu'$, and split $x^2t_r$ in the same way using $x$.
This adds $(3r-1)+(r-1)+1=4r-1$ generators and as many relations to the initial $6r+k$.
Choose $r=\lfloor(n+1)/11\rfloor$ and $k=n+1-10r$, so $n=10r+k-1$ and both $r,k$ are proportional to $n$.
Since $2h-2\le d$ and $h\le d$, the entries have degree at most $d$ even for $d=1$. Their coefficient magnitudes are at most $a$.

Unit eliminations give $v_j=x^{2hj}v_0$, $t_j=P_{jh}(x^2)v_0$ and $w_k=\lambda t_r$. Eliminating the auxiliary and the $z$ generators leaves only the relation
\[
 s v_0=0,\qquad s=(x^2-\lambda)P_m(x^2).
\]
The quotient is $\R/(s)$ and $A$ is nonsingular. The Smith form is $\diag(1,\ldots,1,s)$.

\smallskip\noindent\emph{Two evaluation points.}
Only the last column of a reduced massager can be nonzero.
Write $y(u)$ for its coordinate at generator $u$. The first congruence
in \eqref{eq:mass} imposes the displayed relations modulo $s$.
Hence every coordinate is a multiple of $y(v_0)$ modulo $s$.
The second congruence expresses $1$ as a linear combination of these
coordinates modulo $s$, so $y(v_0)$ is a unit. All coordinates have
degree below $2m$.

Fix $0\le i<r$. In the quotient,
$z_i=x^{2hi}(x^{2m}-1)v_0$ and $v_{i+2r}-v_{i+r}=x^{2m}z_i$.
Since $x^{2m}-1=(x^2-1)P_m(x^2)$ and $P_m(x^2)\mid s$, both
$y(z_i)$ and $y(z'_i)$ are divisible by $P_m(x^2)$. The degree
bound makes each quotient at most linear, so
\[
 y(z_i)=P_m(x^2)(u_0+u_1x),\qquad
 y(z'_i)=P_m(x^2)(v_0'+v_1'x).
\]
Write $u=(u_0,u_1)\tr$ and $v=(v'_0,v'_1)\tr$. Cancelling $P_m(x^2)$ from the congruence for $z'_i$ leaves a congruence modulo $x^2-\lambda$. Multiplication by $x$ in this two-dimensional algebra gives
\begin{equation}\label{eq:two}
 v=(\lambda^m I+X)u,\qquad X=\begin{pmatrix}0&\lambda\\1&0\end{pmatrix}.
\end{equation}
At $\xi=\pm\sqrt\lambda$, the value $y(z_i)(\xi)$ is
$(\lambda^m-1)\lambda^{hi}y(v_0)(\xi)\ne0$.
Since $P_m(\lambda)\ne0$, the linear polynomial represented by $u$
is nonzero at both roots. In these evaluation coordinates multiplication
by $x$ is diagonal with distinct eigenvalues $\sqrt\lambda$ and
$-\sqrt\lambda$. Thus $u$ is not an eigenvector, so $\det(u,Xu)\ne0$.
By \eqref{eq:two}, $\det(u,v)=\det(u,Xu)$ and
\begin{equation}\label{eq:ratio}
 \lambda^m=\frac{\det(v,Xu)}{\det(u,v)} .
\end{equation}
\smallskip\noindent\emph{Counting the bits.}

The ratio in \eqref{eq:ratio} is unchanged if we scale $u$ and $v$
independently by nonzero factors. With a common denominator for each
polynomial or for the whole matrix, we may therefore substitute the
two integer numerator pairs. If all four integers have magnitude below
$2^B$, the denominator determinant has magnitude at least one and the
numerator determinant has magnitude at most $(1+\lambda)2^{2B}$.
Thus $B=\Omega(m\log\lambda)=\Omega(mkb)$. Each component occurs
$m$ times, in either the even or the odd positions of its polynomial.

For coefficients encoded separately in lowest terms, group the four
coefficients at positions $2j,2j+1$ of the two polynomials for each
$0\le j<m$. If each numerator and denominator has at most $B$ bits,
clearing denominators within each vector produces integers of at most
$2B+1$ bits. The same determinant bound forces $\Omega(mkb)$ bits per
group. Counting $m$ groups in each of $r$ disjoint pairs gives
$\Omega(rm^2kb)=\Omega(n^4d^2b)$ bits under every convention.

For magnitude one, replace the $w$ chain by $w_1=t_r$ and $w_j=w_{j-1}+w_{j-2}$ for $2\le j\le k$, with $w_0=t_r$.
The generators $w_0$ and $w_1$ are distinct in the presentation.
The new $\lambda$ has $\Theta(k)$ bits and is greater than one.
All other parts of the proof remain unchanged.
\end{proof}

\begin{corollary}\label{cor:optimal}
The expected cost of \algref{alg:fact} is optimal up to logarithmic factors for the worst-case size of the explicit tuple in Definition~\ref{def:mass}.
\end{corollary}
\begin{proof}
For a coefficient bound $M\ge2$ use $b=\lfloor\log M\rfloor$ in \thmref{thm:masslower}, and use its final construction for $M=1$.
The ratio of $L$ to $\max(1,\lfloor\log M\rfloor)$ is at most logarithmic in $d+2$.
Apply \thmref{thm:fact}.
The lower bound holds for every permissible output, hence also for a randomized choice among them.
\end{proof}

This worst-case bound concerns coefficient lists. Sharing repeated
entries or using a straight-line program can change the size. The term
\emph{factored} describes how we specify the module, with no guarantee
of a shorter encoding on each input.

\section{Diagonal heights and open questions}\label{sec:questions}
\subsection{Small inputs with a larger common divisor}
How sharp is the height bound for a diagonal factor? Already in dimension
two, the question involves a common divisor of two polynomials with
small coefficients.

\begin{proposition}\label{prop:tall}
Let $g,u,v\in\Z[x]$ be nonzero, $g$ monic and $\gcd(u,v)=1$ over $\R$. The first Hermite pivot of $A_1$ and the first Smith entry of $A_2$ both equal $g$, where
\[
 A_1=\begin{pmatrix}gu&gv\\0&1\end{pmatrix},\qquad A_2=\diag(gu,gv).
\]
\end{proposition}
\begin{proof}
Use the gcd of the first row of $A_1$ and the gcd of all entries of $A_2$, respectively, by Proposition~\ref{prop:prefix}. For $A_1$ the entry $1$ forces its first Smith factor to be $1$.
\end{proof}

For $g=(x+1)(x^2+x+1)$, $u=x-1$ and $v=x^2-x+1$, the two product norms are one while $\norm g=2$.
If both products have degree at most $d$ and coefficient norm at most $M$, put $L=2+\log d+\log M$.
By \lemref{lem:mass} applied to either product,
\[
 \log\norm g=\soft(L+\sqrt{dL}).
\]
Can both products have small coefficients while $g$ attains this bound
up to logarithmic factors? Corollary~\ref{cor:diag-height} treats general
diagonal factors by bounding divisors of the determinant.

\subsection{Which costs remain open?}
\paragraph{\emph{Explicit Hermite form and multiplier.}}
Theorem~\ref{thm:uniform} and Proposition~\ref{prop:largeH} settle
the worst-case bit cost for $H$ up to polylogarithmic factors, and
Theorem~\ref{thm:multiplier} does the same for $(H,U)$. On individual
inputs, the numerators and denominators can be small even when the
profile in \eqref{eq:mult-cost} allows large degrees. Can we compute
either output in time nearly linear in the combined bit lengths of
the input and the requested output?

\paragraph{\emph{Factored Hermite form.}}
Can we compute the tuple in Definition~\ref{def:mass} deterministically
in $\soft(\BH)$ bit operations? Algorithm~\ref{alg:h-det} already gives
$\delta$ within this budget. To obtain the reduced generators, the
current algorithm samples preconditioners satisfying \eqref{eq:unitflags}
and uses modular gcd and coprimality tests.

\paragraph{\emph{Smith diagonal.}}
Can one achieve $\soft(n^{\rho+1}dL)$ for arbitrary $d$ and $L$?
In \eqref{eq:clv}, increasing $s$ reduces the cost of the rank computation but increases the cost of the bordered rows.
The additional term $n^2dW_*$ comes from the coefficient heights.
In the deterministic algorithm, larger projections shorten the integer
specialization but increase the cost of power moments and leading
determinants (\secref{sec:detcost}).

\paragraph{\emph{Smith multipliers and more general inputs.}}
The Hermite multiplier is uniquely determined by $A^{-1}H$. For Smith
form we can choose among many pairs of unimodular matrices $P,Q$ with
$PAQ=S$. How cheaply can we compute such a pair while controlling
coefficient sizes? Achieving the bounds of this paper for rectangular
or rank-deficient inputs also remains open.

\appendix
\section{An integer pencil for Hermite recovery}\label{app:pencil}
An integer pencil of order $N=nd$ recovers $H$ from a system with
small integer coefficients. The key step is to identify the $N-D$
dimensions at infinity, even when the leading coefficient matrix is
singular. This alternative to the Laurent pairing of \secref{sec:explicit}
gives an independent check on the profile and recovery procedures.
It matches the worst-case cost $\soft(n^4d^2L)$ but loses the saving
for small $D$ in \eqref{eq:bh}.

Assume $D>0$ and write $A(x)=\sum_{a=0}^d A_a x^a$, $f(x)=\sum_{a=0}^D f_a x^a$ and $J(x)=\adj A(x)$.
Use $t=t_0+n+\ceil{\log(2N+2)}$ and the data computed in \secref{sec:short-data}.
Throughout this appendix the symbols $B,C,G,K,S,T,W$ and their decorated variants are local to the pencil construction.

\subsection{Linearization, including the part at infinity}
Let $E_j$ inject $\Q^n$ at block $j$ of $\Q^N$, with $0\le j<d$. Define $\mathcal L(x)=xB+C$ by
\[
 \mathcal L(x)E_j=xE_j-E_{j+1}\quad(0\le j<d-1),\qquad
 \mathcal L(x)E_{d-1}=\sum_{a=0}^{d-1}E_a A_a+x E_{d-1}A_d.
\]
To see that $\det\mathcal L=f$, add $x^j$ times block row $j$ to
block row zero for $1\le j<d$. The first block row becomes
$[0,\ldots,0,A]$. Moving the last block column to the front contributes
a sign that cancels the determinant of the remaining triangular block
with diagonal $-I$. Eliminating the auxiliary generators gives
\[
 \R^N/\mathcal L\R^N\simeq\R^n/A\R^n=:\mathcal V,\qquad E_j u\mapsto x^j u.
\]
The inverse sends the original generators to block zero. Use a bar for classes in this quotient. Put
\[
 K(y)=\adj(\mathcal L(y)),\qquad G(y)=BK(y),\qquad
 W=C[y^D]K(y)=f_D I_N-G_{D-1},
\]
where $G_a=[y^a]G(y)$, and coefficients outside a polynomial's range are zero.

\begin{lemma}\label{lem:infinity-pencil}
The constant columns $\Q^N$ map onto $\mathcal V$ with kernel $\operatorname{im}_{\Q}W$ of dimension $N-D$. Moreover, for $0\le k\le D$ define $b_k(x)=\sum_{j=0}^k f_{D-k+j}x^j$.
For every constant vector $u$ one has
\begin{equation}\label{eq:tails-pencil}
 \overline{G_{D-1-k}u}=\overline{b_k(x)u}.
\end{equation}
\end{lemma}
\begin{proof}
Subtracting $\mathcal L(x)K(y)u$ from $\mathcal L(y)K(y)u$ shows
that $(y-x)G(y)u$ represents $f(y)u$ in the quotient. Since $f(x)$
annihilates the quotient, we can replace $f(y)$ by $f(y)-f(x)$.
Multiplication by $y-x$ is injective on vector polynomials in $y$,
as seen from their leading coefficients. After cancellation, $G(y)u$
therefore represents $((f(y)-f(x))/(y-x))u$.
Comparing coefficients gives \eqref{eq:tails-pencil}, including
$k=D$ where $b_D=f$.
At $k=0$ the relation shows that all columns of $W$ vanish in the quotient.

The polynomials $b_0,\ldots,b_{D-1}$ have successive degrees
$0,\ldots,D-1$ and leading coefficient $f_D\ne0$, so they form a
basis for polynomials of degree below $D$. Every class has a
representative of degree below $D$ in each coordinate because $f$
annihilates $\mathcal V$. By \eqref{eq:tails-pencil}, constants therefore
map onto $\mathcal V$. The Smith form gives $\dim_{\Q}\mathcal V=D$,
so the kernel $\mathcal K$ of this map has dimension $N-D$.

It remains to show that the columns of $W$ span $\mathcal K$.
For $u\in\mathcal K$ there is a polynomial vector $q(x)$ with
$\mathcal L(x)q(x)=u$, unique by nonsingularity. Set $R_0u=-Bq(0)$.
Then
\[
 \mathcal L(x)\frac{q(x)-q(0)}{x}=-Bq(0).
\]
Thus $R_0$ maps $\mathcal K$ linearly into itself and lowers the
degree of each nonzero polynomial witness. Iterating on a finite
basis proves that $R_0$ is nilpotent. Taking successive constant terms
gives $R_0^ju=C[x^j]q(x)$.
As $K(y)u=f(y)q(y)$, we have
\[
 Wu=\sum_{j=0}^D f_{D-j}R_0^j u.
\]
This operator is invertible on $\mathcal K$ since its constant term is $f_D I$. Together with $\operatorname{im}W\subseteq\mathcal K$ this proves equality.
\end{proof}

\begin{remark}[The component at infinity]
There is also a direct decomposition of the pencil that explains why the construction works for singular $A_d$.
Choose $a\in\Q$ with $\mathcal L(a)$ invertible for this argument only.
In coordinates given by left multiplication by $\mathcal L(a)^{-1}$ the pencil is $I+(x-a)P$ with $P=\mathcal L(a)^{-1}B$. Split the constant space into $\ker P^N$ and $\operatorname{im}P^N$.
On the first space $P$ is nilpotent and the pencil is unimodular.
On the second $P$ is invertible, so each polynomial reduces uniquely to a constant.
Indeed a nonzero multiple of this pencil has positive degree.
The first space is therefore the kernel on constants in these coordinates, and the second has dimension $D$ by taking determinants.

In the same coordinates $W$ is conjugate to
\[
 (I-aP)[y^D]\{f(y)(I+(y-a)P)^{-1}\}.
\]
On the nilpotent summand this is $f_D I$ plus a polynomial in $P$ with zero constant term, hence invertible there.
This proves the asserted image equality. No change of variable or decomposition is needed computationally.
\end{remark}

\subsection{The matrix and its shift displacement}
For integers $0\le l_i\le D$ with $\sum_i l_i\le 3N$ let $\mathcal T(l)$ consist of $W$ followed by the columns
\begin{equation}\label{eq:columns-pencil}
 t_{ik}=G_{D-1-k}E_0e_i,\qquad
 i=n,n-1,\ldots,1,\quad k=0,\ldots,l_i-1 .
\end{equation}
Allow one extra column per chain for the right-hand sides. For the
profile computation we may permute the first $N$ columns among
themselves but must keep the others in the order of
\eqref{eq:columns-pencil}. To stay within the cost bound we compute
only the needed adjugate coefficients of the order-$N$ pencil.
The matrix $\mathcal T(l)$ is distinct from the coefficient map
$T_\alpha$ in \eqref{eq:coefficient}.

\begin{lemma}\label{lem:build-pencil}
After fixed row and column permutations within the constant-coordinate spaces, $\mathcal T(l)$ has displacement width $O(n)$. Its entries and both factors of its displacement are integers of bit length $O(t+\log(2N))$ up to a constant enlargement of $t$.
These data can be built deterministically in $\soft(nN^2t)$ bit operations.
\end{lemma}
\begin{proof}
Write $U_j(y)=E_j\tr G(y)E_0$. Solving $\mathcal L K E_0=fE_0$ by block rows gives
\[
 E_{d-1}\tr K E_0=J,\qquad U_{d-1}=A_dJ,\qquad
 U_j=A_{j+1}J+yU_{j+1}\quad (0\le j<d-1).
\]
Indeed the last unknown block is determined by $A$ after elimination, and $B$ multiplies just this last block by $A_d$. Also
\begin{equation}\label{eq:liftblocks-pencil}
 G(y)E_j=yG(y)E_{j-1}-f(y)E_{j-1}\qquad(1\le j<d)
\end{equation}
by the first $d-1$ pencil columns. Every needed coefficient is a sum of at most $nd$ products of input and adjugate coefficients plus at most $d$ determinant coefficients.

For coordinate $i$ we need coefficient indices $D-1-k$ in $U_j e_i$ for up to $l_i+1$ consecutive $k$ starting at zero. Computing $W$ by \eqref{eq:liftblocks-pencil} also uses $D-1,\ldots,D-d$.
More precisely, in $U_j e_i$ keep the interval
\[
 [D-1-\max\{l_i,d-1\}-j,\ D-1].
\]
For $j+1$ the lower endpoint decreases by one, supplying the coefficient shifted by $y$ in the downward recursion.
Thus $O(l_i+d)$ indices per block suffice, including zeros at negative indices.
A matrix-vector product costs $\soft(n^2t)$ per index. Summing over $d$ blocks and all $i$ gives $\soft(n^2d\sum_i(l_i+d)t)=\soft(nN^2t)$.
The correction terms in \eqref{eq:liftblocks-pencil} can be filled by the formula
$G E_j=y^jG E_0-f\sum_{a=0}^{j-1} y^{j-1-a}E_a$, using a single scalar coefficient for each output block.

Locally in this proof let $S E_j=E_{j+1}$ for $j<d-1$, $S E_{d-1}=0$. Write $C+SB=R E_{d-1}\tr$ for the constant matrix $R$ of its last $n$ columns. Then
\[
 (yI-S)G=f I-R E_{d-1}\tr K .
\]
For a nonterminal column of \eqref{eq:columns-pencil}, with $u=D-1-k$, this yields
\[
 S t_{ik}-t_{i,k+1}=-f_u E_0 e_i+R[y^u]J e_i .
\]
These differences use the same $2n$ left columns $[E_0,R]$. Terminal columns cost at most $n$ additional outer products.

For $W$, use $G(y)(yI-S)=f B+G(y)((yI-S)-\mathcal L(y))$.
Both $B-I$ and $(yI-S)-\mathcal L(y)$ are supported on the last block of columns.
Hence, outside that block, $SG-GS$ equals $R E_{d-1}\tr K$.
Here $E_{d-1}\tr K E_j=y^jJ$ by the same recurrence as \eqref{eq:liftblocks-pencil} before multiplying by $B$. Therefore $SW-WS$ uses the left factor $-R$ with explicitly known right entries away from that block.
The last $n$ columns of the displacement are read directly from $W$.
This proves the claimed width for the shift on the left and the separate chains on the right.

Permute the rows and the first $N$ columns so that the $n$ chains of $S$ are contiguous, preserving the order of \eqref{eq:columns-pencil}. Concatenating the chains into ordinary lower shifts changes each shift by $O(n)$ coordinate outer products.
The corrections use only rows and columns of $\mathcal T(l)$.
All factors therefore have the stated heights and fit the construction cost.
\end{proof}

\subsection{Determining the lengths in the pencil basis}
The classes of $x^ke_i$ with $0\le k<\delta_i$ form a basis of
$\mathcal V$ over $\Q$. Triangular reduction proves spanning.
Independence follows because a nonzero vector in $H\R^n$ has degree
at least $\delta_i$ in its first nonzero position $i$.
Replacing $x^k$ by $b_k$ preserves the basis, since $\deg b_k=k$
and its leading coefficient is $f_D\ne0$. Triangular reduction also
shows that the basis vectors indexed by $j>i$ span all powers of
those generators. Only the proof uses the true $H$ here.

Apply Procedure~\ref{alg:lengths} to the chains of \eqref{eq:columns-pencil}, always placing the $N$ columns of $W$ first.
The counts within each chain start at exponent zero. The columns of $W$ never enter the counts.
\begin{lemma}\label{lem:lengths-pencil}
Procedure~\ref{alg:lengths} returns $\delta$. Each round has $\sum_i l_i=O(N)$, even if there are independent columns after a gap.
\end{lemma}
\begin{proof}
Since $W$ comes first, Lemma~\ref{lem:infinity-pencil} reduces the
remaining dependence tests to tests in $\mathcal V$. A first omission
at $k$ expresses the column through earlier powers of generator $i$ and
columns with larger coordinate indices. The resulting relation has
leading position $i$ and degree $k$ there, so $k\ge\delta_i$.
Thus freezing and later truncations preserve the true length.
Each unfrozen chain doubles until it reaches $D$, so all chains contain
their true lengths after the prescribed rounds. Every column counted
before a first omission is independent of its predecessors. Hence
$\sum_i a_i\le D$, and the total length is initially $n$ and at most
$2D$ in every later round.

In the final profile, if $l_i>\delta_i$, subtract $f_D H_i$ from
$b_{\delta_i}e_i$, where $H_i$ is column $i$ of $H$. The difference
is a combination of earlier basis vectors, all now present.
Thus the first omission occurs at $k=\delta_i$.
If $l_i=\delta_i$, the entire chain is selected. In either case
$a_i=\delta_i$.
\end{proof}

\subsection{Exact recovery and certification}
For any nonnegative degree vector $\alpha$ of sum $D$, the following rank test and solve take place over $\Q$.

\begin{procedure}[Recovering the Hermite columns]\label{proc:recover-pencil}\leavevmode\par\nopagebreak
\begin{steps}
\step{Build} Form $\mathcal T(\alpha)$ and the $n$ right-hand sides $t_{j,\alpha_j}=G_{D-1-\alpha_j}E_0 e_j$, with $G_{-1}=0$.
Apply the same row permutation to the right-hand sides as to $\mathcal T(\alpha)$ in \lemref{lem:build-pencil}. Permute columns only within the initial $W$ block.
\step{Solve} Compute the profile by \thmref{thm:structured}. Reject if the row rank is below $N$. Otherwise solve on the selected columns for all right-hand sides. Ignore the solution coordinates belonging to $W$ and write the remaining coordinates as $c_{ik,j}$ for $0\le k<\alpha_i$.
\step{Certify} Reject if $c_{ik,j}\ne0$ for any $i<j$ and any $0\le k<\alpha_i$.
\step{Decode} Return the columns
\begin{equation}\label{eq:decode-pencil}
 \widehat H_j=f_D^{-1}\left(b_{\alpha_j} e_j-
        \sum_{i=1}^n e_i\sum_{0\le k<\alpha_i} c_{ik,j} b_k\right).
\end{equation}
\end{steps}
\end{procedure}

\begin{lemma}[Exact profile certificate]\label{lem:recover-profile-pencil}
Procedure~\ref{proc:recover-pencil} accepts precisely the true profile $\delta$. On acceptance its output is $H$.
\end{lemma}
\begin{proof}
By \lemref{lem:infinity-pencil}, the columns of $W$ span the
$(N-D)$-dimensional kernel of the map on constants. Full row rank
therefore means that the last $D$ columns project to a quotient basis.
All $D$ are selected, and every right-hand side has a solution.
The quotient basis fixes the coordinates $c_{ik,j}$ uniquely even
when the columns of $W$ are dependent.
By \eqref{eq:tails-pencil}, the expression in parentheses in \eqref{eq:decode-pencil} represents zero in $\mathcal V$.
Thus $\widehat H=A\widehat U$ for some polynomial matrix $\widehat U$ over $\Q$.

For $\alpha=\delta$ the required basis property follows from triangular reduction.
The expression in parentheses and $f_D H_j$ both belong to the module
and have the same prescribed leading term in row $j$. Their difference
has degree below $\delta_i$ in each row $i$, so independence of the
quotient basis forces them to agree. In particular, the entries above
the diagonal vanish. By independence of the $b_k$ in the indicated
range, this is precisely the condition in step~3.
If $\delta_i=0$, the correction in row $i$ is empty.
If $\delta_j=D$, the $j$th right-hand side is zero because $G_{-1}=0$.

Conversely, for an accepted vector the test makes all entries above the diagonal vanish.
Each row-$i$ correction has degree below $\alpha_i$.
The diagonal is monic of degrees $\alpha_i$ because $b_{\alpha_i}$ has leading coefficient $f_D$.
Hence $\deg\det\widehat H=\sum_i\alpha_i=D$. Taking determinants shows that $\det\widehat U$ is a nonzero constant. Uniqueness of the Hermite form gives $\widehat H=H$ and $\alpha=\delta$.
\end{proof}

\subsection{Cost of the alternative construction}
Compute the lengths by Lemma~\ref{lem:lengths-pencil}, then apply Procedure~\ref{proc:recover-pencil} at those lengths.
The certificate of Lemma~\ref{lem:recover-profile-pencil} also permits a single earlier attempt at a proposed profile of sum $D$.
\smallskip\noindent\emph{Rank profiles and solving.}
At each call, $\mathcal T(l)$ has $N$ rows and $N+\sum_i l_i=O(N)$ columns by \lemref{lem:lengths-pencil} or the degree sum of a proposed profile. Set
\[
 m=O(N),\qquad b=n,\qquad
 \mathcal B=C_0 N(t+\log(2N))
\]
for a sufficiently large absolute constant $C_0$.
By \lemref{lem:build-pencil}, the integer matrix, both displacement
factors and the block of $n$ right-hand sides have $O(t+\log(2N))$-bit
entries. Hadamard's inequality bounds the joint height of all minors of
each matrix by $\mathcal B$. This meets the requirements of
\thmref{thm:structured}, including the budget for the Gram representation.
The $\soft(nN^2t)$ construction cost includes access to the requested
rows and columns. Each profile or solve costs
$\soft(mb\mathcal B)=\soft(nN^2t)$ bit operations. There are at most
$1+\ceil{\log D}$ degree profiles and two recovery attempts, including
any attempt with an incorrect proposal.

\smallskip\noindent\emph{Decoding.}
Cramer's rule on the selected square basis gives a common denominator
and numerators of $O(\mathcal B)$ bits each. If necessary, find the least
common denominator by an lcm tree. Clear it once and decode each row
by convolution. For $0\le a<\alpha_i$, the coefficient of $x^a$ in
the inner sum of \eqref{eq:decode-pencil} is
$\sum_{k=a}^{\alpha_i-1} c_{ik,j} f_{D-k+a}$. Equivalently, it is
\[
 [z^{\alpha_i-1-a}]
 \left(\sum_{k=0}^{\alpha_i-1} c_{ik,j} z^{\alpha_i-1-k}\right)
 \left(\sum_{s=0}^{\alpha_i-1} f_{D-s}z^s\right).
\]
After clearing the common denominator, one integer convolution gives all these coefficients for a pair $(i,j)$. Skip empty sums.
The lengths sum to $D$ per right-hand side, so fast polynomial multiplication, diagonal corrections and reduction to lowest terms take $\soft(n(D+n)\mathcal B)$ bit operations.
The common denominator times $|f_D|$ suffices for the output, and the least denominator can be recovered by another lcm tree.

\smallskip\noindent\emph{Total cost.}
The preparation costs $\soft(n^3dt)$. All Gram systems are solved over $\Q$.
As $n\le N$, $D\le N$ and $t=\soft(nL)$, the total cost is
\[
 \soft\bigl(n^3dt+nN\mathcal B+n(D+n)\mathcal B\bigr)
   =\soft(nN^2t)=\soft(n^4d^2L).
\]
This also covers an optional modular proposal followed by the deterministic procedure on rejection.

\section{Exact computational checks}\label{sec:checks}
The accompanying programs use exact arithmetic on small examples.
They check identities and exhibit failures of weaker certificates.
The complexity bounds follow from the proofs.

\subsection{Pairing and projection tests}
The programs in \texttt{checks/refinements} cover the computations in Sections~\ref{sec:explicit}, \ref{sec:integer} and~\ref{sec:lasvegas}.
\paragraph{\emph{Hermite pairing.}}
There were 3,365 scalar coefficient comparisons, including 170 negative target indices. Of 144 nonsingular matrices, 20 had constant determinant.
All 124 other forms were recovered by the Laurent pairing.
The dual profile differed from the characteristic-zero one in 28 cases.
All 33 incorrect primal profile proposals were rejected.

A separate test of the truncated system in Lemma~\ref{lem:pair}
covered 43 inputs, including 21 rank-deficient coefficient systems.
It checked 1,868 Laurent coefficients, 10,249 minor denominators and
1,047 signed complementary-minor identities. On 10 inputs the least
common denominator of the entries was smaller than that of all minors.

\paragraph{\emph{Hermite multiplier.}}
The program \texttt{multiplier\_check.py} solves the coefficient systems
over $\Q$ for 24 power and 12 Fibonacci examples. It checks the
displacement factorization, all right-hand sides and 1,710 coefficients
in \eqref{eq:mult-powers} and \eqref{eq:mult-fib}.
Four additional inputs cover $D=0$, $q=0$, scalar normalization and
a change of profile modulo two. The program checks $AU=H$ coefficient
by coefficient and the block inverse at 80 nonsingular evaluations over
$\F_5$, $\F_7$ and $\F_{11}$.

The independent program \texttt{theorem611\_check.py} uses polynomial
B\'ezout identities for all 6,048 nonsingular $2\times2$ matrices of
degree at most one with coefficients in $\{-1,0,1\}$. It checks 18,368
maximal minors. For $p=2,3,5$ there are 1,248 degree drops and 384 further
profile changes. All 16,512 remaining modular block extractions agree
with the rational answers. Nine further inputs test the full reconstruction
threshold, recovering 100 coefficients from 1,820 retained prime images
in total. For 81 power and 27 Fibonacci examples, 2,040 determinant
evaluations and 31,800 comparisons by Cramer's rule check the lower-bound
families. These computations use cofactors and dense elimination to test
the identities in \thmref{thm:multiplier}.

\paragraph{\emph{Deterministic projections.}}
Over $\F_{10007}$ the tests covered 15 inverse windows, including 10 window additions, 22,916 evaluations, 36,692 projected coefficients and 407 entries of shifted slice products.
The tests include a singular leading coefficient, a one-block boundary and partial last blocks.
The 407 entries used an alternative dyadic grouping of degrees.

A separate test used exactly the two splits of Section~\ref{sec:lead}.
It verified 4,809 entries of 595 products, with higher pieces at both splits in 254 products.
On 17 tridiagonal examples with explicit row-reduced kernels it checked 272 kernel constraints and 153 leading determinant identities against continuants.
These examples check the restricted recursion without assuming that each intermediate slice is square and invertible.

\paragraph{\emph{Smith certificates.}}
The programs tested 180 synthetic lists built from powers of $x$ and cyclotomic factors, with 92 true and 88 false instances.
They checked 720 valuations and 540 modular divisibilities. In 143 of the latter the modular quotient shrank strictly.
On matrices with known Smith entries we compared 60 choices of trailing boundary with exhaustive minor computations and tested 60 individual factor lifts with several primes each.
Twelve lifts required zero padding on reversal.
Additional false candidates triggered the tests at zero, on and off the unit circle, and for forged witnesses.

\subsection{Modular tests}
We ran the remaining tests from the directory \texttt{checks/reference}.
Using a fixed random seed, \texttt{Normal-Forms-Checks.py} constructs polynomial matrices by elementary operations.
It enumerates all minors of each order, computes their gcd and compares the result with the decoded prefixes and the triangular computations.
For small matrices the kernel routine uses polynomial Euclidean row operations followed by weak shifted Popov reduction.
At every node the script keeps the full basis independently to check the restricted updates.
For remainders it checks the integral scales at each merge against exact rational long division.

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Reference calculation & Checks passed\\
\midrule
Matrices of orders two through four compared by exhaustive minors & 30\\
Hermite coefficient systems against known multipliers & 12\\
Kernel-tree leaves against direct cofactors, orders two through five & 68\\
Specialized and decoded determinantal divisors & 90\\
Two-sided and right-only computations of the prefix divisors & 60\\
Bordered identities in both orientations at several cutoffs & 680\\
Scaled remainders for nonmonic moduli & 180\\
Determinant identities from the two-root family & 126\\
\bottomrule
\end{tabular}
\end{center}
The script also checks a bad modular Hermite profile, cancellation in a derivative combination and a missing transposed minor.

\subsection{Pencil and arithmetic tests}
The script \texttt{Hermite-Audit-Checks.py} tests Appendix~\ref{app:pencil}
on two exhaustive sets of $2\times2$ matrices. It enumerates all
$3^8$ matrices of degree at most one with coefficients in $\{-1,0,1\}$ and
all $2^{12}$ matrices of degree at most two with coefficients in
$\{0,1\}$, counting each case with its given degree bound. The script
computes the reference degrees independently from the gcd of the
first-row entries and the determinant. It uses the
coefficient windows of \lemref{lem:build-pencil} and checks the
initial-segment rule. For $D>0$ it tries all ordered pairs of
nonnegative lengths summing to $D$, including those that might never
arise as modular profiles. For each accepted answer it verifies the
Hermite conditions, the determinant and $\adj(A)H\equiv0\bmod f$.

\begin{center}\small
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Input cases & Count & Candidate profiles & Count\\
\midrule
Enumerated & 10,657 & Tried & 30,296\\
Singular, excluded & 849 & Rejected by rank & 9,040\\
Nonsingular & 9,808 & Full rank, wrong shape & 11,890\\
Singular leading matrix among these & 4,384 & Accepted and verified & 9,366\\
Constant nonzero determinant & 442 & Wrong acceptances & 0\\
\bottomrule
\end{tabular}
\end{center}
The 19,394 degree rounds included 192 instances of independence after a gap and 472 shortenings of an already frozen chain.
The full-rank rejections illustrate the role of the test for zero entries above the diagonal in Procedure~\ref{proc:recover-pencil}. See also Example~\ref{ex:rank-trap}.

The additional arithmetic checks covered 31 rational products, 36 block applications by evaluation and interpolation, and 318 recursion nodes, including 58 zero scalar pivots.
Both boundary factors were present at 135 nodes.
The final term of \eqref{eq:structured-schur} was nonzero at 84 splits.

The two accompanying reference modules can also be run separately.
The Hermite module checks 62 matrices, 36 with singular leading coefficient, against polynomial minors and the full pencil adjugate. Its 200 profile computations include repeated roots and zero diagonal degrees.
The structured arithmetic module checks 40 rational products, 36 block applications and 180 Gram splits, 86 with nonzero Schur correction.

\subsection{Further checks of the Smith algorithms}
The script \texttt{projection\_checks.py} enumerates 3,318 minors on 108 polynomial matrices.
It checks 1,395 projection evaluations and 159 convex interpolation instances.
In four cases the projected gcds give strict overestimates before correction.
The tests also compare 1,872 leading determinants, of which 999 vanish.

The script \texttt{certificate\_checks.py} verifies 350 unit-circle valuation identities, accepts 30 correct matrix candidates and rejects 14 false ones. Six false candidates survive if only one orientation is used.
The tests include powers of $x$, a failed derivative choice and small artificial cutoffs for the high-multiplicity branch.

The independent script \texttt{smith\_audit.js} makes 5,343 scalar projection comparisons.
Over $\F_{10007}$ it checks 180 interpolation profiles, including 178 with overestimates, and 4,348 square-free updates.
It compares 556 nullities, including 455 cases with repeated factors. Exact integer tests check 336 reciprocal valuations and 2,520 divisibility conditions, as well as counterexamples to using only the reciprocal aggregate or only a modular product check.

\section*{Disclosure of AI assistance}
Claude (Anthropic) assisted with the literature survey, complexity calculations and initial drafting. ChatGPT (OpenAI) assisted with the revised algorithms, proof development and checking, the computational examples and the preparation of this version.

% All labels and the ordering of the reference list are generated by BibTeX.
\bibliographystyle{alpha}
\begingroup
\raggedright
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}\setlength{\itemsep}{3.4pt}}
\bibliography{Polynomial-Normal-Forms-Integrated}
\endgroup
\end{document}